\documentclass[11pt]{article}
\usepackage[margin=1.02in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\hypersetup{pdftitle={Stable and degenerate fluctuations of increasing subsequences in Luce permutations},pdfauthor={Christopher D. Long}}
\title{Stable and degenerate fluctuations of increasing subsequences in Luce permutations}
\author{Christopher D. Long}
\date{1 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The longest increasing subsequence of a Luce permutation has two fluctuation regimes when its rates sample a fixed positive $C^1$ profile. If all maximizing curves are stable, the limit on the $n^{1/6}$ scale is the maximum of independent directed-landscape variational values. If any global maximizer is degenerate, the limit is Gumbel on the $n^{1/6}(\log n)^{-1/3}$ scale about a deterministic center defined by finite crossing probabilities. Centering by the median gives the median-zero Gumbel law. The largest even order of contact of the constrained action determines the leading correction to the shape, of order $n^{1/6}(\log n)^{2/3}$. We construct a smooth profile with a unique quartic maximum. For the critical three-plateau profile from which it is obtained by smoothing, we compute the absolute Gumbel center, including its logarithmic correction and constant, directly from the three rates and widths. The proof estimates single and joint high crossings, compares a short initial interval to homogeneous Plancherel growth, and controls the change in the exceedance probabilities when the first row of its Young diagram is shifted. The conclusions hold for the deterministic row rates and for independent samples from the corresponding permuton.
\end{abstract}

\section{Fluctuations about the variational shape}
A Luce permutation records the order of independent exponential clocks.
Let $f>0$ be $C^1$ on $[0,1]$, with row $i$ assigned rate
$f((i-1)/n)$. Write $L_n$ for the length of its longest increasing
subsequence. Equivalently this is the longest chain of increasing
clock values read in label order. Chatterjee, Diaconis and Kim ask
for its distribution \cite[p.~140]{CDK}. First-order laws for Luce
permutations are given in \cite{Shape,BD}, building on the
planar-sample variational theory of Deuschel and Zeitouni \cite{DZ}.
Borga and Dubach discuss the fluctuation question in \cite[\S1.6]{BD}.
The ordinary Sukhatme limiting law and the nonincreasing smooth
case were identified in \cite[Theorem~17.1]{Comp}. They use a
pointwise comparison to homogeneous Poisson passage that need not
hold when rates increase on an interval.

Here $\rho(x,t)=f(x)e^{-f(x)t}$ is the raw clock density. Let $2d$ denote the maximum action over increasing curves. The action is the integral of $2\sqrt{\rho(x,T)T'}$ in label time, with the singular-part convention below.
For a maximizing graph $T_j$ use normalized action time
$s=d^{-1}\int_0^x\sqrt{\rho(y,T_j(y))T_j'(y)}\,dy$ and write
$x_j(s)$ for its inverse. Define the deterministic signed coefficient
\[
 k_j(s)=\frac{-2d^2 f'(x_j(s))}{\rho(x_j(s),T_j(x_j(s)))}.
\]
For the standard directed landscape $\mathcal L$, the length
$|\pi|_{\mathcal L}$ is the infimum over all finite time partitions of
the sum of landscape increments between the successive sites of a
continuous path $\pi$. It can equal $-\infty$.
Set $Q_j(g)=\int_0^1(g'^2+k_jg^2)\,ds$ on $H^1_0(0,1)$.
A maximizing graph is called stable when $Q_j(g)\ge c_j\int g'^2$
for some $c_j>0$. A degenerate maximizing graph has a nontrivial
Dirichlet null vector. Section~\ref{sec:shots} proves these alternatives
exhaust all maximizers.

\begin{theorem}\label{thm:main}
If all maximizing graphs are stable then, for independent standard
directed landscapes $\mathcal L_j$,
\[
 \frac{L_n-2d\sqrt n}{(nd^2)^{1/6}}
 \ \Longrightarrow\
 \max_j\ \sup_{\substack{\pi(0)=\pi(1)=0\\|\pi|_{\mathcal L_j}>-\infty}}
     \left(|\pi|_{\mathcal L_j}-\int_0^1 k_j(s)\pi(s)^2\,ds\right).
\]
All fixed absolute moments converge. If a global maximizer is
degenerate, there are constants $0<c_f<C_f<\infty$ for which
\[
 \mathbb P\big\{c_f n^{1/6}(\log n)^{2/3}\le L_n-2d\sqrt n\le C_f n^{1/6}(\log n)^{2/3}\big\}\longrightarrow1 .
\]
Fix an interior label. Let $2p$ be the largest order of contact of the constrained action with its maximum as the crossing clock varies. Section~\ref{sec:native-pin} gives the more precise limit
\[
 \frac{L_n-2d\sqrt n}{(nd^2)^{1/6}(\log(nd^2))^{2/3}}
 \ \longrightarrow\ \left(\frac{p-1}{8p}\right)^{2/3}
\]
in probability and in every fixed $L^r$, $r>0$. A smooth example with a unique quartic maximum has coefficient $16^{-2/3}$.
For $p\ge2$ set $N=nd^2$, $E=N^{1/6}$ and
$b=[(p-1)\log N/(8p)]^{2/3}$. There is a deterministic integer
$k_n=2\sqrt N+E[b+O(\log b/\sqrt b)]$, defined by full crossing probabilities in
Theorem~\ref{thm:general-hook-gumbel}, for which
\[
 \Pr\{L_n\le k_n+yE/(2\sqrt b)\}\longrightarrow e^{-e^{-y}}
 \qquad(y\in\mathbb R).
\]
With the least median of $L_n$ as center, the limiting distribution function is
$\exp[-(\log 2)e^{-y}]$ on the same scale.
These conclusions hold for iid points sampled from the corresponding
Luce permuton as well as for the deterministic grid.
\end{theorem}

The number of terms in the maximum is finite. Sections
\ref{sec:lis-contrast-threshold} and \ref{sec:shots} identify
the extremals, give a sharp ratio-two uniqueness criterion, and show
generic uniqueness and stability along an explicit one-parameter
perturbation. Sections \ref{sec:signed-competing}--\ref{sec:all-branches}
prove the stable assertion, including endpoint control and independence.
Section~\ref{sec:lis-global-degeneracy} constructs a genuinely degenerate
global optimum. Section~\ref{sec:tenth-logarithmic} proves the second
assertion. Thus genuinely different fluctuation behavior is possible
even when the clock rates are smooth and bounded away from zero.

Theorem~\ref{thm:step-explicit} gives the explicit fine center for the discontinuous three-plateau quartic. For smooth profiles we derive a cut-independent expression under a relative estimate on finite crossing probabilities.

We estimate the probability that a long increasing subsequence can cross a fixed label at a prescribed clock height, or that two such heights both admit long subsequences in the same permutation. Sections~\ref{sec:native-pin} and \ref{sec:native-pair} give the logarithmic rates. Section~\ref{sec:residual-high-crossings} gives exact finite crossing probabilities by following the two residual clock races. In the corresponding continuum field Section~\ref{sec:smooth-microscopic} gives an explicit conditional probability at spacings much smaller than those in the logarithmic two-height estimate. Section~\ref{sec:cut-blocks} reduces the global problem to disjoint groups of crossing heights. Sections~\ref{sec:flat-prefix-gumbel}--\ref{sec:general-hook-gumbel} determine how their exceedance probabilities change over the fine fluctuation scale.

\paragraph{Poisson and row models.}
For a stationary graph put
$A(x)=\sqrt{\rho(x,T(x))T'(x)}$ and
$B(T(x))=\sqrt{\rho(x,T(x))/T'(x)}$. Their integrals in $x$ and $t$
both equal $d$ at a maximizing graph.
In the coordinates $u=d^{-1}\int_0^x A$, $v=d^{-1}\int_0^t B$,
the graph is the diagonal of a unit square. The iid density after
this change is $d^2 R$, with $R=\rho/(AB)$. The Euler equation gives
$(\log B)'(t)=-f(x(t))$ along the graph in raw clock time; both first
derivatives of $\log R$ vanish on the diagonal. In particular
$\partial_u\partial_v\log R=-f'(x(u))x'(u)t'(v)$.
Poissonization at mean $m$ gives intensity $N R$ with $N=md^2$.
The earlier paper supplies the compact directed-landscape coupling of
marked Poisson thinnings, the lower approximation along a finite-length
path, and the dyadic square loss bound \cite[\S\S11,14--16]{Comp}.
The homogeneous inputs are \cite{DV,DOV,HS,BDJ}. For a positive
$C^1$ profile the exact-row and fixed-size iid lengths can be coupled
with $O_{f,p}(1)$ error in every fixed $L^p$ norm \cite[\S6.1]{Comp}.
One obtains the fixed-size law from the Poissonized law by bracketing
a common iid point stream at Poisson means $n\pm\sqrt n\log n$.
The centers differ by $O(\log n)$, and the exceptional Poisson
probabilities decay faster than any power. These comparisons give the shape-centered transfers. For the finer center, the direct coupling at mean $n$ in Section~\ref{sec:cut-blocks} has $O_{\mathbb P}(1)$ length error and preserves the same centering.

\section{Maximizing curves for arbitrary positive profiles}
\label{sec:lis-contrast-threshold}

Here $f$ is continuous and strictly positive on $[0,1]$. We maximize
the raw-clock action $J(T)=2\int_0^1\sqrt{f(x)e^{-f(x)T(x)}T'_{\rm ac}(x)}\,dx$
over completed increasing graphs, admitting initial and terminal
vertical segments. Write $m=\min f$, $M=\max f$.

\begin{theorem}[Interior regularity and ordering]\label{thm:lis-positive-geometry}
There is a maximizing graph. Every maximizing graph is a strictly
increasing $C^1$ raw-clock function $T$ on $[0,1)$, with $T(0)=0$,
$T'>0$, and $T(1-)=\infty$. Their inverses $x(t)$ solve
\[
 b'(t)=-f(x(t))b(t),\qquad
 x'(t)=b(t)^2e^{f(x(t))t}/f(x(t)),
\]
with $x(0)=0$, $x(\infty)=1$, and $b(0)>0$.
Distinct maximizing graphs are strictly ordered on $(0,1)$.
If $f\in C^1$, each maximizer satisfies, for some $C>0$,
$1-x(t)\sim C e^{-f(1)t}$ and $T'(x)\sim[f(1)(1-x)]^{-1}$.
\end{theorem}

\begin{proof}
In the common survival coordinate $w=e^{-cT}$, for $c>0$, write
$v=-w'_{\rm ac}$ and $dw=-v\,dx-d\nu$, where $\nu\ge0$ is singular.
Use $w(0-)=1$, $w(1)=0$, including downward endpoint jumps in $\nu$.
Set
\[
 g_x(w,v)=2\sqrt{f(x)/c}\,w^{\alpha(x)}v^{1/2},
 \qquad \alpha(x)=\tfrac12(f(x)/c-1).
\]
For $c\le m$ this is a nonnegative integrand and
$J=\int g_x(w,v)\,dx$. The absolutely continuous change of variables
establishes the identity where $w>0$ and $T<\infty$; the singular
parts of the completed graph have zero mixed action. Where $w=0$
the graph stays at zero and has zero action.

For existence fix $0<c<m$. In compact height $y=1-w$ the density
$(f(x)/c)(1-y)^{f(x)/c-1}$ is continuous on the closed square,
including its zero value on the top edge. Completed monotone curves
parametrized by $x+y$ form a compact family. The action is upper
semicontinuous: on each time interval it is bounded by twice the
maximum of the square-root density on the curve segment times
$\sqrt{\Delta x\Delta y}$; the dyadic sums of these upper bounds
converge to the action by continuity, absolute continuity of the
parametrization, and differentiation. This gives an optimizer.

On each sufficiently short label interval choose a local constant
$c$ strictly between half the local maximum and the local minimum
of $f$. Then $0<\alpha(x)<1/2$ uniformly there. The integrand is
increasing in both variables and jointly concave, by the weighted
geometric mean with weights $\alpha,1/2,1/2-\alpha$ applied to
$w,v,1$. A global maximizer is locally maximizing for its two fixed
boundary heights. No singular decrease before the final endpoint
can occur. Indeed, take any positive mass of $\nu$ on an initial
closed piece of a short interval (a mass at $0$ is allowed), remove
it and redistribute it uniformly on a nonempty interval strictly
to its right within the short interval. The new state is at least
the old state throughout; during the redistribution it is strictly
positive, exceeds the old state, and its decrease rate is larger.
The action increases strictly, and both boundary data are preserved.
Every nonzero interior singular measure is detected by some such
short interval. These statements transfer between positive survival
coordinates on the finite-clock part; jumps to zero are also included.

If the terminal left survival were positive, on a short
$[1-h,1]$ the old action would be $o(\sqrt h)$ by Cauchy--Schwarz
and $\int_{1-h}^1v\to0$, using one local coordinate there.
Linear exhaustion of the available survival instead has action
at least a fixed multiple of $\sqrt h$ on the first half of that
interval. Hence $T(1-)=\infty$. Suppose survival first reaches zero
at $x_0<1$. The zero-action graph cannot maximize, so choose a short
interval $[a,b]$ with $a<x_0<b$ and positive survival at $a$.
Mix the graph in the local survival coordinate with the linear graph
joining its same two ends, assigning weight $\theta$ to the latter.
Concavity bounds the loss on the pre-zero part by $O(\theta)$.
On a fixed subinterval of $(x_0,b)$ the gain is at least
$C\theta^{1/2+\max\alpha}$, a contradiction for small $\theta$.
Thus survival is positive at all interior times.

An interval of constant survival is also impossible. Take the right
end of a maximal such interval. It lies before $1$, since survival
cannot vanish early or have a positive left limit at $1$. In a short
neighborhood crossing that end the linear interpolant has strictly
positive decrease rate. The same mixture gives a gain of order
$\sqrt\theta$ on a fixed piece of the flat interval, where survival
is bounded below, against a loss of at most $O(\theta)$ elsewhere.
This excludes all flat intervals. In any short interior interval
the linear interpolant therefore has positive decrease rate. If
$v=0$ on a set of positive measure, choose a short such interval
away from the terminal time intersecting this set in positive measure.
The same $\sqrt\theta$ improvement shows $v>0$ almost everywhere.

For local differentiability, vary $v$ on a compact subinterval
$[a,b]$ by bounded mean-zero perturbations supported where
$1/k\le v\le k$. The constraints remain valid for small parameters
of both signs. The state is bounded below there, so $\partial_w g$
is integrable and differentiation and Fubini give that
\[
 \partial_vg_x(w,v)-\int_x^b\partial_wg_z(w(z),v(z))\,dz
\]
is constant almost everywhere on this set. The sets increase to full
measure, so these constants agree wherever the sets have positive
measure. Consequently $q=\partial_vg_x(w,v)$ has a continuous
representative with $q'=-\partial_wg_x(w,v)$ in the integral sense.
In the local coordinate chosen above $q$ is nonincreasing and
positive almost everywhere, hence strictly positive in the interior.
Solving $q=\sqrt{f/c}\,w^\alpha/\sqrt v$ gives continuous positive
$v$ and $T'$. The same argument reaches $x=0$: $w(0)=1$ and
$\partial_wg=O(\sqrt v)$ on the initial interval, so $q(0)$ is
finite and positive.

With $\rho(x,t)=f(x)e^{-f(x)t}$ the raw Euler--Lagrange equation is
\[
 \frac d{dx}\sqrt{\rho(x,T)/T'}=-f(x)\sqrt{\rho(x,T)T'} .
\]
This follows by compactly supported
smooth variations because $T'>0$ there. Taking
$b(t)=\sqrt{\rho(x,T)/T'}$ at $x=T^{-1}(t)$ yields the shooting
system. If two maximizing graphs met at an interior point, their
prefix and suffix actions at that point would each be optimal.
Splicing opposite pieces therefore gives another maximizer, which
must be $C^1$ there. The slopes of the original graphs agree. In
label time the equations are $T'=\rho/B^2$ and $B'=-f\rho/B$,
where $B(x)=b(T(x))$. They are locally Lipschitz in $(T,B)$
for $B>0$, even for continuous $f$, proving the graphs coincide.
Finally $b(t)=b(0)\exp(-\int_0^t f(x(s))ds)$
and $x(t)\to1$ give $x'(t)=\exp[-(f(1)+o(1))t]$. In the $C^1$
case this implies $|f(x(t))-f(1)|=O(e^{-f(1)t/2})$; substitution
back into the shooting system gives $x'(t)\sim C f(1)e^{-f(1)t}$
with $0<C<\infty$, giving both terminal equivalents.
\end{proof}

\begin{theorem}[A sharp rate-contrast threshold]\label{thm:lis-ratio-two}
If $M/m\le2$ the maximizing clock graph is unique, without any
monotonicity assumption on $f$. The bound $2$ cannot be enlarged
uniformly, even among strictly increasing smooth profiles. For $M/m<2$
the maximizer has a strictly coercive second variation and the
global deficit estimate below.
\end{theorem}

\begin{proof}
For $M/m\le2$ use the global coordinate $c=m$, or any $M/2<c<m$
if the inequality is strict. Write $w_*,v_*$ for the maximizer in this
coordinate and $g_*=g_x(w_*,v_*)$. The local regularity just proved
justifies compact first variations, so $q=\partial_vg_x(w_*,v_*)>0$
obeys $q'=-\partial_wg_x(w_*,v_*)\le0$ and has a finite limit at $1$.
For a competitor set $U=w/w_*$, $V=v/v_*$, $\beta=1/2$ and
$\delta=1-\alpha-\beta$. Weighted AM--GM applied to the square
roots of $1,U,V$ gives
\[
 \delta+\alpha U+\beta V-U^\alpha V^\beta
 \ge\delta\alpha(1-\sqrt U)^2+\delta\beta(1-\sqrt V)^2
                +\alpha\beta(\sqrt U-\sqrt V)^2.
\]
At a zero weight the corresponding factor in the geometric mean is
omitted. The left side times $g_*$ is the concave tangent deficit.
Integrating by parts up to $S<1$ using common initial left states
adds $q(S)(w(S)-w_*(S))+\int_{[0,S]}q\,d\nu$ to the integrated
tangent deficit in the candidate-minus-competitor action. The terminal
limit of the first term is $q(1-)w(1-)\ge0$. Consequently
write $H_x(U,V)$ for the right side of the preceding AM--GM bound.
Then
\[
 J_*-J(w)\ge\int_0^1g_*H_x(U,V)\,dx
       +\int_{[0,1)}q\,d\nu+q(1-)w(1-).
\]
All terms on the right are nonnegative, including for $M/m=2$.
In equality, $\nu$ vanishes in the interior and at zero. On $0<\alpha<1/2$
one has $U=V=1$ almost everywhere; on $\alpha=0$ one has $V=1$;
on $\alpha=1/2$ one has $U=V$. Thus the state difference satisfies
\[
 (w-w_*)'=-{\bf1}_{\{\alpha=1/2\}}(v_*/w_*)(w-w_*)
\]
almost everywhere, with zero initial value and coefficient bounded on
each compact subinterval of $[0,1)$. This gives full uniqueness even
when either extreme level occupies disconnected sets. Sharpness follows
from the smooth coexistence construction of
\cite[Proposition~5.1]{Comp}: start with a two-step ratio
$r>2$ arbitrarily close to two, smooth its interface and choose the
added positive slope arbitrarily small.

For strict contrast choose, for example, $c=(m+M/2)/2$. Both $\alpha$
and $\delta$ are then bounded below by a positive constant determined
by $M/m$. On every $[0,S]$ with $S<1$, the deficit bounds
$\int_0^S(\sqrt v-\sqrt{v_*})^2 dx$ and the singular variation there
up to constants depending on $f,S$. Cauchy--Schwarz and
$\int v,\int v_*\le1$ give
$\sup_{[0,S]}|w-w_*|\le C_{f,S}\sqrt{J_*-J(w)}$; the boundedness of
all deficits absorbs the corresponding linear singular-variation term.

For the second variation in normalized action coordinates, use the
positive functions $A(x)=\sqrt{\rho(x,T)T'}$,
$B(T(x))=\sqrt{\rho(x,T)/T'}$, their common integral $d$, and
$u=d^{-1}\int_0^x A$, $v_0=d^{-1}\int_0^t B$. Here $v_0$ denotes
the vertical action coordinate, distinct from the survival decrease
rate $v$. Assume $f\in C^1$ and put
$k(s)=-2d^2 f'(x(s))/\rho(x(s),T(x(s)))$ along the diagonal.
For a smooth compactly supported $\psi$ take
$u=s+e\psi(s),v_0=s-e\psi(s)$. The raw action expansion is
\[
 J_*-J(e)=d e^2\int_0^1(\psi'(s)^2+k(s)\psi(s)^2)ds+o(e^2).
\]
Indeed the mixed log derivative of the transformed density on the
diagonal is $K(s,s)=k(s)/2$, both first derivatives vanish there,
and the square-root factor from
the velocity is $\sqrt{1-e^2\psi'^2}$. This expansion does not
require a sign for $K$. Write $t(s)$ for the inverse vertical action
coordinate. At fixed horizontal coordinate the first derivative of
the survival state with respect to $e$ is
$\eta=2cw_* t'\psi$. Direct differentiation gives
\[
 \eta/w_*=2ct'\psi,\qquad
 \eta'/v_*=2[\psi'+(f-c)t'\psi],
\]
the prime on $\eta$ here being horizontal label differentiation;
we used $(\log t')'=ft'$ in action time. Apply the global deficit
estimate at strict contrast, divide by $e^2$ and let $e\to0$.
Since $g_*dx=2d\,ds$, $|f-c|\le c$, and both positive weights
are bounded below, it follows for some $\kappa>0$ depending only
on $M/m$ that
\[
 \int_0^1(\psi'^2+k\psi^2)\,ds
          \ge \kappa\int_0^1\psi'^2\,ds .
\]
This estimate supplies the second-variation hypothesis in Theorem~\ref{thm:main} for every such profile.

At $M/m=2$ there is still a positive coercivity constant for each
fixed $C^1$ profile. Indeed the terminal equivalents above give
$A(x)\asymp1$, $1-s\asymp1-x$ and
$|k(s)|=O_f((1-s)^{-1})$. The potential form is compact relative
to $\int\psi'^2$ on $H_0^1(0,1)$: use uniform compact convergence
away from $1$ and
$\int_{1-h}^1|k|\psi^2\le C_fh\int_0^1\psi'^2$ at the remaining
end. Its sum with the Dirichlet form is nonnegative. A vector with
zero form would have to satisfy the linearized equality conditions of
the global deficit bound. Indeed, first differentiate that bound on
compact smooth tests and then approximate any $H_0^1$ vector by
those tests, retaining the nonnegative squares on arbitrary compact
initial intervals. Writing $\eta=2cw_*t'\psi$, these conditions are
$\eta=\eta'=0$ on $0<\alpha<1/2$, $\eta'=0$ on $\alpha=0$,
and $\eta'=-(v_*/w_*)\eta$ on $\alpha=1/2$, almost everywhere.
Since $\eta(0)=0$, the same linear equation as above gives
$\psi=0$. A nonnegative compact perturbation of the identity with
trivial kernel is bounded below by a strictly positive multiple of
the identity. This proves coercivity, with a profile-dependent constant
at the threshold.
\end{proof}

\section{Finitely many stationary curves and generic uniqueness}\label{sec:shots}
Suppose $f\in C^1[0,1]$ is positive. Put $m=\min f$, $M=\max f$,
$f_1=f(1)$ and $a=-f'/f$. A connecting stationary curve runs from
$(0,h)$ to $(1,+\infty)$ in raw clock coordinates. We allow $h$ to
range over any bounded real interval. Its action is the integral of
$2\sqrt{f(x)e^{-f(x)T(x)}T'(x)}$. Write $w=e^{-fT}$ and
$q=(f e^{-fT}T')^{-1/2}$. The Euler equations are
\[
 w'=a(-w\log w)-q^{-2},\qquad (\log q)'=a(1+\log w).
\]
The preceding regularity argument applies to the shifted boundary by the
change of horizontal coordinate proved below.
A stationary connector has $T'>0$ and $T(1-)=\infty$.

\begin{theorem}\label{thm:finite-shots}
For each $h$ there are only finitely many connecting stationary curves.
For all but a locally finite set of $h$, there is a unique global
maximizer, and every connecting shot is simple. Here simple means a
nonzero derivative of its initial height with respect to the terminal
shooting parameter $q(1)$. Distinct maximizing curves for the same $h$
are disjoint in the open strip. These statements hold for $C^1$ rates
without a sign or contrast restriction.
\end{theorem}
\begin{proof}
Write $x(t)=T^{-1}(t)$ and $b(t)=\sqrt{f(x(t))e^{-f(x(t))t}x'(t)}$.
The same Euler equations give
\begin{equation}\label{eq:inverse-shots}
 b'=-f(x)b,\qquad x'=b^2 e^{f(x)t}/f(x),\qquad x(h)=0 .
\end{equation}
For a sequence of connectors with $h$ in a fixed compact interval, their
initial momenta $b(h)$ are bounded above and bounded away from zero.
For the upper bound integrate the positive lower bound
$x'\ge c b(h)^2$ on $[h,h+1]$. For the lower bound choose a short
initial label interval $[0,e]$ on which the minimum $m_0$ and maximum
$M_0$ satisfy $M_0<2m_0$. Until the clock reaches $x=e$ one has
$x'(h+s)\le C b(h)^2 e^{-(2m_0-M_0)s}$, uniformly in $h$.
This integral must account for distance $e$.

Pass to a convergent subsequence of $h$ and $b(h)$. Continuous
dependence in \eqref{eq:inverse-shots} gives convergence on every finite
time interval (extend $f$ positively across the endpoints if needed).
The limiting $x$ is increasing, takes values in $[0,1]$, and has a limit
$x_\infty$. If $x_\infty<1$, take a small neighborhood $I$ of
$x_\infty$ with $2m_I>M_I$ and right endpoint strictly beyond
$x_\infty$. At a large fixed $t_0>0$ each approximating curve is in $I$
and, until it leaves on the right, its further displacement is at most
\[
      \frac{ b_n(t_0)^2 e^{M_I t_0}}{m_I(2m_I-M_I)} .
\]
Since $t^{-1}\log b(t)\to-f(x_\infty)$, we can choose $I$ also with
$M_I<2 f(x_\infty)$, then choose $t_0$ to make the bound for the limit
smaller than half the distance to the right endpoint. At this fixed
$t_0$ the same contradiction holds for the sequence. Thus $x_\infty=1$.

Choose a terminal label collar $I$ with $2m_I>M_I$. All curves in this
subsequence enter it by the same finite time and stay there. Integrating
the bound on $x'$ starting at that fixed time yields
$1-x_n(t)\le C e^{-(2m_I-M_I)t}$ there, including the limit. Since
$f$ is Lipschitz, $f(x_n(t))-f_1$ has an integrable uniform
exponential bound. Consequently $B_n=\lim_{t\to\infty}b_n(t)e^{f_1t}$
exist, are positive and finite, and converge to the corresponding $B$.
As $q=b/(f e^{-f t})$, one has
$c_n=q_n(1)=B_n/f_1\to B/f_1\in(0,\infty)$.
The parameter pairs $(h,c)$ of full connectors with $h$ in a compact
interval are therefore compact. Also
$x'(t)\sim(B^2/f_1)e^{-f_1t}$, so $w/(1-x)\to c^{-2}$.

The terminal shooting curve is real analytic in $c$ near each full
connector, including when $f$ is only $C^1$ in the label coordinate.
Here are details at the singular endpoint. Set $r=1-x$, $w=rW$ and
$Q=\log q$. On $[0,e]$ solve
\begin{align*}
 Q(r)&=\log c-\int_0^r a(1-y)(1+\log y+\log W(y))\,dy,\\
 W(r)&=r^{-1}\int_0^r
       \{e^{-2Q(y)}+a(1-y)y W(y)\log(yW(y))\}\,dy .
\end{align*}
The continuous extension at zero is $W(0)=c^{-2}$.
Fix $c_0>0$ and take $c$ in a small complex disk around $c_0$ with
a single logarithm. On a fixed closed ball of continuous complex
functions around the constant $c_0^{-2}$, bounded away from zero,
substitute the first integral into the second. The resulting map
approaches the constant function $c^{-2}$ uniformly as $e\downarrow0$,
because $\int_0^e(1+|\log y|)\,dy=O(e(1+|\log e|))$.
Its Lipschitz constant on the ball is at most $C e(1+|\log e|)$:
the change in $Q(y)$ is at most $C y\|\Delta W\|_\infty$, and the
second integrand has derivative in $W$ bounded by $Cy(1+|\log y|)$.
It is a contraction into the ball after reducing the disk and $e$.
Its iterates are holomorphic in $c$ and converge uniformly there.
Forward continuation from $x=1-e$ to $x=0$ along each full connector
preserves this analytic dependence, by ordinary local Picard iteration
away from $w=0,q=0$. In particular the initial time
$H(c)=-\log w(0;c)/f(0)$ is analytic near each such $c$.
Every nearby real parameter still has positive $w,q$ in the interior,
and gives a full connector starting at its own $H(c)$.

For fixed $h$ its compact parameter set is locally the zero set of
$H(c)-h$. Were it infinite, an accumulation point would supply a
nonempty interval of zeros by analyticity. A maximal connected interval
of zeros has endpoints in the compact parameter set. Analyticity there
extends the interval past either endpoint. This contradiction proves
finiteness and also excludes a locally constant shooting map.
On the compact parameter set for bounded $h$, $H'(c)$ consequently has
only finitely many zeros, by the same accumulation argument.

The action $J(c)=2\int_0^1q(x;c)^{-1}\,dx$ is analytic on the same
neighborhoods. Its derivative satisfies $J'(c)=-b(H(c))H'(c)$.
To see this first vary the action on $[0,1-r]$ using the Euler equation.
Its boundary term at the right is $b(T(1-r))\partial_c T(1-r)$,
which tends to zero: the integral construction gives bounded
$\partial_c\log W$ near $r=0$ by uniform analyticity, and $b(t)\to0$.
The omitted action and its derivative tend to zero by the same uniform
bound on $q^{-1}$. On a regular inverse branch the slope of $J$ as a
function of $h$ is therefore $-b(h)$. For distinct branches at a common
$h$ these slopes are distinct, since \eqref{eq:inverse-shots} has a
unique solution for the same initial data.

For precision, fix any $h_0$ and use the finitely many disjoint
parameter neighborhoods of its shots. Compactness ensures that all
nearby shots lie in these neighborhoods. If the first nonzero term of
$H(c)-h_0$ at $c_0$ has order $j$, a real analytic change of parameter
reduces it to $\pm v^j$: factor out $(c-c_0)^j$ and take the real
$j$th root of the positive analytic unit. On either side of $h_0$
the finitely many inverse branches and their actions are analytic in
$|h-h_0|^{1/L}$ for a common multiple $L$ of the orders. A pair of
distinct inverse branches cannot have identical actions on an interval,
by their distinct slopes. Analyticity now precludes accumulation of
action ties even at a critical value. Together with the finite critical
values this proves the asserted local finiteness. If two maximizing
curves meet at an interior point, splicing them there cannot improve
the maximal value. Both splices are maximizing by additivity, so
regularity matches the slopes and interior ODE uniqueness identifies
the two curves.
\end{proof}

\paragraph{Exponential survival and perturbations of the rate profile.}
For real $h$ put
\[
 P_h=\int_0^1 e^{-h f(x)}\,dx,\quad
 F_h(x)=P_h^{-1}\int_0^x e^{-h f(y)}\,dy,\quad f_h=f\circ F_h^{-1}.
\]
In coordinates $X=F_h(x)$ and $u=t-h$, the clock measure on $t\ge h$ is
$P_h f_h(X)e^{-f_h(X)u}\,dX\,du$. For $h\ge0$ the reweighting is exactly the label distribution among surviving exponential clocks. The same memoryless clock representation underlies the residual-mass analysis of LRU caching and coupon collection \cite{Cache}.
For $h<0$ the same integral identity holds for the positive measure
extended backwards. The transformation takes increasing paths to
increasing paths and multiplies all variational actions in the
unit-mass model by $\sqrt{P_h}$ in the original coordinates. It follows
that every positive $C^1$ profile is a $C^1$ limit of profiles with a
unique maximizing graph and simple connecting shots, since
$F_h\to\mathrm{id}$ in $C^1$ as $h\to0$. This is a deterministic
conclusion. A fluctuation law still needs quantitative control of
the random paths.

\paragraph{Simple shots and the Dirichlet form.}
In the action coordinates based on a maximizing branch the second
variation, divided by its positive action factor, is
$Q(\psi)=\int_0^1(\psi'^2+k\psi^2)$. Its Dirichlet realization is
nonnegative by maximality, and the potential is a compact form
perturbation because $|k(s)|\le C_f/(1-s)$. Indeed the integral of
$\psi^2/(1-s)$ on the last $e$ units is bounded by
$e\int_{1-e}^1|\psi'|^2$, and on the remaining interval use the
compact embedding of $H^1$ into continuous functions.
Vary the right shooting parameter $c$ while holding the horizontal
label fixed. In the symmetric action coordinates the resulting
normal first variation is
$g(s)=-\partial_c T_c(x(s))/(2t'(s))$, where $t(s)=T(x(s))$
on the reference branch. In each compact interior interval it
satisfies $-g''+kg=0$. To verify this, express the neighboring
stationary graphs in the fixed chart as
$(s+z_c(s),s-z_c(s))$. Their integrand is
$2d\sqrt{R(s+z,s-z)}\sqrt{1-z'^2}$.
Differentiate its first variation against any compact smooth test at
$z=0$. The transverse quadratic coefficient is $k$ and both first
derivatives of $R$ vanish on the diagonal, giving
$\int(g'\varphi'+kg\varphi)=0$. Only continuity of the mixed log
derivative is needed, since integrating it from the diagonal gives
the first transverse derivative $-2k(s)z+o(z)$ uniformly on compacts.
Since $dt/ds=d/b(t)$ and $b'=-f(x)b$, one has
$1/t'(s)=\int_s^1 f(x(v))\,dv$. Terminal analytic dependence gives
$\partial_c T_c(x)\to2/(c f_1)$, so $g(s)/(1-s)\to-1/c$.
In particular $kg$ is bounded near one, and $g'$ has a finite
endpoint limit. Also $g(0)=-H'(c)/(2t'(0))$.

Every Dirichlet null vector $v$ solves $v''=kv$ locally; its vanishing
at one gives $|v(s)|\le \|v'\|_2\sqrt{1-s}$. Hence $v''$ is
integrable near one and $v'(1-)$ exists. A solution with
$v(1)=v'(1-)=0$ vanishes identically: integration twice from one
bounds $\sup_{0<r<h}|v(1-r)|/r$ by $C_f h$ times this same finite
supremum. Ordinary linear uniqueness continues the zero solution.
Thus the terminal-vanishing Jacobi solutions in $H^1$ span the line
generated by $g$. It follows that $Q$ is strictly coercive at a
maximizer exactly when $H'(c)\ne0$. If it is degenerate, its kernel
is one dimensional; a generator can be taken strictly positive in
the interior. Indeed replacing it by its absolute value preserves
the nonnegative form and gives another null vector, and a
nonnegative solution cannot touch zero in the interior by ordinary
ODE uniqueness.

\paragraph{A family with explicit shooting data.}
One can prescribe rates in action time to check both the normalization
and the sign of the potential. Let $F(s)=1+bs$, $-1/2\le b\le1$,
$Y(s)=\int_s^1 F(r)\,dr=(1-s)(1+b(1+s)/2)$, and set
\[
 t(s)=\frac{1}{1+b}\log\frac{1+b(1+s)/2}{(1+b/2)(1-s)},\qquad
 d^{-2}=\int_0^1\frac{Y(s)e^{F(s)t(s)}}{F(s)}\,ds .
\]
Define $x(0)=0$, $x'(s)=d^2 Y(s)e^{F(s)t(s)}/F(s)$, and
$f(x(s))=F(s)$. Then $t'=1/Y$ and $x(1)=1$.
The derivative $x'$ has a strictly positive finite limit at one,
as follows by inserting the displayed logarithm; hence $f$ extends to
a positive $C^1$ profile. The raw action density in this parametrization
is the constant $2d$. Its momentum $B=dY$ satisfies
$dB/dt=-F B$, so this is indeed a stationary shot. It maximizes:
in the survival coordinate of Theorem~\ref{thm:lis-ratio-two} its
concave action is bounded above by the tangent along the shot,
including the nonnegative endpoint term in the proof of that theorem.
The theorem then gives its stability and uniqueness. Its potential
is $k(s)=-2b/Y(s)$. The limiting law is strictly above the homogeneous
one in their natural coupling for $b>0$, by testing the homogeneous
geodesic, which almost surely leaves the axis on a subinterval of
positive length \cite[Theorem~17.1, proof]{Comp}. For $b<0$ that
companion theorem gives the reverse strict comparison.

\section{Signed penalties and competing maximizing curves}
\label{sec:signed-competing}

Work in diagonal action coordinates on the unit square, writing
$u=t+N^{-1/6}w$ and $v=t-N^{-1/6}w$. Suppose the intensity is $NR(u,v)$ and
the candidate diagonal branch is stationary. In a fixed neighborhood of
the diagonal, including both endpoints, suppose that $R$ is positive,
bounded and has the uniform expansion
\begin{equation}\label{eq:tenth-signed-expansion}
 R(t+d,t-d)=1-k(t)d^2+o(d^2),\qquad k\in C[0,1].
\end{equation}
Only admissible arguments in the square are required. The coefficient
may change sign. Under the notation of the compact nonnegative-potential
theorem it is $k(t)=2(\partial_u\partial_v\log R)(t,t)$, and
$V(t,w)=k(t)w^2$. Assume strict positivity of the Dirichlet form
\begin{equation}\label{eq:tenth-jacobi}
 Q(g)=\int_0^1(|g'|^2+k g^2)\,dt
            \ge \lambda\int_0^1 g^2\,dt\quad(g\in H_0^1(0,1))
 \qquad\text{for some }\lambda>0 .
\end{equation}
This is a local hypothesis on a single branch. A sufficiently narrow
fixed open tube around the diagonal will suffice below, and no
inequality between $R$ and one is required outside it.

\begin{theorem}\label{thm:tenth-signed-tube}
For a sufficiently narrow fixed tube about the diagonal, the restricted
corner-to-corner passage length, centered by $2\sqrt N$ and divided by
$N^{1/6}$, converges to
\[
 \max_{\pi(0)=\pi(1)=0}
 \left\{|\pi|_{\mathcal L}-\int_0^1 k(t)\pi(t)^2\,dt\right\}.
\]
The maximum ranges over continuous paths and is finite and attained
almost surely. Optimal paths in the tube satisfy
$\sup_t|w_N(t)|=O_{\mathbb P}(1)$ in the transverse coordinates above.
\end{theorem}

\paragraph{Homogeneous moderate deviations on a transverse annulus.}
Write $w=M z$, where $M\ge1$ is a dyadic parameter, and
$l=M N^{-1/6}$. For a scalar $b$ define
$P^{b}$ to have constant intensity $N(1+b l^2)$, using the common
monotone marking for any finite set of $b$'s. Define
\[
 K^{b}_{N,M}(A,B)=
 \frac{H^{b}(A,B)-2\sqrt N(t-s)}{M^2 N^{1/6}},
 \qquad A=(x,s),\ B=(y,t)
\]
at physical positions $(s+lx,s-lx)$ and $(t+ly,t-ly)$.
On any fixed compact set of endpoints with $t-s\ge h>0$ and any
fixed finite set of $b$'s, for every $\eta>0$ we have
\begin{equation}\label{eq:tenth-moderate-box}
 \mathbb P\left\{\max_b\sup_{A,B}
 \left|K^b_{N,M}(A,B)-b(t-s)+\frac{(y-x)^2}{t-s}\right|>\eta\right\}
 \le C(1+M)^C e^{-cM^2},
\end{equation}
for all sufficiently large $M,N$ with $l$ sufficiently small.
Constants and the required upper bound on $l$ may depend on the
fixed compact set, $h,\eta$ and scalar levels.

Here are details of uniformity in this estimate. The exact homogeneous square-root shape is
\[2\sqrt{N(1+b l^2)}\sqrt{(t-s)^2-l^2(y-x)^2}.\]
After subtracting the tangent and dividing by $M^2 N^{1/6}
=\sqrt N l^2$, Taylor's formula gives the displayed deterministic
kernel up to $O_h(l^2)$, uniformly. Partition the four endpoint
coordinates $(x,s,y,t)$ into boxes of side $1/M$. At the center
of each box apply an area-preserving diagonal linear map (and a
translation) making the reference physical chord diagonal, after
scaling the cloud to unit intensity. Its two stretches before intensity
scaling are $a$ and $a^{-1}$ with $|a-1|=O_h(l)$.
Varying an endpoint by $1/M$ in its
$z$-coordinate produces a physical transverse change $O(l/M)$.
Varying its time by $1/M$ contributes another $O_h(l/M)$ to the
transverse difference after this diagonal map, since $a-a^{-1}=O_h(l)$.
After scaling to unit intensity these are $O_h(N^{1/3})$, one fixed
number of KPZ spatial units; the time coordinates lie in a fixed
compact set with a positive time gap. Both endpoints therefore
range over a single compact set in the homogeneous landscape
normalization, with the same compact set for every box. The exact
shape and its reference tangent differ by $O_h(N^{1/6})$ within
such a box, including the moving initial endpoint. The exponential
bound of \href{https://arxiv.org/abs/2104.08210}{Dauvergne--Vir\'ag,
Theorem 13.8(3), (13.7)} bounds the probability of a shape error
$\eta M^2N^{1/6}/2$ on a box by $C e^{-c M^2}$.
There are at most $C(1+M)^4$ boxes. This proves
\eqref{eq:tenth-moderate-box}, with no power of $N$ in the prefactor.

\paragraph{A uniform annular exclusion.}
There are numbers $\delta,c,C>0$, an integer $j_0$ and a fixed
$\beta>0$ such that, for all large $N$ and $M=2^j$, $j\ge j_0$,
$M N^{-1/6}\le\delta$, the probability that an actual increasing
polygon with $1\le\|z\|_\infty\le2$ has normalized
weight at least $-\beta M^2$ in the original $N^{1/6}$ units
is at most $C(1+M)^C e^{-cM^2}$.

We give the deterministic compactness argument establishing the
finite estimates needed for this assertion. On $|z|\le2$ the actual
cloud lies in the scalar cloud with a fixed $b_0>4\|k\|_\infty+2$
for small $l$. Consider polygons of actual normalized weight divided
by $M^2$ at least $-\beta$. The fields in
\eqref{eq:tenth-moderate-box} can be requested on arbitrary positive
time gaps, and on the extended homogeneous plane. In the limit where
their errors vanish, such polygons have a uniform modulus of
continuity. To see this, if two visited sites $C,D$ have time separation
at most $h$, add homogeneous $b_0$-segments from the fixed site
$(0,-1)$ to the initial endpoint and from the terminal endpoint to
$(0,2)$. Their
normalized weights are bounded below by the separated-time estimates.
The outer terms from the sentinels to $C,D$ are bounded above, so the
$C$-to-$D$ homogeneous value must be bounded below by a constant
independent of $h$. For a separated-time upper bound for this short
piece, add two more $b_0$ segments of duration $h$, starting at the
same spatial position as $C$ a time $h$ earlier and ending at the
same spatial position as $D$ a time $h$ later. Their normalized weights
are bounded below by $b_0h$ minus the field error. The longer central
segment has duration in $[2h,3h]$. Superadditivity and
\eqref{eq:tenth-moderate-box} give an upper bound
\[
 3b_0h+O(\text{field error})
       -\frac{|z(C)-z(D)|^2}{3h}
\]
for the original central piece. Thus any subsequential polygon limit
under convergence of the separated-time fields is continuous, and the
polygons are equicontinuous in that subsequential limit. The use of
sentinels removes any exception for visits at the initial or final time.

Now take a uniformly convergent subsequence of such polygons, with
limit $g$, $1\le\|g\|_\infty\le2$ and $g(0)=g(1)=0$. For each fixed
fine partition of time with mesh $h$, enlarge the graph of $g$ on a
cell by a small spatial and temporal buffer. On this box the local
relative change in density, divided by $l^2$, tends uniformly to
$-k(t)z^2$ by \eqref{eq:tenth-signed-expansion}. Bound the actual
polygon on that cell from above by the unrestricted scalar passage
whose $b$ rounds the supremum of $-k(t)z^2$ on the enlarged box
upwards with a rational margin. Its endpoints are the actual points
of the polygon at the interface times. Applying
\eqref{eq:tenth-moderate-box} on each cell and sending the buffers
and mesh to zero gives the upper bound
\[
  -\int_0^1 k(t)g(t)^2\,dt
  -\sup_{\mathcal P}\sum_{[s,t]\in\mathcal P}
                       \frac{(g(t)-g(s))^2}{t-s}
   =-Q(g).
\]
Here the last supremum is the Dirichlet integral for $H^1$ paths and is
infinite otherwise, by convergence of piecewise-linear interpolations
on nested refinements. Positivity \eqref{eq:tenth-jacobi} implies
$\int |g'|^2\le(1+\|k\|_\infty/\lambda)Q(g)$. Since
$\|g\|_\infty\ge1$ and $g(0)=0$, $Q(g)\ge
(1+\|k\|_\infty/\lambda)^{-1}=:\kappa$ for any finite-energy
candidate. Taking $\beta=\kappa/2$ yields a contradiction.

For clarity, only a fixed finite set of field estimates is used in
the probability bound, although the compactness proof uses all
refinements. Exhaust the required positive-gap compact sets, rational
levels (including $b_0$) and inverse error tolerances by a nested
countable list. If no finite initial list, threshold on $M,N$, and
small fixed bound on $l$ ruled out every offending polygon, there
would be configurations satisfying the first $j$ requirements,
$M,N\ge j$, $l\le 1/j$, and still containing such a polygon.
The preceding subsequence argument contradicts this. Thus a fixed
finite list suffices. Its failure probability is bounded by a finite
sum of \eqref{eq:tenth-moderate-box}. All constants are consequently
independent of the dyadic index and the underlying intensity.

\paragraph{Return to the fluctuation scale.}
Take the fixed physical tube $|u-v|/2\le\delta$ about the diagonal,
narrowing it to stay within the regular coordinate chart. The sum
of the annular bounds over $2^j\ge K$ tends to zero as $K\to\infty$.
The final annulus still covers its part inside the fixed tube.
A tight lower bound on the centered restricted optimum is available
without invoking any localization assumption. For large fixed $R_0$
and then fixed $a>2+\sup_{|w|\le R_0,t}|k(t)w^2|$, take a scalar
cloud of intensity $N(1-aN^{-1/3})$. A homogeneous maximizing polygon
from corner to corner stays in $|w|\le R_0$ with arbitrarily high
limiting probability as $R_0\to\infty$: for each fixed $a$ its
centered metric and geodesic have the standard homogeneous limit
with deterministic temporal shift, and the geodesic distribution
in this limit does not depend on $a$. On this event its points are
retained by the actual cloud by \eqref{eq:tenth-signed-expansion};
its centered value divided by $N^{1/6}$ is tight for this fixed $a$.
Combining this lower bound with the annuli proves tightness of the
whole restricted optimizer in the $w$-coordinate.

On fixed strips the proof of the continuum potential theorem now
applies with both signs of scalar gain. In detail, use one marked
Poisson process in space and intensity to nest the scalar clouds with
intensities $N(1-aN^{-1/3})$ for all rational $a$, positive or negative.
The scalar-coupling proof applies to a pair of levels by designating
the more intense cloud as reference. Their relative deletion probability
is $|a-a'|N^{-1/3}+O(N^{-2/3})$; both centered metric marginals and
their common limit are therefore as before. A finite lower comparison
on any prescribed finite-length landscape path uses the worst scalar
on its small buffered cells. Their concatenated polygons are
near-optimal for the most intense of the finitely bounded scalar
levels, so compactness for this homogeneous cloud justifies the same
buffer argument. This supplies the lower bound for every finite-length
path, without assuming the resulting variational maximum is initially
finite. For the upper bound use the tight strip just proved and on
that strip dominate by a single constant scalar gain. Its nearly
optimal paths obey the homogeneous compactness estimate. Taking the
best scalar on successive buffered cells gives the reverse bound and
an attaining path as in the nonnegative case.

One precise way to combine the last probabilistic localization step
with the pathwise variational comparison is to take a joint weakly
convergent subsequence of the scalar fields, the maximal path and
the normalized value. The values are tight: the lower bound was
just proved, and on a tight spatial strip a fixed more intense
homogeneous cloud gives a tight upper bound. The paths are tight in
the uniform topology by the strip argument followed by homogeneous
near-optimal compactness. In a Skorokhod representation their uniform
limit and all the scalar limits can then be used simultaneously.
The upper comparison holds on each sample in its eventual bounded
strip (take the countable union over integer strip widths). The
lower comparison works on the same event for every finite-energy
candidate. This proves Theorem~\ref{thm:tenth-signed-tube}.

\paragraph{Moments for a single tube.}
For a positive normalized threshold $y$ choose a small fixed $a>0$.
On $\|w\|_\infty\le a\sqrt y$ within the tube, the intensity is
at most $N(1+C a^2 y N^{-1/3})$, since $(R-1)_+\le C d^2$.
Choose $a$ so small that its homogeneous gain in the normalized
center is at most $y/2$. This homogeneous upper cloud can be capped
at $N(1+C\delta^2)$, so that all its natural height scales remain
comparable to $N^{1/6}$. Its point-to-point upper tail is at most
$Ce^{-cy}$ by the same one-point Poisson bound. The remaining annuli
have $M\ge a\sqrt y/2$ and hence contribute at most $Ce^{-c'y}$
for large $y$. For a lower comparison choose a homogeneous maximizing
path before looking at its marks. Its physical transverse maximum
$W=\max|u-v|$ satisfies $\|W\|_p\le C_pN^{-1/6}$ by
\href{https://arxiv.org/abs/1804.07843}{Hammond--Sarkar, Theorem 2.6},
and its length $H$ satisfies $\|H\|_p\le C_p\sqrt N$. Within the tube
thinning to $\min(1,R)$ deletes at most $C H W^2$ points in conditional
mean. The conditional Bernoulli moment bound and H\"older's inequality
give $O_p(N^{1/6})$ for the $L^p$ norm of the lost count, with the
constant depending only on $p$ and the tube. Escape of the homogeneous
geodesic from the fixed tube has probability $O_D(N^{-D})$ for every
$D$, by the same transversal bound. The deterministic nonnegativity of
the restricted maximum and the homogeneous Poisson moment bound then
control its negative tail in every fixed $L^p$. Therefore convergence
holds with every finite absolute moment.

\section{Terminal extension of the coercive annular argument}
This section combines the signed moderate-deviation argument
of the preceding section with a vertical change of clock coordinate near the terminal corner.
Let a stationary branch have regular action coordinates on the open
square. Assume $R(s,s)=1$, both first log derivatives vanish there,
and $K=\partial_u\partial_v\log R$ is continuous on interior
diagonal tubes up to the initial corner. Suppose on $0<u,v<1$
(or on the fixed diagonal tube used below)
\[
 |\partial_v\log R(u,v)|\le C_f |u-v|/(1-v).
\]
For a smooth positive Luce profile and a successful regular shot
with $q$ bounded above and below this follows from
$x'=O_f(1)$, $t'(v)=O_f((1-v)^{-1})$ and the Lipschitz rate $f$.
Let $k(s)=2K(s,s)$. Assume the full Jacobi form is coercive in gradient norm:
\[
 Q(g)=\int_0^1 (|g'|^2+k g^2)\,ds\ge \lambda \int_0^1|g'|^2\,ds,
 \qquad g\in H^1_0(0,1),\qquad \lambda>0 .
\]
It suffices instead that $Q(g)\ge\lambda_0\|g\|_2^2$. Indeed
$|k|\le C_f/(1-s)$; on a collar of width $\delta$, the terminal condition
gives $\int_{1-\delta}^1 |k|g^2\le C_f\delta\int |g'|^2$ by
Cauchy--Schwarz, and away from the collar $|k|\le C_f/\delta$.
Absorb the first term with $\delta$ small and use the $L^2$ gap
for the rest. No smallness of $C_f$ is assumed.

Set $h=1-s$, $z=N^{1/6}(u-v)/2$ and $\beta=1/4$. The weighted excursion $W$ is the supremum along a polygon of $|z|/h^\beta$, taking its continuous terminal value zero. The last straight polygonal segment makes this convention valid. We first estimate crossings close to the terminal corner.

\paragraph{An integrable vertical envelope.}
The analysis of the successful shot gives, for a fixed regular branch, $x'(u)\le C$, $t'(v)\le C/(1-v)$, and
\[
 |\partial_v\log R(u,v)|
 =|f(x(v))-f(x(u))|t'(v)\le C_f |u-v|/(1-v).
\]
Here $x(v)$ means the inverse horizontal action coordinate at the
numerically equal action coordinate $v$ on the stationary diagonal.
In particular
$|V(s,z)|=|2K(s,s)|z^2\le C_f z^2/(1-s)$.
All statements about vertical envelopes concern the interior; a
vertical endpoint of zero Lebesgue measure is immaterial.

For a dyadic $j\ge1$ consider $j\le W\le2j$ and write
$a=jN^{-1/6}$. Necessarily $a\le1$, since on the unit square
$|u-v|/2\le h$. Let $b=a^{4/3}$ and $r=1-v$. At every point of this
weighted strip, $D=|u-v|\le4a h^\beta$ and $h\le r+D/2$.
Consequently $D\le C(a r^\beta+b)$: distinguish $D\le2r$ and
$D>2r$. If $v>u$, integration of the derivative bound from $u$
to $v$ gives $|\log R|\le C_f D\log(1+D/r)$.
For $u>v$, integrating $(u-y)/(1-y)$ over $v\le y\le u$ bounds
$|\log R|$ by $C_f \min(D,D^2/r)$, since that integrand is
at most both $1$ and $D/r$. Therefore there are reciprocal envelopes
$g_a(v)^{-1}\le R(u,v)\le g_a(v)$ on this strip, where
\[
 \log g_a(1-r)=
 \begin{cases}
 C_f a^2r^{-1/2},&b\le r\le1,\\
 C_f b[1+\log(b/r)],&0<r<b .
 \end{cases}
\]
The same envelopes hold whenever $W\le2j$, without the lower bound
on $W$. Define $E_a(r)=\int_{1-r}^1(g_a-1)\,dv$.
Uniformly for sufficiently small $a$ depending on the branch,
\begin{equation}\label{eq:tenth-envelope}
 E_a(r)\le
 \begin{cases} C_f a^2\sqrt r,&r\ge b,\\
 C_f b^2,&r<b.
 \end{cases}
\end{equation}
Indeed $a^2 r^{-1/2}\le b$ in the first range. In the second,
$\int_0^b(e^\gamma(b/r)^\gamma-1)\,dr
=b(e^\gamma/(1-\gamma)-1)\le C\gamma b$ with
$\gamma=C_f b<1/2$ for $a$ sufficiently small. Use $a^2\sqrt b=b^2$.
The lower-envelope deficit satisfies the same bounds.

\paragraph{Score of a weighted annulus.}
Every path in that annulus is dominated by a Poisson cloud of
intensity $Ng_a(v)$, by thinning on its strip. Put $G(v)=\int_0^v g_a$,
$v'=G(v)/G(1)$ and $N'=NG(1)$. This is homogeneous intensity $N'$
on the unit square, $1\le N'/N\le1+C_f a^2$. A crossing
$|z|=jh^\beta$ has untransformed coordinates
\[
        u=1-h\pm a h^\beta,\qquad v=1-h\mp a h^\beta.
\]
They are admissible only if $h\ge b$. At that crossing $r=1-v\le2h$.
Since $1-v'=(r+E_a(r))/G(1)$, equation \eqref{eq:tenth-envelope} gives
$|v'-v|\le C_f a^2 h^{1/2}$. Thus the transformed half-separation
is at least $c a h^\beta$, at most $C a h^\beta$.

Use dyadic $H\le h\le2H$ with $H\ge b/2$, $H\le1$, and fix a
crossing sign. Extend by homogeneous maximal chains from
$(-1,-1)$ to $(0,0)$ and from $(1,1)$ to $(1+H,1+H)$.
At any transformed crossing the prefix and suffix horizontal and
vertical displacements from their respective sentinels have sizes
comparable to $1$ and $H$, respectively. In particular no rectangle
has a degenerating aspect ratio, even for near-boundary crossings.
The square-root sum via the crossing has a deficit at least
$c\sqrt{N'} a^2 H^{2\beta-1}$ from the straight sentinel-to-sentinel
shape. Indeed a rectangle with half-separation $y$ and mean side
length $l$ has shape $2\sqrt{N'}\sqrt{l^2-y^2}
\le2\sqrt{N'}l-\sqrt{N'}y^2/l$; use the suffix with $l\le CH$.
Subtracting the two extension centers leaves the comparison
$2\sqrt{N'}-c j^2 H^{-1/2}N^{1/6}$. The oversampling gains only
$2(\sqrt{N'}-\sqrt N)\le C_f j^2 N^{1/6}$.
Choose $h_0(f)>0$ small enough that at least half the deficit remains whenever $h\le h_0(f)$. We apply the crossing estimate only for these terminal crossings and choose $a$ small enough to preserve the separation after transformation.

Here is a detailed cover of the transformed crossing curve, allowing
$g_a$ to diverge at the upper edge. On the admissible subinterval
of $H\le h\le2H$ the two functions $u(h),v(h)$ are monotone, since
$a h^{\beta-1}\le1$. The admissible set is an interval for each sign.
The total variation of $u-v$ there is $O(a H^\beta)$.
As a function of $v$, the derivative of $v'-v$ is $g_a/G(1)-1$,
and its absolute integral over this range is at most
\[
 E_a(\min(4H,1))+(G(1)-1)C H
      \le C_f a^2 H^{1/2}.
\]
Moreover $u,v'$ are monotone with total variation $O(H)$, including the
correction just bounded because $a H^\beta=O(H)$ whenever $H\ge b/2$.
Use the nonnegative variation measure
\[
 |d(u-v')|+\frac{a H^\beta}{H}(|du|+|dv'|).
\]
Its total mass is $O(a H^\beta)$ and it has no atoms. Split the crossing
curve into at most $C(1+j H^{-5/12})$ consecutive pieces of measure
at most $(N')^{-1/6}H^{2/3}$. At a reference point of each piece,
apply the area-preserving dilation $(x,y)\mapsto(\lambda x,y/\lambda)$
rectifying the sentinel-to-reference ray, separately for the prefix
and the reflected suffix. The aspect ratios above bound $\lambda$
and its inverse; also $|\lambda-\lambda^{-1}|\le C a H^\beta/H$.
The variation measure therefore controls the transformed coordinate
difference across the piece. This difference is at most
$C(N')^{-1/6}H^{2/3}$. That is the transverse KPZ unit in the suffix
of length $H$, and is no greater than its prefix counterpart.
Thus one fixed positive-time compact set of Dauvergne--Vir\'ag
endpoints suffices for each piece after the respective time scalings
by $H$ and by $1$. Exact rectangle shapes differ from transformed
tangent centers by a bounded multiple of the corresponding edge unit.
All constants in the exponential rectangle supremum bound (13.7)
are uniform: the suffix parameter $\sqrt{N'}H\ge c\sqrt N\, b
=c j^{4/3}N^{5/18}$ tends to infinity uniformly whenever $j\ge1$.
The extension lengths obey the same bounds with their own centers.

It follows, for each admissible dyadic $H$ and score level $y$ in
original global edge units, that the probability of such a crossing
on a path scoring at least $2\sqrt N+yN^{1/6}$ is bounded by
\[
 C(1+jH^{-5/12})\exp[-c(y+c'j^2H^{-1/2})],
 \qquad y+c'j^2H^{-1/2}\ge0 .
\]
The prefix centered errors have global edge unit $O(N^{1/6})$;
the suffix unit is smaller, $O(N^{1/6}H^{1/3})$. Summation over the
dyadic $H$ meeting $h\le h_0(f)$ and both signs gives $C e^{-c_1 j^2-c_2 y}$ for $y\ge0$,
and $C_K e^{-c_1j^2}$ at $y=-K$ for sufficiently large $j$.
The polynomial cover is absorbed by the additional exponential decay
in $H^{-1/2}$. These estimates exclude terminal crossings. The remaining annuli require the full Dirichlet form.

\paragraph{Moderate weighted excursions.}
Restrict paths to a fixed sufficiently narrow branch tube, and set
$M\le W\le2M$, $a=M N^{-1/6}$, $b=a^{4/3}$ as above.
Inside a physical tube of half-width $\rho$, $a\le\rho^{1-\beta}$:
the crossing half-separation $d=a h^\beta$ satisfies $d\le h,\rho$.
Thus $a$ can be made arbitrarily small. The vertical envelopes and
their integrals remain valid with the constants of the given branch,
requiring only $C_fb<1/2$ for the boundary integral.
Write $G(v)=\int_0^v g_a$ and
$E(v)=(G(v)-v)/a^2$. Then $E$ is deterministic and nondecreasing,
$\|E\|_\infty\le C_f$ and
\[
 E(1)-E(1-\eta)\le C_f(\sqrt\eta+\sqrt b).
\]
It is equicontinuous as $a\downarrow0$, since its derivatives on
$[0,1-\eta]$ are bounded by $C_f/\sqrt\eta$ for small $a$.
The master in coordinates $(u,G(v))$ is homogeneous of intensity $N$;
it dominates all points of every candidate restricted to its weighted
strip and to the branch tube. It can be jointly constructed with the
finitely many scalar clouds by a common Poisson height marking.
One may extend $G(v)-v$ constantly outside $[0,1]$ for use with
homogeneous sentinels.

First exclude weighted maxima at remaining times $h$ smaller than
a fixed $h_0(f)>0$. The weighted-shell proof gives shape deficit at
least $c M^2h^{-1/2}$ in edge units and oversampling gain at most
$C_f M^2$. For $h<h_0$ the former exceeds twice the latter, so
its same annular tail bound holds, $C_f e^{-c_f M^2}$, even for
threshold $-\nu M^2$ with a sufficiently small fixed $\nu>0$.
In using the bound $|v'-v|\le C_f a^2 h^{1/2}$ at the crossing,
take the tube narrow enough that $C_f a< c$; this preserves a
fixed fraction of the half-separation $a h^\beta$. Thus
$M^{-1}z$ has a value of magnitude at least $h_0^\beta$
at some time on every remaining candidate.

Use the separated-time finite moderate-box estimates in the signed
annular proof also for the $G$-transformed homogeneous master. On
any fixed separated-time compact, the transformed moderate coordinates
of a point $(z,s)$ with physical separation $a z$ are
\[
        z'=z-aE(v)/2,\qquad s'=s+a^2 E(v)/2.
\]
These are in a fixed compact, the first differs from $z$ by $O_f(a)$
and the second from $s$ by $O_f(a^2)$. After subtracting the original,
rather than transformed, tangent the master moderate score between
two sites is consequently, up to the prescribed finite tolerance
and a term tending uniformly to zero,
\[
 E(v_2)-E(v_1)-\frac{(z_2-z_1)^2}{s_2-s_1}.
\]
This assertion applies to each sequence $a\downarrow0$ and every
fixed positive separation. It follows directly by using the
uniform scalar moderate estimate at the transformed endpoints with
level zero, and adding their exact tangent difference. The same
exponential tail bound covers this extra master field.

Suppose now there were an offending sequence of paths reaching
$M^{-2}$ times edge-centered score at least $-\nu$, with $M,N\to\infty$,
$a\downarrow0$, and with all separated-time moderate-box errors
tending to zero. They stay in $|z|\le2$ in moderate coordinates.
The sentinel compactness from the signed annular argument applies
directly in transformed coordinates: prepend and append homogeneous
chains at separated times, and use the homogeneous upper bound
through any two path points padded by gaps of length $h'>0$.
The transformed total centered score is at least $-\nu-C_f$ since
the tangent adjustment is bounded. Consequently the homogeneous
parabola bounds imply equicontinuity in the transformed time and
space; the $o(1)$ changes of coordinates give it in the originals.
Thus take a uniform limit $g$ with endpoints zero,
$|g(s)|\le2(1-s)^\beta$, and
$\|g\|_\infty\ge h_0^\beta$ from the excluded early-collapse event.

Fix $0<\eta<1$. On the prefix $[0,1-\eta]$ use arbitrarily fine
separated-time partitions and the scalar upper comparisons with
local coefficient $-k(s)z^2$ from the signed annular proof. This
bounds the limiting moderate score of the prefix from above by
$-\int_0^{1-\eta} (|g'|^2+k g^2)$, with value $-\infty$ if it
has infinite prefix energy. At the remaining single suffix, use
the separated-time master estimate above. Its contribution is at
most $C_f\sqrt{\eta}-g(1-\eta)^2/\eta$ in the limit (the original
vertical coordinate at the cut tends to $1-\eta$).
Drop the nonpositive parabola, and then let $\eta\downarrow0$.
The potential integral is absolutely bounded because
$|k|g^2\le4C_f(1-s)^{-1/2}$. A finite lower score forces finite
kinetic energy, and we obtain the upper bound $-Q(g)$.
But $Q(g)\ge\lambda\|g\|_\infty^2\ge\lambda h_0^{2\beta}$, a
contradiction when $\nu$ is smaller than this. As in the compact annular argument, exhaustion by rational scalar levels, positive-gap
compact sets and inverse tolerances proves that finitely many
uniform moderate-box requirements suffice to exclude those paths
for all $M,N$ sufficiently large and $a$ sufficiently small. Their
failure probability is $C_f(1+M)^{C_f}e^{-c_fM^2}$. Combining with
the terminal crossing estimate yields the claimed weighted confinement
inside a narrow regular branch tube.

For positive moments, the unrestricted $G$ master upper comparison
on each annulus has centered gain $\le C_f M^2$ and the homogeneous
one-point upper tail. For score levels $y\ge 2 C_f M^2$ use that
comparison; for $0\le y<2C_fM^2$ use the annular exclusion just
proved. Both give bounds summable in $M$ and all powers of $y$.
For a lower competitor in a restricted fixed branch tube, subdivide
early diagonal squares if needed so their diameters are below the tube
width, then use the dyadic terminal-square lower construction of \cite[\S\S11,16]{Comp}, applied to $\min(1,R)$. In particular $|1-R|\le C_f|u-v|^2/l^2$ on $[1-2l,1-l]^2$ by the mixed derivative estimate. Stop the dyadic sum at $Nl^2<1$.
The constants depend on the fixed tube width and the profile, as allowed.

\paragraph{One-sided cutoff and terminal limit.}
Use the fixed closed convex tube $|u-v|\le2\rho$ in this branch's
own physical action coordinates, with $\rho$ sufficiently small in
the moderate argument. Set the response to zero for counted points
outside it, before or after capping. Since both corners belong to the
tube and it is convex, interpolating consecutive counted vertices
and the endpoints yields exactly the restricted polygon; an
unrestricted passage in the zero-extended density has the same value.
For a tube open on its lateral edge the value is identical almost
surely since that deterministic edge has zero intensity. This zero
extension has no effect on the critical expansion on bounded
transverse strips, which eventually lie strictly inside the tube. Choose an even continuous cutoff $0\le\phi\le1$,
nonincreasing as a function of $|z|$, one on $[-1,1]$ and zero
past $[-2,2]$. Set
\[
 R_M=\min(R,1)+\phi\big(z/(M h^\beta)\big)(R-1)_+ .
\]
This is at most $R$ pointwise and agrees with the true response in the
whole strip $W\le M$. A confined optimum of the true process is therefore
also an optimum for its thinned, capped response inside the branch
tube. Hence the two passage values agree with high probability as $M$
increases. For fixed $M$ the limiting local potential is
$V_M=V_+-\phi V_-$ for $V=k(s)z^2$. Its negative part is bounded
uniformly in $z$ by $B_M(s)=C_f M^2(1-s)^{-1/2}$.

For fixed $M$ and cutoff $0<\delta<1/2$, $R_M$ is bounded above by
$1+C_{f,M,\delta}N^{-1/3}$ on $v\le1-\delta$ in the branch tube.
Indeed on its positive excess support the vertical envelope applies
with $a=M N^{-1/6}$, and elsewhere $R_M\le1$. Leave the prefix
zero outside the tube. Below the cutoff use that scalar master and
the compact potential theorem: the zero extension has no effect on
the expansion on bounded transverse coordinates. The capped pinned prefix and the capped prefix with homogeneous terminal reset have the prescribed two continuum limits. The pinned value has its restricted-prefix law. Releasing the tube after the cutoff for the
homogeneous upper bound only enlarges that comparison.

For the actual capped terminal contribution use an upper and a lower
comparison. For the upper bound replace the density on $v>1-\delta$
by $g_a(v)$, which dominates: if $R_M>1$ then its position lies in
$W\le2M$. Absorb this density into the vertical coordinate on this
slab by integrating the vertical upper density from the cutoff, keeping the earlier coordinates fixed; the normalized tangent shift is
$O_f(M^2\sqrt\delta)$ and the transverse shift is $o(1)$ for fixed
$M,\delta$. For a lower bound concatenate the true capped pinned
prefix with the dyadic terminal-square chain. Since
$R_M\ge\min(1,R)$, this chain after restoring tangent center costs
$O_p(\delta^{1/3}+N^{-1/6})$ in each finite norm. For $\delta$ small
the whole terminal square is inside the fixed branch tube.
Thus it remains to compare the two continuum terminal operations.

Adding $B_M(s)$ to $V_M(s,z)$ makes it nonnegative. Its upper bound
is $C_f z^2/(1-s)^2+B_M(s)$. The singular terminal reset lemma applies
unchanged with this additional integrable time-only majorant:
all connector and concatenated terminal-geodesic costs acquire at
most $\int_{1-\delta}^1 B_M=O_f(M^2\sqrt\delta)$. Fixed-cut
adding/subtracting a time-only function changes the penalized value by
the corresponding deterministic integral. Hence the pinned and upper
reset continuum values for $V_M$ both converge as $\delta\downarrow0$
to its full finite-length-path variational value $Z_{V_M}$. The
prelimit sandwiches give the same limit in distribution.
As $M\uparrow\infty$ the quantities $Z_{V_M}$ increase to $Z_V$:
for each candidate with finite directed length, $W<\infty$ by its
$1/2$-H\"older bound and the cutoff eventually agrees along the
entire path. Variational suprema therefore commute with this monotone
limit. Tightness and the proved confinement ensure the limit is a
finite random variable, and the uniform moments proved above provide
all finite absolute moment convergence. The next section assembles the contributions of the global maximizers.

\paragraph{Joint finite-slab limits and excision of common endpoints.}
For fixed $M,\delta$ the capped pinned prefix and the cap with a
homogeneous terminal replacement can be analyzed using one scalar
marked master in the transformed rectangle. The vertical upper-envelope
map is the identity on the prefix. Take the master on a deterministically
larger square and read both fields from its prefix marks, with independent
master points on the new homogeneous terminal slab. The scalar natural
coupling and the pathwise mesh upper/lower comparisons give both
fixed-cut limits on the same limiting landscape, including a moving
upper endpoint. The actual lower terminal chain can be retained by
disintegration conditional on these fields, or given its correct
conditional coupling independently of the common prefix; its norm
bound suffices. Consequently normalized full and pinned scores have
iterated difference tending to zero in probability, and in each
finite moment norm by the uniform bounds. One explicit proof works
first at fixed $M$: the negative part of full minus pinned is bounded
by the moment-controlled terminal chain, and the mean difference is
at most the mean difference of the upper and pinned comparisons
plus $C_f M^2\sqrt{\delta}$. The two continuum reset values converge
on the same landscape, with UI inherited from comparison norms for
fixed $M$ (the one-sided cap is below full). The upper comparison's
positive moments are bounded for fixed $M$ uniformly down to
$\delta=0$ because on the entire square it is dominated by the
vertical master $g_{M N^{-1/6}}$ (on the prefix the cap has positive
excess only in the weighted strip), with homogeneous tangent excess
$O_f(M^2N^{1/6})$; the lower tail is bounded by the pinned plus
terminal chain. The pinned prefix also has uniform finite moments:
use the same full-square master for an upper bound on the prefix,
centering its comparator at its actual separate rectangular shape,
whose gain over its prefix tangent is $O_f(M^2N^{1/6})$ for
$\delta<1/2$; use concatenated diagonal sub-squares for a lower
bound as in the reset lemma. Alternatively use the general upper-minus-
lower joint bound together with the three uniform magnitude estimates.
Then increase $M$: the true full and capped full agree except on an
event of probability tending to zero by confinement, and have
uniform larger moments (for the capped lower tail use its diagonal
minorant). Thus the true full score admits an approximation by the
fixed-cap pinned prefix, arbitrarily accurate in iterated norms.

To excise the initial endpoint as well, the same
fixed-cap comparisons apply there after reversing both physical
coordinates on a short initial interval. There $k$ is locally
bounded, and the capped positive gain in $W\le2M$ is bounded by
$C_f M^2N^{-1/3}$ uniformly in a sufficiently short initial slab;
a constant vertical upper envelope has normalized gain $O_f(M^2\eta)$
on an initial slab of width $\eta$. For a lower comparison prepend
the true diagonal chain in its square. The nonnegative endpoint
lemma also applies after time reversal, using the same time-only
additive majorant for a signed potential. Therefore at fixed caps
the centered two-ended full scores can be jointly approximated by
centered point-to-point passages trimmed at both diagonal ends in
the iterated order $N\to\infty$, cuts tending to zero, caps growing.
For any finite family of disjoint trimmed stationary-curve segments,
the corresponding original Poisson configurations are independent
when restricted to disjoint fixed physical neighborhoods. In a
single branch chart and for fixed cuts/cap, the planar scalar
compactness bounds put all near-optimal polygons in bounded
transverse units with arbitrarily high limiting probability, so
restricting to such a neighborhood changes no trimmed value with
probability tending to one. Independent trimmed branches and their
individual joint endpoint approximations supply independence of
the full limiting branch scores. For joint moving-endpoint lower continuity one may
also use the continuum three-piece estimate directly: polygonal
landscape geodesic concatenations of length bounded below and endpoints
fixed on the diagonal at time $1-e$ have a common $1/2$-H\"older
bound after extension to sentinels, as long as the moving endpoints
and initial times remain in the respective compact separated sets.
Consequently $|\pi(s)|^2/(1-s)\le C$ uniformly over such terminally
pinned paths up to $1-e$. The terminal $\delta$-part of their signed
potential integrals is at most $C_f C\delta$, uniformly for all fine
interior meshes and $e$. This last independence statement requires actual
disjointness of the trimmed curves or a separate argument at shared
interior points.

\section{The global limit for stable branches}\label{sec:all-branches}

The preceding estimates give the stable part of Theorem~\ref{thm:main}. More generally, suppose a bounded continuous density on the unit square has exactly
$m<\infty$ global maximizing curves. In a possibly different vertical
or horizontal coordinate for each branch, suppose each has a regular
increasing action chart on a closed tube reaching both endpoints, meeting the compact or weighted terminal estimates above and having a strictly positive Dirichlet form. All charts are
coordinatewise increasing, and all have the same total action
$2J$, so the scaling parameter for intensity $n\rho$ is $N=nJ^2$.
Assume the open curves are pairwise disjoint. For regular positive
charts this follows whenever every maximizer is a smooth extremal:
at a putative intersection swapping optimal prefixes yields another
maximizer, so the tangent directions must agree by the corner
condition. Local uniqueness of the extremal ODE then identifies the
two curves. Then the normalized global maximum converges to
\begin{equation}\label{eq:tenth-competing-law}
 \max_{1\le j\le m}\ \max_{\pi(0)=\pi(1)=0}
 \left\{|\pi|_{\mathcal L_j}-\int_0^1 k_j(t)\pi(t)^2\,dt\right\},
\end{equation}
where $\mathcal L_j$ are independent directed landscapes. The
convergence includes all finite absolute moments. Bounded continuous
density in the common square is sufficient here; more generally one
may assume directly the macroscopic localization with superpolynomial
error established in the next paragraph for continuous densities.

Here is the macroscopic localization in detail. Parametrize completed
monotone curves by the sum of their original coordinates. They form
a compact equi-Lipschitz family. On a segment the shape is bounded by
$2\sup\sqrt\rho\,\sqrt{\Delta x\Delta y}$, with the supremum over
the physical rectangle between its endpoints. Such sums on dyadic
partitions are continuous, decrease upon refinement by Cauchy--Schwarz,
and converge pointwise to the action by uniform continuity of $\rho$
and Lebesgue differentiation. The closed complement of the neighborhoods
of the $m$ optimal curves has a strictly smaller maximum action.
By compactness the same gap, reduced by a fixed factor, holds for a
sufficiently fine fixed dyadic upper sum on this complement. For the
random upper bound round all rectangular endpoints outwards on a
second, much finer, fixed mesh; this changes the upper shape by
arbitrarily little, uniformly. Each of the resulting finitely many
rectangle counts of longest chains is dominated by the homogeneous
Poisson field with the maximum of $\rho$ on that rectangle. The
one-point exponential upper bounds give $O_D(n^{-D})$ failure for
any fixed fraction of the macroscopic gap. A zero-intensity rectangle
has zero count. Outward rounding may use positive-area rectangles
even for a zero-area original segment. Thus every path whose score
is within a fixed $O(n^{1/6})$ of $2J\sqrt n$ lies in a fixed narrow
tube about one of the branches, with this probability bound on the
exceptional event. All moments of the total point count grow only
polynomially in $n$, giving the corresponding positive-moment control
outside the tubes.

For the Luce density a common compact square with bounded continuous density is provided by $y=1-e^{-ct}$ for any $0<c<\min f$. Section~\ref{sec:shots} proves finiteness, regularity and the endpoint bounds for each chart. To see independence, pin cut endpoints on each branch at action times $e,1-e$. The interior pieces of finitely many distinct branches have disjoint narrow physical neighborhoods. Their restricted scores are independent Poisson functionals. The endpoint approximations above compare each full score in probability with a pinned, trimmed score. A trimmed score may be restricted to any sufficiently narrow tube with the same limit by the annular estimates, or compared within nested tubes using ordering and equality of limiting marginals. One first fixes the cap and cuts and takes the Poisson limit, then removes these approximations as in the preceding section. Bounded Lipschitz tests transfer independence to the limiting branch vector. The maximum over that finite vector, with the macroscopic exclusion just proved, gives the asserted limit. The bounds in every higher moment norm give moment convergence.

\section{Two competing curves for a smooth Luce profile}
\label{sec:tenth-three-block-example}

There is a positive nonconstant $C^\infty$ nondecreasing Luce rate
profile on $[0,1]$ for which the deterministic action has exactly
two nondegenerate maximizing curves. Both enter each of the
three original rate blocks at finite clock heights (with the final
corner completed at infinite raw clock). The independent maximum
law of \eqref{eq:tenth-competing-law} applies to its grid of
deterministic label rates, including convergence of moments.

\paragraph{Two nondegenerate interior maximizers at a three-block tie.}
Fix $2<r<4$ and $r/2<s<2$. Give three contiguous blocks the rates
$1,s,r$ and fractions $p,\delta,b=1-p-\delta$, respectively. One
can take, for example, $r=3,s=7/4$. In survival coordinates at the
two cuts, $1\ge x\ge y\ge0$, the action divided by two is
\[
 G_{p,\delta}(x,y)=\sqrt p\sqrt{1-x}
       +\sqrt\delta\sqrt{x^s-y^s}+\sqrt b\,y^{r/2}.
\]
Each constrained block optimizer is a straight line after transforming
its clock by its own distribution function. For $x>0$, put
$v=(y/x)^s$, $\alpha=r/(2s)\in(0,1)$ and
$\lambda=\sqrt{b/\delta}\,x^{(r-s)/2}$. The free cut at $y$
maximizes $H_\lambda(v)=\sqrt{1-v}+\lambda v^\alpha$.
This function is strictly concave with its maximum at a unique
$v(\lambda)\in(0,1)$. Write $F_{p,\delta}(x)=\max_y G_{p,\delta}(x,y)$.
At its possible interior extrema the loss in the eliminated variable
is strictly quadratic. For the remaining variable the following two
local regimes suffice.

Let $d_\delta=\delta^{1/(2-s)}$. On $x=d_\delta \xi$ with $\xi$
in a compact positive interval, uniformly for $p$ in a sufficiently
small fixed neighborhood of the two-block coexistence value $p_c$,
\begin{equation}\label{eq:tenth-small-split}
 \frac{F_{p,\delta}(d_\delta\xi)-\sqrt p}{d_\delta}
       \longrightarrow -\tfrac12\sqrt p\,\xi+\xi^{s/2}
       \quad\hbox{in }C^2\text{ as a function of }\xi .
\end{equation}
Indeed $\lambda=\sqrt b\,\delta^{(r-2)/(2(2-s))}
\xi^{(r-s)/2}$ tends to zero. The critical equation is
$v^{1-\alpha}=2\alpha\lambda\sqrt{1-v}$. Thus
$v=\theta U(\theta)$ for $\theta=(2\alpha\lambda)^{1/(1-\alpha)}$
and a smooth $U$ near zero with $U(0)=1$, by the implicit function
theorem. The optimal $H_\lambda$ is $1+O(\theta)$, smoothly as
a function of $\theta$ (use the critical equation in the second term).
This yields \eqref{eq:tenth-small-split}. Its limit has one strictly
nondegenerate maximum. To exclude additional maxima closer to or
farther from zero in a small neighborhood, the envelope derivative is
\[
 F'=-\frac{\sqrt p}{2\sqrt{1-x}}
       +\frac{s}{2}\sqrt\delta\,x^{s/2-1}\sqrt{1-v(\lambda)}
       +\frac r2\sqrt b\, x^{r/2-1}v(\lambda)^\alpha .
\]
For $x\le c\,d_\delta$ its middle term is uniformly larger than the
absolute first term if $c$ is sufficiently small and then $\delta$
is small, since $v(\lambda)\to0$ uniformly there. For
$C\,d_\delta\le x\le\eta$ it is bounded by
$(s/2) C^{s/2-1}$, and the last term by $(r/2)\sqrt b\,\eta^{r/2-1}$.
Choosing $C$ large and $\eta$ small makes the derivative strictly
negative throughout that range. The compact middle range is handled
by \eqref{eq:tenth-small-split}. Thus there is exactly one small
local maximum, it is strictly interior in both cuts, and its reduced
second derivative is negative.

For $x$ bounded away from $0$, $\lambda\to\infty$ and
$1-v=\lambda^{-2}U_1(\lambda^{-2})$ for a smooth $U_1$ with
$U_1(0)=(2\alpha)^{-2}$, by the same critical equation. Consequently
$F_{p,\delta}(x)$ converges locally in $C^2$ inside $(0,1)$ to
$\sqrt p\sqrt{1-x}+\sqrt{1-p}\,x^{r/2}$. It also converges uniformly
on $[0,1]$: the choice $y=x$ gives the two-block score with $b$ in
place of $1-p$ as a lower bound and the middle contribution is at
most $\sqrt\delta$. At the two-block tie that limiting shape has
exactly two maximizing cuts, $0$ and a strictly nondegenerate interior
cut. On taking a small closed interval $[p_-,p_+]$ about $p_c$,
the latter local maximum persists and the scores outside the
two neighborhoods have a fixed gap from the largest score.
The interior branch strictly dominates the boundary branch at
$p_-$, and the strict reverse holds at $p_+$. These strict statements
persist for small fixed $\delta$. Shrinking the neighborhood of the
interior cut, $C^2$ convergence shows there is only one stationary
maximum there. Both full two-variable Hessians are negative definite:
the eliminated direction is strictly negative and the reduced second
derivative is the scalar Schur complement. Continuous dependence on
$p$ gives a tie. All relevant cut clock times are strictly ordered
and finite, even for the branch close to the old boundary. The final
smoothing below retains the two endpoint inequalities and retunes $p$.

\paragraph{Stability of the branches under smoothing.}
Use height $Y=1-e^{-r t}$. The row density is
$\rho(x,Y)=(f(x)/r)(1-Y)^{f(x)/r-1}$. Along a tube about either
of the two three-block curves, $\rho$ and its first three height
derivatives are bounded, $\rho$ is bounded below, and the derivatives
may be evaluated right up to the final corner using the last constant
block, where $\rho=1$. The tube can be continued a little past
$Y=0$ near the initial point and past $Y=1$ inside the terminal
collar. Its width need not be uniform as $\delta\downarrow0$;
$\delta$ has already been fixed. Introduce the momentum
$q=\sqrt{\rho/Y'}$ for the full action integrand $2\sqrt{\rho Y'}$.
The endpoint shooting equations are
\begin{equation}\label{eq:tenth-smooth-ode}
        Y'=\rho/q^2,\qquad q'=\rho_Y/q .
\end{equation}
They are used separately in each original block with $q,Y$ continuous
across a block interface, the momentum continuity following also by
differentiating the reduced cut action. They involve only the rate
and derivatives in height, not derivatives of the rate in the row
coordinate.

For clarity we verify the nondegeneracy required by shooting.
In each block the second variation on variations vanishing at both
boundary heights is strictly negative and bounded above by minus
a positive multiple of the squared $H^1$ norm. Indeed in that
block's clock CDF coordinate $F(Y)$ the optimizer is affine and the
second variation is a negative constant times
$\int |(F'(Y)\eta)'|^2$ on zero-endpoint variations $\eta$.
The equivalence of norms follows from the positive slope and bounded
derivatives on the tube. For any variation, interpolate its interface
values with derivatives of the family of exact optimal block paths
as their two heights vary. The remaining variation has zero boundary
values in each block. The mixed terms vanish by the linearized
Euler--Lagrange equation on each block. The quadratic form on the
interpolants is exactly the Hessian of the sum of the optimal
block actions in the two interface heights: the first variation at
the connecting extremal vanishes and the interpolation is the
derivative of those optimal paths. This finite-dimensional form is
negative definite by the cut calculation and the regular coordinate
change. The decomposition bounds the negative of the full second
variation below by a positive multiple of the squared $H_0^1$ norm.

As a consequence, the linearized solution of
\eqref{eq:tenth-smooth-ode} with initial height variation zero and
initial slope variation positive has positive height variation up to
and including the terminal time. If its height first vanished at
some $x_0>0$, that Jacobi variation stopped at $x_0$ and extended
by zero would have zero second variation, by integration by parts
and its transmission conditions. This contradicts the preceding
strict bound. In particular initial momentum is a nonsingular shooting
parameter for the connecting endpoint. There is also a Jacobi
variation with height component strictly positive on the whole
closed interval: perturb its initial height slightly upwards in this
linear system, using positiveness of the original derivative near
zero and the positive minimum away from zero. This second variation
will supply a foliation.

Let $\psi$ be a smooth nondecreasing transition from zero to one on
$[0,1]$, constant outside it, and replace the step profile by
\[
 f_{p,\varepsilon}(x)=1+(s-1)\psi((x-p)/\varepsilon)
        +(r-s)\psi((x-p-\delta)/\varepsilon).
\]
For small $\varepsilon$ the ramps are disjoint and the initial and
terminal collars persist. The above density coefficients and
their height derivatives converge to the step coefficients in
$L^1(dx)$ uniformly locally on each branch tube, since the two
exceptional strips have total width $2\varepsilon$. Their bounds
are uniform on a small neighborhood of the reference shots, with
$q$ bounded away from zero. The integral equation, Gronwall's
inequality, and its first linearization give convergence of the
flows and their initial-data differentials through both ramps.
This also holds as $p$ varies locally, since translating a jump
changes an $L^1$ coefficient by $o(1)$. The nonsingular endpoint
map therefore yields one nearby connecting shot for each branch,
continuous in $(p,\varepsilon)$, including $\varepsilon=0$. Its
strictly positive Jacobi variation persists to the two endpoints.

For completeness, this positive variation implies both a uniform
neighborhood of local uniqueness and strict Dirichlet positivity
for the smoothed curve. The family of nearby solutions obtained by
varying their initial data along the positive variation fills a
tube by nonintersecting graphs. For small perturbations its transverse
derivative remains bounded away from zero, giving a fixed narrower
tube of graphs for all close parameters. Let $q(x,Y)$ be the
momentum of the graph through $(x,Y)$. The one-form
\[
              \omega=q(x,Y)\,dY+\rho(x,Y)q(x,Y)^{-1}\,dx
\]
is closed there by \eqref{eq:tenth-smooth-ode}, since
$q_x=\partial_Y(\rho/q)$. The arithmetic--geometric mean inequality
gives $2\sqrt{\rho\,dX\,dY}\le\omega$ along every monotone
parametrized curve there. Equality forces the curve to follow the
given slope almost everywhere, hence the prescribed connecting
curve is the unique maximizing path in this tube, also among completed
curves. This is the classical field-of-extremals test; see
\href{https://doi.org/10.5802/aif.451}{Goldschmidt--Sternberg, Theorem~5.2}.
In its smooth action coordinates, divide the action by the branch
factor $J$ and substitute $(u,v)=(t+eg,t-eg)$. The normalized action is
\[
 2\int\sqrt{R(t+eg,t-eg)(1-e^2g'^2)}\,dt .
\]
The coefficient of $-e^2$ is $\int(|g'|^2+k g^2)$. The positive transverse
Jacobi variation induces a strictly positive solution $h$ of
$-h''+k h=0$ in this parametrization: the transverse displacement
equals a positive coordinate factor times the original height
variation, up to an overall sign, and differentiating the family of
stationary curves gives the Jacobi equation. Integration by parts
yields
\[
 \int(|g'|^2+kg^2)=\int h^2 |(g/h)'|^2,\qquad g\in H_0^1.
\]
Since $h$ has a positive minimum, the Dirichlet Poincar\'e inequality
gives exactly the required spectral gap.

Finally no additional branch becomes globally maximizing during
smoothing. To see compactness in a common coordinate over the entire
square, use instead $\widetilde Y=1-e^{-t/2}$, in which the density is
$2f(x)(1-\widetilde Y)^{2f(x)-1}$ and is bounded, including at the
upper edge. For any completed increasing curve, changing the rate on
row strips of total width $O(\varepsilon)$ changes the total action
by $O(\sqrt\varepsilon)$, by Cauchy--Schwarz and the uniform density
bound. The step action is upper semicontinuous on the compact space
of completed curves: remove small row strips at its finitely many
jumps and use the continuous-density upper bound, or approximate
uniformly in action by the smoothed profiles. The same comparison
holds under translation of the two interfaces as $p$ varies. Hence
any sequence of global maximizers at smoothing widths tending
to zero, and parameters in $[p_-,p_+]$ converging to a limit, has
subsequential limits among that parameter's step maximizing branches.
These are precisely the local maxima already controlled by the
uniform neighborhoods and calibration. Covering the fixed compact
parameter interval by finitely many such neighborhoods shows that,
for all sufficiently small fixed smoothing widths, only the two
constructed connecting shots can be globally maximizing. Their
actions depend continuously on $p$ and retain the opposite strict
inequalities at $p_-,p_+$. At an intervening parameter they tie.
Their cuts remain distinct, giving exactly two maximizing curves.
On each closed branch tube the rate is smooth in the row coordinate,
and the terminal constant collar makes the action-coordinate density
smooth and bounded up to both endpoint corners, as required in
\eqref{eq:tenth-signed-expansion}.

The resulting fixed smooth positive profile has a log-Lipschitz rate.
The deterministic/iid row comparison therefore has $O_p(1)$
discrepancy in each finite moment norm. The usual independent Poisson
count sandwich at mean $n\pm\sqrt n\log n$ transfers the Poisson result
to the fixed-size iid model first; the changes in centering are
$O(\log n)$ and the scales are asymptotic. This proves the claimed
two-branch Luce fluctuation law for both models.

Here $k_j\le0$ on both branches, since $f$ is nondecreasing and
the mixed log derivative of the raw density equals $-f'(x)$.
Consequently each variational value dominates its own homogeneous
point-to-point landscape passage. Those two passages are independent
GUE Tracy--Widom variables. In the natural common branch normalization,
the CDF of the two-branch limit is therefore bounded above by
$F_{\rm GUE}(t)^2$, strictly smaller than $F_{\rm GUE}(t)$ for finite
$t$. Each branch wins with positive probability: each value is finite
and has unbounded upper support, and the two are independent. This
comparison uses the stated shape center and $N^{1/6}$ normalization.

\section{A smooth profile with a degenerate global maximum}
\label{sec:lis-global-degeneracy}

\begin{theorem}\label{thm:lis-global-degeneracy}
For every $r_0>2$ there is a positive $C^\infty$ profile with
$2<\max f/\min f\le r_0$ for which a global maximizing curve has
a nonzero endpoint-preserving first-order variation with zero second
variation. The profiles in the construction rise to a plateau and
then fall. This conclusion is about the variational problem; it
does not determine a stochastic fluctuation exponent at degeneracy.
\end{theorem}

\begin{proof}
Consider blocks of lengths $A^2,1,C^2$ and respective rates $1,r,1$,
with $A,C>0$, $1\le r\le r_0$. We use the unnormalized horizontal
interval throughout; linear rescaling to the unit interval multiplies
all actions by the same positive factor at fixed parameters. Write
$u=e^{-t_1},v=e^{-t_2}$ for the two cut survivals. Half the maximum
at prescribed cuts equals
\[
 F(A,r,u,v)=A\sqrt{1-u}+\sqrt{u^r-v^r}+C\sqrt v,
 \qquad 0\le v\le u\le1 .
\]
Each block is a uniform rectangle in its own distribution coordinate.
For $u>0$ the latter two terms have a unique maximizing $v$ in
$(0,u)$. Indeed stationarity is equivalent to
\[
 u=v(1+k v^{r-1})^{1/r},\qquad k=(r/C)^2 ,
\]
whose right side is strictly increasing; the endpoint derivatives
have opposite signs. Write $\psi_r(u)$ for the resulting value
of the latter two terms. Its envelope derivative is
$\psi_r'(u)=C u^{r-1}/(2v^{r-1/2})>0$. Thus maximizers for $A>0$
are interior (near $u=0$ one may test $v=u$, and the square-root
gain near $u=1$ dominates the bounded change in $\psi_r$).

For each fixed $C>0$ one can choose $0<A_-<A_+$ so that, at
both control boundaries, the global maximizer is unique and has
negative definite Hessian, uniformly for $1\le r\le r_0$.
As $A\downarrow0$, all maxima approach $u=1$ uniformly by
strict increase and compactness. In the coordinate $a=\sqrt{1-u}$,
the function $Aa+\psi_r(1-a^2)$ has uniformly negative second
derivative near zero: $\psi_r'(1)>0$ depends continuously on $r$
and the implicit equation controls its derivatives there. As
$A\uparrow\infty$, every maximizer instead approaches $u=0$
uniformly. Differentiation gives
\[
 \frac{d\log\psi'_r}{d\log v}
   =-\tfrac12+\frac{(r-1)^2}{r}
                  \frac{k v^{r-1}}{1+k v^{r-1}} .
\]
This is strictly negative for $1\le r\le2$. For $2\le r\le r_0$
it is uniformly negative for small $v$, since $k$ is bounded.
Consequently $A\sqrt{1-u}+\psi_r(u)$ is strictly concave there.
The second derivative in $v$ of the middle-plus-last terms is
strictly negative at its optimum (or differentiate the strictly
increasing implicit stationarity equation). The Schur complement
then gives negative definiteness of the two-cut Hessian at both
control boundaries.

At $r=r_0$ and $C=0$, the two-block phase diagram in
\cite[Theorem~3.1]{Comp} has a value of $A$ with precisely
two maximizing $u$'s, $0$ and $1-(r_0-1)^{-2}$. On a compact
small interval of controls about this value there is a strict
gap outside two disjoint closed neighborhoods of those points;
at its opposite ends the two neighborhoods win in opposite orders.
Adding $C\sqrt v$ changes every constrained maximum by at most $C$.
Fix $C>0$ small enough that the gap and both strict inequalities
persist, and take $A_-,A_+$ as above outside this smaller control
interval.

Smooth both jumps by inserting transition intervals of length $e>0$,
each given by a fixed smooth cutoff (flat at its ends) rescaled from
$[0,1]$. Leave the three plateau lengths unchanged. Dependence on
$r$ is smooth. For fixed survival $u$ at the end of the first plateau,
the resulting constrained half-action differs from
$A\sqrt{1-u}+\psi_r(u)$ by $O_{r_0}(\sqrt e)$ uniformly in all
parameters. A step curve may traverse each new interval at constant
height. In the reverse direction collapse the intervals to vertical
segments; in the common height $1-e^{-t}$ the density is bounded
by $r_0$, so each omitted action is at most $2\sqrt{r_0 e}$.
Monotone cuts allow a vertical segment at the chosen crossing.
Thus the separated neighborhoods and opposite winners still persist
for all sufficiently small $e$. At fixed $r=r_0$ the constrained
maximum in either closed neighborhood varies continuously in $A$:
only the first plateau length varies and its contribution is
$2A\sqrt{1-u}$. Even for a curve with multiple crossings on its
vertical segment, taking the best fixed-height prefix gives that same
formula. Varying $A$ therefore gives a global tie of distinct curves.

We justify that smoothing also preserves unique simple global optima
on the two control boundaries. A global optimizer for the smooth
profile is regular by Theorem~\ref{thm:lis-positive-geometry}.
It is specified by its first-interface survival $u\in(0,1)$.
At that interface its data are
\[
 T_1=-\log u,qquad B_1=A u/\sqrt{1-u},\qquad
 B=\sqrt{f e^{-fT}/T'}.
\]
This follows from the straight optimal prefix in the uniform
coordinate. Integrate $T'=f e^{-fT}/B^2$, $B'=-f^2 e^{-fT}/B$
through the two transitions and the middle plateau; denote the
resulting data by $(T_R,B_R)$. The required matching to the
optimal last constant plateau is exactly
\[
 G_e(A,r,u)=B_R-Ce^{-T_R/2}=0 .
\]
For $e=0$ these equations describe direct matching between
plateaus. Near any regular interior step solution the two transition
maps tend to the identity in $C^2$ in the initial data and parameters:
on their rescaled unit intervals the ODE vector field is multiplied
by $e$, with bounded derivatives on compact sets with $B>0$.
The middle plateau map is smooth there. At a strict two-cut optimum
with negative definite Hessian the root $G_0$ is simple. Indeed the
first match is $F_u=0$ with $F_{uv}\ne0$ in the interior. It gives
$v=v(u)$ locally; the remaining match is $F_v=0$ up to a smooth
nonzero factor and has derivative $-\det D^2_{u,v}F/F_{uv}\ne0$.
Compactness in $r$ and the uniform cut-action estimate now give the
claim on both boundaries. Explicitly, if it failed along $e_j\downarrow0$,
pass to $r_j\to r$; every maximizing first cut tends to the unique
step cut, near which the $C^2$ convergence and implicit function
theorem yield just one simple root. Fix an $e>0$ meeting both this
condition and the coexistence condition above.

Suppose for contradiction that every global maximizing root for this
fixed smooth family is simple. Maximizing roots are compact under
parameter limits on the rectangle $[A_-,A_+]\times[1,r_0]$.
Indeed completed curves in a fixed compact height have convergent
subsequences. Mapping corresponding plateaus and transitions
horizontally by piecewise affine maps gives slopes tending to one
when parameters converge. The densities in height $1-e^{-t/2}$ vary
uniformly; hence actions of corresponding curves differ uniformly
by $o(1)$. Upper semicontinuity therefore makes every limit maximizing.
It is regular, so its first cut is strictly interior with a unique
crossing. Smooth ODE dependence gives a common neighborhood of this
cut on which $G_e$ is defined. In particular there are finitely many
maximizing roots at each parameter if all are simple.

Let $E$ be the set of $r$ admitting a tie for some $A\in[A_-,A_+]$.
Under the simplicity assumption this set is closed: two distinct
maximizing roots cannot collapse into a single simple root, by the
implicit function theorem. It is also relatively open. At any tie
the control is interior, and all nearby maximizing roots belong to
the finite disjoint continuations of its maximizing roots.
The derivative in $A$ of the full action of each such stationary
branch is $2\sqrt{1-u}$; the other first-boundary-value derivative
terms cancel by stationarity. More explicitly, split at the first
cut: the prefix has action $2A\sqrt{1-u}$ and the tail has first
variation $-B_1\,dT_1$, exactly canceling the $u$-derivative
of the prefix. Thus the tied branches have pairwise distinct slopes.
For two sufficiently close control values on opposite sides of the
tie, the branches of smallest and largest slope respectively win
strictly. These strict inequalities persist for nearby $r$; as $A$
ranges between them two maxima must tie again. This proves openness.
But $1\notin E$ since all rates at $r=1$ coincide, while $r_0\in E$.
Connectedness gives the contradiction.

At the resulting globally maximizing root, $G_e=\partial_u G_e=0$.
To see actual degeneracy in path space, vary $u$ in the shooting
construction and follow the middle solution by the optimal last
plateau segment for its current $T_R$. These curves satisfy both
endpoint conditions, and their first variation is nonzero at the
first interface. Their action $J(u)$ has derivative
$J'(u)=(B_R-Ce^{-T_R/2})T_R'(u)$ by the endpoint
Euler--Lagrange formula (the prefix and middle slopes already match).
Therefore $J''(u)=0$ at the global optimum. In survival coordinates
the family is linear on the last plateau and smooth on the preceding
pieces, so the resulting variation has finite $H_0^1$ norm in action
coordinates. Nonnegativity of the Hessian of the deficit at a maximum
makes it a null direction. The coercivity in
Theorem~\ref{thm:lis-ratio-two}, including at equality, forces
$r>2$. All constructed profiles have maximum-to-minimum ratio $r$.
\end{proof}

\section{Logarithmic growth at a smooth degenerate maximum}
\label{sec:tenth-logarithmic}

\begin{theorem}\label{thm:tenth-logarithmic}
Let $f$ be any fixed positive $C^1$ profile on $[0,1]$ with
maximal action $J_*$. If even one global maximizing curve has a
Dirichlet Jacobi null direction, there are $0<c<C<\infty$ such that
\[
 \mathbb P\!\left\{c\,n^{1/6}(\log n)^{2/3}
       \le L_n-\sqrt n J_*\le C\,n^{1/6}(\log n)^{2/3}\right\}
           \longrightarrow1 .
\]
In particular such profiles exist by
Theorem~\ref{thm:lis-global-degeneracy}. The upper bound holds for
every fixed positive $C^1$ profile, with no degeneracy assumption.
These statements hold for deterministic grid rates and iid Luce
permuton samples. They measure excess above the first-order center
and do not identify a limiting law about a refined center.
\end{theorem}

\begin{proof}
First use the Poisson clock density $nf(x)e^{-f(x)t}\,dx\,dt$.
Fix a degenerate global maximizer $T_*$ and two interior label cuts
$0<a<b<1$. Vary the raw clock at $a$ as $T_*(a)+z$, and continue it
by nearby stationary shots separately on $[0,a]$ and $[a,1]$, with
the original initial and terminal boundary conditions. We justify
that these shots and their actions depend real analytically on $z$
even for $C^1$ rather than analytic $f$. In label time the left
shooting ODE is analytic in its initial momentum: its coefficients
depend on the fixed label, while the vector field is analytic in the
clock and positive momentum. Varying it gives a nonzero Jacobi
solution vanishing at zero. The right shooting construction in
Theorem~\ref{thm:finite-shots} gives an analytic dependence on its
positive terminal parameter and a nonzero Jacobi solution vanishing
at one. The space of Jacobi solutions vanishing at either specified
end is one dimensional, as shown there (ordinary initial value
uniqueness applies at zero). Thus both variations are proportional
to the Dirichlet ground-state null solution, of strict constant
sign in the interior. In particular each cut-height derivative at
$a$ is nonzero. Analytic inversion gives the two shots as functions
of $z$, and their normalized first variations agree on the two sides:
both are the same null solution normalized to change the raw height
by one at $a$.

Let $J(z)$ be their summed action. The endpoint formula gives
$J'(z)=B_{\rm left}(a,z)-B_{\rm right}(a,z)$ with
$B=\sqrt{fe^{-fT}/T'}$. At the infinite endpoint the terminal term
vanishes: the right terminal shooting estimates give bounded
$\partial_zT$ there and $B\to0$ uniformly locally in $z$.
Equivalently the right action is $\int2/q$ in its regular terminal
variables, where $q$ is uniformly bounded away from zero. This also
justifies differentiation under terminal exhaustion. The momenta
match at $z=0$, and their first derivatives agree because the two
Jacobi variations agree in both height and derivative at the cut.
Thus $J$ is analytic, $J'(0)=J''(0)=0$, and $J'''(0)=0$ by
global maximality. In particular $J(z)\ge J_*-Cz^4$.
On $[a,b]$ smooth dependence and the strictly signed Jacobi field
give, for the right shots,
\[
 \inf_{a\le x\le b}|T_z(x)-T_{z'}(x)|\ge c_0|z-z'|
\]
for all $z,z'$ in a fixed neighborhood of zero.

For each such stationary middle segment, introduce its own horizontal
and vertical cumulative action coordinates as in the compact passage
theorem, without dividing by the total action. The image is a square
$[0,d_z]^2$, where $2d_z$ is the middle action. The curve is its
diagonal and the intensity is $nR_z$, with $R_z(u,u)=1$. Uniformly in
these nearby shots $d_z$ is bounded above and below, the inverse vertical
coordinate has bounded derivative, and
$R_z(u,v)\ge1-K|u-v|^2$ near the diagonal. Indeed all middle clock
times lie in a compact interval, the data and the positive slopes
lie in a common compact set, and the mixed derivative of $\log R_z$
is bounded there; both first derivatives vanish along the diagonal.

Choose $k=\lfloor\beta\log n\rfloor$ with small fixed $\beta>0$.
In a middle square of side $h=d_z/k$ between two successive diagonal
pins, restrict attention to the strip
$|u-v|\le B n^{-1/6}h^{2/3}$ for a constant $B$. In raw coordinates
these central strips stay within $C B n^{-1/6}h^{2/3}$ of the
respective shot. Their horizontal intervals within each shot are
disjoint except for boundary lines. The true cloud in each such strip
dominates homogeneous intensity
$n(1-K B^2 n^{-1/3}h^{4/3})$. The latter process can be extended to
the whole $h$-square to estimate a single strip event. There is a
constant $p_0>0$ such that with probability at least $p_0$ the true
strip contains a chain of length
\[
                  2\sqrt n h+c_1 n^{1/6}h^{1/3}.
\]
To see this, the homogeneous edge limit has positive probability of
exceeding a fixed positive standardized level. Choose $B$ so large
that the homogeneous transversal tail for leaving the strip is less
than half this probability. The edge and transversal scales at the
reduced intensity are asymptotically those at $n$, uniformly in
$h\asymp1/\log n$. Its lost center is at most
$C B^2 n^{1/6}h^{7/3}=o(n^{1/6}h^{1/3})$.
The Poisson square has mean tending to infinity uniformly. These
claims follow respectively from the homogeneous Baik--Deift--Johansson
limit and Hammond--Sarkar's Theorem~2.6.

Take shots with $0\le z\le n^{-1/12}$ spaced $K_1 n^{-1/6}$ apart,
giving order $n^{1/12}$ candidates. All their middle strips are
disjoint for large $n$, by the uniform separation in the raw chart.
The event of successes in all $k$ cells of a candidate depends only
on its own disjoint middle strips and has probability at least
$p_0^k$. With $\beta|\log p_0|<1/12$, with probability tending to
one some candidate succeeds. Choose the first such candidate using
only the central cloud. By concatenation its middle score exceeds
its own middle center by at least $c n^{1/6}k^{2/3}$. Conditionally
on the choice, the two outside clouds are independent unexposed
Poisson processes. At either end, the actual cap passage centered
by its own selected stationary action times $\sqrt n$ has a negative
part $O_{\mathbb P}(n^{1/6})$ uniformly over these shots; an upper
bound for the cap is unnecessary. Here are details for this uniformity.
On the initial cap the selected positive slopes and finite clock
heights lie in a compact regular set. On the final cap the terminal
shooting estimates give $q\asymp1$ and
$w=e^{-fT}\asymp1-x$ uniformly for nearby terminal parameters.
Consequently, in its unnormalized action coordinates on a square
of side $d$, $A=1/q\asymp1$, $d-u\asymp1-x$, and the derivative
of the inverse vertical clock coordinate is $O((d-v)^{-1})$.
Both cap action lengths stay bounded above and away from zero.
The mixed log derivative of the cap density divided by $n$ is
$-f'(x)(dx/du)(dt/dv)$. On a terminal diagonal square
$[d-2h,d-h]^2$ the independent thinning defect of
$\min(R,1)$ is therefore at most $C|u-v|^2/h^2$ uniformly;
both log derivatives vanish on the diagonal and
$1-\min(R,1)\le[-\log R]_+$. On the initial cap the mixed derivative
is bounded and the same estimate holds on its entire square after
adjusting constants. Actual passage dominates the cloud thinned
by $\min(R,1)$, including when $R>1$ elsewhere. Apply the
homogeneous longest-chain and transversal moment bounds on each
square before marking: with mean count $m=nh^2\ge1$ and maximum
relative transverse displacement $W$, the conditional mean loss
is at most $C H W^2$, of expectation $O(m^{1/6})$ by
Cauchy--Schwarz. Also
$\mathbb E|H-2\sqrt m|=O(m^{1/6})$. Concatenating the terminal
dyadic squares down to $nh^2\ge1$ costs
$O(n^{1/6}\sum_j (d2^{-j})^{1/3}+1)=O(n^{1/6})$ in expected
negative deficit; the initial bound is the same. Markov's inequality
gives the asserted conditional tightness because the winner was
selected independently of both caps. The three centers sum to
$\sqrt nJ(z)\ge\sqrt nJ_*-Cn^{1/6}$, proving the lower bound.

For the upper bound we record a one-rectangle estimate. Suppose a
unit square has Poisson intensity $M R(u,v)$, where $M\le C_0 n$ and
\[
               R(u,v)\le1+\tfrac1{32}(u-v)^2.
\]
For each fixed $D>0$ its unrestricted increasing passage is at most
$2\sqrt M+C_D[M^{1/6}(\log n)^{2/3}+\log n]$ except with probability
$O_D(n^{-D})$. Write $w$ for the maximum of $|u-v|$ on a completed
chain polygon between opposite corners. For $w\le d_0=\min(1,M^{-1/6})$ use
a homogeneous majorant on that strip, extending it to the whole
square; the change of center is $O(1+M^{1/6})$. For the other chains
use dyadic classes $d/2<w\le d$ with $d_0\le d\le2$. In their
strip dominate by homogeneous intensity $M(1+d^2/32)$, again extended
to the square. Split any qualifying polygon where $|u-v|=d/2$.
The sum of the square roots of the two rectangle areas through this
point is at most $1-d^2/16$. Indeed for any $u,v\in[0,1]$,
\[
 1-\sqrt{uv}-\sqrt{(1-u)(1-v)}
 =\tfrac12\{(\sqrt u-\sqrt v)^2+
                 (\sqrt{1-u}-\sqrt{1-v})^2\}\ge (u-v)^2/4 .
\]
The resulting loss absorbs the intensity factor $\sqrt{1+d^2/32}$.
Round each of the two crossing coordinates to a grid of mesh
$n^{-2}$, enlarging both rectangles separately. Their extra
square-root-area centers are $O(\sqrt M/n)=O(1)$. Include any
boundary point in both rectangles for an upper bound.

For a homogeneous rectangle of mean point count $s^2$, $1\le s\le
C\sqrt n$, the upper estimate of
\cite[Theorem~1.3]{LM}, in the form stated in the proof
of Dauvergne--Vir\'ag's Theorem~13.8(3), gives
\[
 \mathbb P(H\ge2s+y)\le C\exp[-c y^{3/2}/\sqrt{s+y}]
       \qquad(y\ge s^{1/3}).
\]
For $s<1$ dominate by a unit-mean rectangle. At
$y=B_D[M^{1/6}(\log n)^{2/3}+\log n]$, each rectangle has $s\le C\sqrt M$ and the failure probability is at most
$n^{-D-10}$ for $B_D$ sufficiently large. There are
$O(n^4\log n)$ enlarged rectangles in the square test. A union
bound proves the one-rectangle assertion; the majorants for
different dyadic classes need not be jointly independent.

For the global upper bound let $m=\min f>0$. The Poisson cloud
contains no clock above $T_n=C_D\log n$ except with probability
at most $n\exp(-m T_n)$. Divide the clock range into unit bands
$[j,j+1]$, stopping at $\lceil T_n\rceil$. In the band with index
$j$ divide the horizontal interval into $O_f(1+j)$ equal pieces
of width at most $l_0/(1+j)$ for a sufficiently small fixed
$l_0>0$. Every tile has uniformly comparable raw density throughout:
the logarithmic change in $f$ is bounded, while the maximal change
in $ft$ within a tile is at most
$\max f+\|f'\|_\infty l_0$. Its density is at most
$C_f e^{-mj}$.

Take any subrectangle of positive width $l$ and height $d_t$ in
one tile. A stationary graph with those two prescribed endpoints
suffices. Extend $f$ constantly beyond the horizontal endpoints.
Shoot in inverse clock time by $x'=b^2e^{f(x)t}/f(x)$,
$b'=-f(x)b$ from the lower-left corner with initial momentum
$c>0$. On this fixed finite time interval $b/c$ stays between two
positive constants and $f$ is positive and bounded. The horizontal
travel tends to zero as $c\downarrow0$ and to infinity as
$c\uparrow\infty$. Continuous dependence yields the required shot,
which remains in the actual rectangle by monotonicity. Denote its
action by $J_{\rm shot}$; it is at most the constrained optimum $J_R$,
which satisfies $J_R\le2\sqrt{C_f l d_t e^{-mj}}$ by
Cauchy--Schwarz. In its action chart normalized to the unit
square one has $|dx/du|\le C_f l$ and $|dt/dv|\le C_f d_t$.
Indeed $\rho$ varies by a bounded ratio and the inverse-clock
momentum obeys $b'=-fb$, so it too varies by a bounded ratio
over $d_t\le1$. Hence $T'=\rho/b^2$ is comparable to $d_t/l$.
These estimates also hold on arbitrarily thin positive subrectangles.
Thus the mixed log derivative in the chart has magnitude at most
$C_f\|f'\|_\infty l d_t$. With both first derivatives zero along its
diagonal, $R\le1+(u-v)^2/32$ on the whole chart if $l_0$ is small
enough. Here the constants may be fixed uniformly for $l_0\le1$
before choosing its final value. The intensity multiplier is now
$M=n(J_{\rm shot}/2)^2\le C_fn e^{-mj}$.

Within each tile grid possible start and end coordinates at mesh
$n^{-2}$, including its boundaries. Polynomially many subrectangles
suffice across all tiles. Apply the one-rectangle estimate
simultaneously to every gridded subrectangle, with probability
$1-O_D(n^{-D})$ after enlarging constants. For any completed
increasing polygon, each rectangular tile intersects its parameter
range in an interval; assign shared boundary pieces consistently.
There are almost surely no Poisson points on the fixed tile
boundaries. Round the two endpoints of its portion in a tile
outwards to a gridded subrectangle. Its deterministic constrained
action exceeds the unrounded one by $O_f(n^{-1})$: clip any
competing path to the original rectangle and discard parts in
the added horizontal or vertical strips. By Cauchy--Schwarz and
the bounded density, each such strip of width $n^{-2}$ costs
$O_f(n^{-1})$, also when an original side degenerates to zero.
The remaining graph can be completed by horizontal and vertical
segments. The sum of the unrounded actions over visited tiles is
at most $J_*$, by concatenation; complete the last path with
zero-action boundary segments if needed.
There are at most $O_f((\log n)^2)$ tiles in total, while
\[
 \sum_{j\ge0}(1+j)(n e^{-mj})^{1/6}=O_f(n^{1/6}).
\]
Thus the total edge contribution is $O_f(n^{1/6}(\log n)^{2/3})$.
The additive logarithms and the rounding errors contribute only
$O_f((\log n)^3)$, proving the Poisson upper bound without any
assumption on the number or degeneracy of the maximizing curves.

Finally the standard Poisson sandwich at means $n\pm\sqrt n\log n$
moves the square-root center by $O(\log n)$, negligible here, so
the bounds pass to fixed-size iid samples. The fixed smooth
log-Lipschitz rate comparison has $O(1)$ discrepancy in every fixed
moment norm between these and the grid model, proving the result.
\end{proof}

\paragraph{Mean correction and crossing height.}
For each fixed $D$ the upper proof has a polynomial failure bound $O_D(n^{-D})$ with a suitable constant in the upper threshold. Thus it controls all fixed moment norms of the positive part, since the fixed-size statistic is at most $n$. In the Poisson model the point count has polynomial moments as well. A single regular maximizing shot and the surviving diagonal chains give $\|(L_n-2d\sqrt n)_-\|_p=O_{f,p}(n^{1/6})$, without any Jacobi positivity requirement. The count bracket and exact-row coupling preserve that bound. Together with the lower probability estimate this proves, in the degenerate case,
\[
 \mathbb E L_n-2d\sqrt n\asymp_f n^{1/6}(\log n)^{2/3}.
\]
Likewise each fixed absolute moment norm of the shape-centered length has this order. These bounds do not estimate the variance from below about the actual mean.

There is also a localization consequence in the Poisson model. Include any fixed interior label line $x=a$ among the tile boundaries in each clock band. The same single high-probability event then bounds the score of every polygon crossing at raw height $t$ by $\sqrt n S(t)+C_f n^{1/6}(\log n)^{2/3}$, where $S(t)$ is the best action constrained to that crossing. A constrained path can be completed with a zero-action segment on the cut if necessary. At any maximizing height $t_*$ the two half-optimizers are unique: a different optimal half would splice to a global optimum through the same interior site, violating the noncrossing theorem. Their pinned second variations are coercive, by restriction in the stable case, and in the degenerate case because the sole positive null mode does not vanish at the cut. Compactness of maximizing graphs and the two nonsingular shooting maps then identify the optimized constrained action near $t_*$ with the local analytic action. This can be seen directly by taking constrained optima at heights tending to $t_*$: their compact-graph limits maximize at $t_*$, their interior shot data converge by the finite-interval shooting equations (or the compactness argument in Section~\ref{sec:shots}), and the local inverse function theorem identifies the two shoots. The function $S$ cannot be constant there. At every critical height the momenta would match, giving infinitely many full stationary shots. Thus at a degenerate global branch $2d-S(t)$ vanishes to a finite even order $2p\ge4$. Comparing the uniform stochastic upper estimate with the diagonal lower bound shows that the optimal crossing on this branch lies within
\[
 O_{\mathbb P}\big(n^{-1/(6p)}(\log n)^{1/(3p)}\big)
\]
of $t_*$. Here the branch may be specified by any sufficiently small fixed neighborhood of its maximizing crossing height. Other maximizing heights are finitely many and distinct.

\section{A sharp logarithmic rate for pinned crossings and the global maximum}
\label{sec:native-pin}
Use the Poisson clock process of intensity $n f(x)e^{-f(x)t}\,dx\,dt$ for
a positive $C^1$ profile. Write $J_*$ for the optimal action and
$N_*=n(J_*/2)^2$. At a fixed interior label $x_0$, a chain compatible
with a pin $(x_0,b)$ is one which can be completed by a continuous
increasing curve through this point. Let $L_b$ be its maximal length.
The two rectangle optima on opposite sides of such a pin add. Their
combined variational action is denoted by $S(b)$.

The following theorem allows several global maximizers.
Use the distinct intersection heights $b_i$ of these curves with $x=x_0$.
There are finitely many by Theorem~\ref{thm:finite-shots}. Near each $b_i$
the action satisfies
\begin{equation}\label{eq:native-pin-order}
 J_*-S(b)=c_i(b-b_i)^{2p_i}+O(|b-b_i|^{2p_i+1}),\qquad c_i>0.
\end{equation}
A stable curve has $p_i=1$, and a degenerate curve has $p_i\ge2$.
Set $\gamma_i=(p_i-1)/(6p_i)$ and $\gamma_*=\max_i\gamma_i$.

\begin{theorem}\label{thm:native-log-constant}
For deterministic rows, iid samples and the Poisson clock process,
\[
 \frac{L_n-\sqrt nJ_*}{N_*^{1/6}(\log N_*)^{2/3}}
   \ \longrightarrow\ (3\gamma_*/4)^{2/3}
 \qquad\hbox{in probability}.
\]
The convergence also holds in every fixed positive moment norm: the polynomial-confidence upper bounds of Section~\ref{sec:tenth-logarithmic} give uniform integrability to every fixed power, and the negative part there is bounded in each fixed norm on the smaller edge scale. In particular the same coefficient gives the correction to the mean.
If $\gamma_*=0$, the finer stable fluctuation law is given in
Section~\ref{sec:all-branches}. Theorem~\ref{thm:general-hook-gumbel} gives the finer centered law for $\gamma_*>0$.
\end{theorem}

\begin{proposition}[One pin]\label{prop:native-pin}
Let $b=b_n\to b_i$. Set $N=n(S(b)/2)^2$. For $A>0$ fixed and
$h=h_n\ge A(\log N)^{2/3}$ satisfying $h=N^{o(1)}$, in the Poisson
model,
\begin{equation}\label{eq:native-pin-rate}
 \lim_{n\to\infty} h^{-3/2}
   \log{\mathbb P}\{ L_b\ge 2\sqrt N+hN^{1/6}\}=-4/3 .
\end{equation}
\end{proposition}

\paragraph{Pinned action and uniformity.}
Both halves of a maximizing graph are strictly coercive when their
common crossing value is fixed. A half-variation of zero quadratic
form, extended by zero to the other half, would be either zero or a
multiple of the global null field. The latter field is strictly
positive at the pin. The gradient gap follows by compactness of the
potential relative to the Dirichlet energy, including the bound
$|k(s)|\le C_f/(1-s)$ at the terminal endpoint. Interior shooting from
the initial end, and the analytic terminal shooting in
Section~\ref{sec:shots} from the other end, therefore give regular
analytic stationary families as $b$ varies. A zero
derivative of the endpoint height with respect to the shooting
parameter would give a pinned Jacobi field. Their actions are analytic
by the action integral and the uniform terminal estimates there.
Both halves are the unique optima at $b_i$, since an alternative half could
be spliced to the other to give a distinct global maximizer meeting
the original one in the interior. Compactness of maximizing shots
and local uniqueness exclude other maximizing halves for $b$ near
$b_i$. The terminal compactness proof applies on the restricted label
interval. For a finite raw-clock end, the inverse equation
$b'=-fb$, $x'=b^2/\rho$ gives compact positive momentum bounds directly.
These arguments persist under small changes in finite endpoint labels
and heights. Gradient gaps are uniform: on compact time intervals
the coefficients converge, whereas on a terminal strip of size $e$
the potential contributes at most $Ce\|w'\|_2^2$.
Thus $S(b)$ locally equals the sum of the two analytic stationary
actions. It is at most $J_*$ and is not locally constant, by finiteness
of global maximizers and regular splicing. Its leading deficit is
of finite positive even order. At a maximizing pin, the negative second derivative of the joint
action is the index form, with its positive action factor, evaluated on the stationary half
variations normalized to unit physical pin change. The natural boundary terms of the two
stationary pieces cancel there because the full branch matches momenta. These
minimize the index form for their prescribed pin: their differences
from any competitor vanish at the pin, and their cross terms with
such differences vanish by the half Jacobi equations. A global null
vector nonzero at the pin gives zero second variation, whereas
strict coercivity gives a strictly positive deficit curvature.
This proves~\eqref{eq:native-pin-order}. The regular chart bounds and
all fixed-parameter estimates below hold along any sequence of the
indicated pins.

\begin{proof}[Proof of Proposition~\ref{prop:native-pin}]
Use the stationary coordinates separately on the two halves, with
their square side lengths equal to their action fractions $d_1,d_2$
in units of $S(b)$, so that $d_1+d_2=1$. The Poisson intensity
in these two squares is $NR$ with $R=1$ on each diagonal.
The same argument works for one strictly coercive fixed-endpoint
piece, and for a finite sum of independent such pieces with
$d_1+\cdots+d_m=1$. This will also cover the auxiliary extended
pieces in the proof below.

\paragraph{Lower estimate.}
Trim two fixed short caps at the outer ends. Keep a partition boundary
at the physical pin, so each retained piece is stationary even when a
nearby pin gives a kink. Let $T$ be the total retained action fraction.
Use independent diagonal cells with fixed small side lengths $\ell$,
summing to $T$. Ask each cell for excess $h\ell/T$ in global edge units,
or $y=h\ell^{2/3}/T$ in its own. On the compact central part
$R\ge1-C|u-v|^2$. In the strip
$|u-v|\le B\sqrt h\,\ell N^{-1/6}$ the corresponding homogeneous
minorant loses at most $C B^2h\ell^3N^{1/6}$ in its center.
At this reduced intensity Hammond--Sarkar's Theorem 2.6
bounds the probability that an extreme geodesic exits the strip by
$2\exp(-c B^3h^{3/2}\ell)$, by applying their square scaling with
transversal parameter comparable to $B\sqrt h\,\ell^{1/3}$. Choose $B$
so that the escape exponent exceeds the cell passage exponent.
Then choose the maximum cell size so that $CB^2\ell^2T$ is as small
as desired. The reduced rate divided by $N$ tends to one. By
\href{https://pure.tue.nl/ws/files/3380521/553767.pdf}
{L\"owe--Merkl, Theorem 1.3}, the logarithm of the upper-tail
probability at a homogeneous edge threshold $y\to\infty$ is
$-(4/3+o(1))y^{3/2}$ when the square has fixed positive side and
$y=N^{o(1)}$. This follows by expanding the exact exponent at the
edge. Subtracting the escape probability preserves the lower estimate
with an arbitrarily small relative slack. Multiply the probabilities
of the disjoint native strip events. The exponent is at least
$-(4/3+\epsilon) h^{3/2}/\sqrt T$, since the cell lengths
sum to $T$. The two unexposed outer caps have negative deficits
$O_P(N^{1/6})$ about their own centers by the dyadic diagonal-block
lower estimate of Theorem~\ref{thm:tenth-logarithmic}. Surplus
of an arbitrarily small fixed fraction in the central threshold
covers the caps. Let $T\uparrow1$. This lower proof also works for
any $h\to\infty$ with $h=N^{o(1)}$.
\paragraph{Confinement before sharp estimates.} Use each pinned half's stationary chart with
its square side equal to the fraction of the total action in that half. Time $s$ is the mean of
its two coordinates, with a time translation putting the two sides successively in $[0,1]$. The
pin has transversal ordinate zero at the junction. Put $a=\sqrt h\,N^{-1/6}$ and
$w=(u-v)/(2a)$, using the untranslated chart coordinates in the formula for $w$. On compact
interiors
\[
 R(s+aw,s-aw)=1-a^2 k(s)w^2+o(a^2)
\]
uniformly for $w$ in fixed compact sets. In these global units the pinned two-piece form
$\int(w'^2+k w^2)$ is nonnegative. At the far end $|k(s)|\le C/(1-s)$. The initial half has
bounded coefficient.

Fix any exceptional rate $D>4/3$. Except on an event of probability at most $\exp(-D h^{3/2})$,
every compatible chain attaining the threshold stays in fixed branch tubes and has bounded
moderate excursion $|w(s)|\le B$, with $|w(s)|\le B(1-s)^{1/4}$ on the terminal half. The
constants may depend on $A,D$ and the profile. We record the quantitative bounds.

\begin{enumerate}
\item Macroscopic excursions outside fixed narrow tubes have a strict deterministic gap for a
polygon passing through the specified pin. The simultaneous raw-clock tile bound of
Theorem~\ref{thm:tenth-logarithmic} applies also to a forced excursion through a second
specified polygon point by splitting at that point inside the visited tile, using the same
all-subrectangles event. Its failure probability is $\exp(-2D h^{3/2})$ by using the
one-rectangle bound with logarithmic budget $C_D(\log N+h^{3/2})$ and the polynomial union
across gridded subrectangles. In the raw-clock tail beyond $C\log N$ the expected number of
points is $O(N^{-2})$. More than $C_D(h^{3/2}+\log N)$ points there has probability below the
required bound. Costs of these points and the additive tile budgets are $N^{o(1)}$, and the
aggregate stochastic error is $O_{A,D}(h N^{1/6})=o(\sqrt N)$. Retaining a forced point beyond
the cutoff only needs zero-score monotone completion. Compactification and upper semicontinuity
give the strict gap by comparing subsequences of chains exiting the narrow tubes, including
moving nearby pins.
\item In the fixed tubes use the signed coercive annulus proof in
Theorem~\ref{thm:tenth-signed-tube}, with the finite list of deterministic separated-time
scalar masters, weighted vertical master and early/late sentinels of its proof. On physical
grids of mesh $N^{-3}$ in the homogeneous coordinates of each master the elementary Poisson
inequalities give simultaneous errors at most $C_{A,D}h N^{1/6}$ with failure
$\exp(-2Dh^{3/2})$. Plane grids and polylogarithmically many masters cost $O(\log N)$ in their
log cardinality. Tested suffix rectangles in late-crossing tests have side lengths at least
$cN^{-2/9}$ and bounded aspect ratios, since their remaining time is at least a fixed multiple
of $(MN^{-1/6})^{4/3}$ at radius $M$. For the lower estimates the cubic left tail of
\cite[Theorem~1.2]{LMR}
makes the same confidence immediate; on all these rectangles the local homogeneous size is at
least a positive power of $N$. Apply the annular exclusions on each half at dyadic weighted
radius $M\ge B\sqrt h$. Their required errors are at most a small fixed multiple of
$M^2N^{1/6}$. Choose $B$ large compared with $C_{A,D}^{1/2}$. For an individual \emph{half},
this only excludes a score at or above $-\nu M^2$ in that half's edge units. First use the
simultaneous raw-tile upper in the other half to bound its excess by $C_{A,D}h N^{1/6}$ over
its own center. Their sum is the center in~\eqref{eq:native-pin-rate}, so a full high chain
forces each half above this negative allowance. Increase $B$ to absorb it.
\item In the remaining tube use one common vertical upper envelope per half at radius $B\sqrt
h$. Its rectification $v\mapsto G(v)$ is increasing with $0\le G(v)-v\le C B^2 a^2$. On the
terminal collar its increment over the last $\delta$ units, for bounded moderate $w$, is at
most $C B^2a^2(\sqrt{2\delta}+o(1))$ when $\delta$ is fixed. These are the integrals of the
weighted envelope. On its entire bounded homogeneous image the same physical grid gives a
simultaneous one-sided error at most $C_{A,D}h N^{1/6}$ about exact square-root-area centers
for all rectangles, regardless of aspect ratio, by outward rounding and the all-deviations
one-point bound. Split any high path at two arbitrary points of a half and use this bound on
the at most three pieces of that half. The other half contributes only the preceding rough
upper excess. Using
\[2\sqrt{xy}\le x+y-(x-y)^2/[2(x+y)]\]
on the middle piece and the tangent upper bound on the others shows, uniformly in those points, that
\begin{equation}\label{eq:native-pin-modulus}
 |w(s)-w(t)|^2\le C_{A,B,D}(|s-t|+o(1))+o(1).
\end{equation}
Indeed rectification changes physical time by $O(a^2)$ and changes $w$ by $O(a)$. Its entire
tangent gain is $O(B^2 h N^{1/6})$. All three estimates are independent of the later choice of
a sufficiently fine fixed time partition.

\end{enumerate}

\paragraph{Coarse bins and independent extensions.} Fix a small terminal duration $\delta>0$.
Partition the rest into finitely many time slabs of mesh $\Delta$, splitting exactly at the
pin. Keep the terminal duration as one more slab. Fix a spatial mesh $\xi$ in $w$ and assign
each crossing time a representative within $\xi$ of the actual $w$. The endpoints of both
halves have representative zero. There are finitely many itineraries depending only on the
fixed choices, and their logarithmic count is $o(h^{3/2})$.

On a nonterminal slab $j$ of duration $l_j$ beginning at $s_j$ with initial representative
$v_j$, \eqref{eq:native-pin-modulus} confines $w$ to $|w-v_j|\le \xi+C\sqrt\Delta+o(1)$. In
this deterministic strip the cloud is dominated by homogeneous intensity $N(1+a^2\lambda_j)$,
with
\[ \lambda_j=-k(s_j)v_j^2+e_j,\qquad
 |e_j|\le C_{\delta,B}(\xi+\sqrt\Delta+\omega_{k,\delta}(\Delta))+o(1).\]
Use a deterministic upper error for $e_j$. On the terminal slab use the rectified weighted
vertical envelope master of the preceding construction. Construct a homogeneous master in the
whole plane for each individual slab, dominating only the needed part of the base cloud in that
slab, using independent extra Poisson randomness. Masters for different slabs are independent
because their original slab regions are disjoint. For interpolation of a given fixed itinerary
one does not need simultaneous independence between itineraries.

Extend the time interval of each master by a fixed amount $\eta$ at each end, leaving the
representatives' transverse positions unchanged at the two extended endpoints. Use symmetric
coordinates in each master. For the terminal master give its two deterministic endpoints the
actual transformed times and transverse positions of the original two representative sites,
then extend by $\eta$ in its transformed diagonal direction. An actual endpoint in the bin has
transformed time discrepancy $O(a^2)$ and transverse discrepancy at most $a(\xi+o(1))$. On the
terminal slab the original physical endpoints lie on monotone anti-chains, so the two
coordinate-order rectangles from the extended endpoints to the actual endpoints are wholly
\emph{outside the image of the original slab}. This is also true in the ordinary scalar
masters. Positivity of the filler sides holds when $N$ is sufficiently large for the fixed
choices.

If the actual event for the itinerary occurs, select a witnessing path measurably from the
original cloud before inspecting any master noise outside its slab. Conditional on the original
cloud the external fillers to its actual endpoints have their ordinary homogeneous
point-to-point distributions. With conditional probability at least $1/2$ all fillers
simultaneously reach their exact deterministic square-root-area centers minus $o(h)N^{1/6}$,
uniformly over the actual endpoints. For example take the allowable loss $h^{1/2}N^{1/6}$ per
filler and apply the fixed-positive-duration tightness of centered homogeneous height,
uniformly since the aspect ratios tend to one. Independence from the witnessing endpoints is
crucial. Conditional on a high event the lower estimates multiply its probability, so the
failure need not be exponentially small. Multiplied by at most two, the probability of the
fixed-endpoint master event consequently upper bounds the original itinerary probability.

Write $Y_j$ for the extended master score minus its homogeneous square-root-area center,
divided by $N^{1/6}$. Concatenating the actual part with its two fillers shows that the high
event requires
\begin{equation}\label{eq:native-pin-energy}
 \sum_jY_j\ \ge\ h\{1+ E_{\rm polygon}+\textstyle\sum_{j\ {\rm regular}} l_j k(s_j)v_j^2-\mathrm{err}\},\qquad
 E_{\rm polygon}=\sum_j(v_{j+1}-v_j)^2/l_j.
\end{equation}
To check the signs, after subtracting both filler centers the ordinary master contributes at most the original tangent plus
\[ h N^{1/6}\big\{\lambda_j l_j
   -(v_{j+1}-v_j)^2/(l_j+2\eta)+2(\xi+o(1))^2/\eta+o(1)\big\}.\]
The identity follows by expanding $2\sqrt{(l+az)(l-az)}$ at each fixed duration, using $\sqrt N
a^2=hN^{1/6}$. For a transformed endpoint the linear time changes cancel against its filler
tangent, leaving precisely the rectification increment across the two actual original
endpoints. On the terminal slab this costs at most $C B^2\sqrt{2\delta}+o(1)$ after
normalization by $hN^{1/6}$. Its quadratic crossing term still equals
$-(v_{j+1}-v_j)^2/(l_j+2\eta)+o(1)$ since transformed $w$ differs by $O(a)$. Thus the same
bound applies there with that integrable allowance and without the potential term. At fixed
partition first choose $\eta$ so the energy denominator errors and $2\eta$ times the number of
slabs are as small as desired, then take $\xi$ small compared with $\sqrt\eta$. All $o(1)$ then
vanish with $N$.

For the representative polygon interpolate linearly between its vertices in $w$. Its energy is
$E_{\rm polygon}$. By \eqref{eq:native-pin-modulus} its integral of $kw^2$ on the nonterminal
part differs from the displayed potential sum by
$O_{\delta,B}(\xi+\sqrt\Delta+\omega_{k,\delta}(\Delta))$. On the straight terminal segment
$|v(1-\delta)|\le C\sqrt\delta+\xi+o(1)$ by \eqref{eq:native-pin-modulus}. Hence
$\int_{1-\delta}^1 |k|w^2\le C(\sqrt\delta+\xi)^2$. Using the nonnegative pinned index form in
\eqref{eq:native-pin-energy}, make its braces at least $1-\epsilon$. Choose $\delta$ first to
handle the terminal terms, then $\Delta$, then $\eta,\xi$, before taking $N\to\infty$. This
uses only coercivity to get rough confinement and only nonnegativity in the sharp budget.

Let $m_0$ be the number of slabs. The extended passage variables $Y_j$ are independent for this
itinerary. Their homogeneous sizes asymptotically correspond to normalized action durations
$l_j+2\eta$; for each fixed $r>0$ the sharp homogeneous upper moderate-deviation bound gives
\[\limsup h^{-3/2}\log{\mathbb P}(Y_j\ge h r)\le-\frac43\, r^{3/2}/\sqrt{l_j+2\eta}.\]
A finite threshold mesh and H\"older's inequality bound the probability in
\eqref{eq:native-pin-energy} by an exponent at most
\[ -\frac43\,\frac{(1-\epsilon)^{3/2}}{\sqrt{1+2\eta\,m_0}}+o_{\rm mesh}(1).\]
Indeed the sum of the positive parts is at least the requested threshold. Cap each positive
surplus at that threshold before rounding down on the finite mesh. The finite itinerary count
and factor two for fillers cost zero on this logarithmic scale. The rough exceptional rate
$D>4/3$ is sufficient. Taking the fixed tolerances down gives the upper bound
in~\eqref{eq:native-pin-rate}.

\end{proof}

\begin{proposition}[A window of pin heights]\label{prop:native-pin-window}
In the Poisson model, let $b_0=b_{0,n}\to b_i$ and
$h\ge A(\log N_*)^{2/3}$, $h=N_*^{o(1)}$. If
$r_n=o(\sqrt h\,N_*^{-1/6})$, then
\[
 \limsup h^{-3/2}\log{\mathbb P}
 \left\{\sup_{|b-b_0|\le r_n}L_b\ge\sqrt nJ_*+hN_*^{1/6}\right\}
 \le-\frac43 .
\]
\end{proposition}
\begin{proof}
Choose a small fixed raw label distance $e>0$. Extend the stationary
left half for $b_0$ through the pin as far as its continuation at
$x_0+e$. Likewise extend the right half backwards to its continuation
at $x_0-e$. Let $P_L,P_R$ be these outer endpoints and $J_E$ the sum
of both extended stationary actions. The continued arcs are the unique
globally maximizing connectors for the two new endpoint conditions
when $e$ is sufficiently small and $b_0$ is near $b_i$. To check
this, if a sequence $e\downarrow0,b_0\to b_i$ had other global
maximizers, compactness gives old maximizing halves in the limit.
The extra label interval contributes $O(\sqrt e)$ in action, by
Cauchy--Schwarz and the uniform integrability of the clock density
majorant $C e^{-(\min f)t}$. Finite-end momenta stay in a compact
positive set by the inverse equation. For the infinite end the
compactness argument of Section~\ref{sec:shots} applies uniformly
with initial labels and heights in a neighborhood of $(x_0,b_i)$.
Thus the optimizing shoots converge to the old ones.
Their shooting derivatives for the varied finite endpoints are
nonzero at the limit, by pinned coercivity. The inverse function
theorem with parameters excludes a second nearby solution. The same
compact argument used above preserves a uniform coercivity constant,
including the singular terminal form bound. For each sufficiently
small fixed $e$, the one-piece comparison in
Proposition~\ref{prop:native-pin} therefore applies to these two
independent extended problems.

Take the original data to the left of $x_0$ for the first extended
problem, and those to its right for the second. Generate independent
synthetic Poisson processes of the original clock intensity on each
outward label extension. Both full extended clouds are independent,
even though the new label intervals coincide with parts of the other
original domain. If the window event occurs, first select a witnessing
chain and compatible $b$ from the original data. Use the synthetic
clouds to connect $(x_0,b)$ to $P_L$ and $P_R$ to $(x_0,b)$ respectively.
Write $F_L(b),F_R(b)$ for the actions of the short local stationary
connectors. These are analytic in $b$ with two derivatives bounded
uniformly for the fixed $e$, and agree with the continued shoots at
$b=b_0$. For an explicit nonsingularity check, along a fixed interior
shot in the inverse equation a variation of the initial momentum
changes the terminal label by $(2b_{\rm ini}/\rho_{\rm ini})\Delta t
+O((\Delta t)^2)$ over a short clock interval $\Delta t$, with
$b_{\rm ini},\rho_{\rm ini}$ bounded above and away from zero.
Equivalently, the label-time equation with analytic state dependence
has initial slope as a regular parameter for its endpoint clock after
positive short label time. Thus the short connectors and their
derivatives in the clock endpoints follow from analytic shooting.
The diagonal-block lower estimate in their stationary charts gives
a witnessing chain of length at least
$\sqrt n F_{L,R}(b)-O_P(N_*^{1/6})$ uniformly, by the compact
bounds on the finite charts. Its synthetic data are independent of
the choice of $b$. With conditional probability at least $1/2$ both
fillers lose at most $h^{1/2}N_*^{1/6}$ for all large $n$.

The endpoint first variations of $F_L,F_R$ at $b_0$ are $-p_L,+p_R$,
where $p_L,p_R$ are the terminal and initial Euler momenta of the old
left and right shoots. The derivative of their combined original
action is $S'(b_0)=p_L-p_R$. Taylor expansion using $S(b)\le J_*$
therefore gives
\[
 J_*+F_L(b)+F_R(b)\ \ge\ J_E-C_e |b-b_0|^2 .
\]
Since $\sqrt n r_n^2=o(hN_*^{1/6})$, concatenation shows that the
window probability is at most twice the probability that the two
fixed-endpoint independent extended scores sum to at least
$\sqrt nJ_E+(1-o(1))hN_*^{1/6}$. Using their combined normalization
$N_E=n(J_E/2)^2$, Proposition~\ref{prop:native-pin}'s independent-piece
upper argument bounds the normalized logarithm by
$-(4/3)(N_*/N_E)^{1/4}+o(1)$. Uniformly in $b_0\to b_i$,
$J_E=J_*+O(e)+o(1)$ since the added arcs are finite and interior.
Sending $e\downarrow0$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:native-log-constant}]
First use the Poisson model. The all-subrectangles raw-clock bound of
Theorem~\ref{thm:tenth-logarithmic} also bounds every polygon with
prescribed crossing $b$ by
$\sqrt n S(b)+C N_*^{1/6}(\log N_*)^{2/3}$ simultaneously, with
probability tending to one. To see this, split its portion in the
tile containing the pin at that point. Each resulting subrectangle
already belongs to the uniform comparison after outward rounding.
Concatenating the unrounded local variational maximizers respects
the original pin. The extra rectangle incurs only one tile error.
Together with the lower estimate at any deterministic optimal pin
and compactness, this places the crossing of every maximizing polygon,
with probability tending to one, in the union of
\[
 |b-b_i|\le C' N_*^{-1/(6p_i)}(\log N_*)^{1/(3p_i)} .
\]
Here the constant can be fixed: the negative deficit at an optimal
pin is $O_P(N_*^{1/6})$, which is $o_P$ of the logarithmic error.
A strict gap outside fixed neighborhoods follows by compactifying
the clock and taking limits of maximizing polygons. Cover each
interval by windows of radius $N_*^{-1/6}$. The count for the
$i$th one is $N_*^{\gamma_i+o(1)}$, and the uniform window bound
with $h=c(\log N_*)^{2/3}$ gives probability
$N_*^{-4c^{3/2}/3+o(1)}$ for each window. Sequential uniformity
is sufficient, since all window representatives in that group tend
to the one fixed $b_i$. A finite union proves the upper bound for
each $c>(3\gamma_*/4)^{2/3}$.

For the lower bound choose a maximizing graph attaining
$\gamma_*>0$ and write $p=p_i$. Take nearby pins in one fixed
direction at displacement at most $N_*^{-1/(6p)}$. Their center
deficits in global edge units are uniformly bounded. Retain the
two middle stationary pieces between two fixed outer trims, split
at the pin itself, with total action fraction $T$ arbitrarily close
to one. On these fixed compact label intervals different nearby
shots have raw-clock separation at least a fixed multiple of their
pin separation. The derivatives in the pin parameter, evaluated at
$b_i$, are the common Jacobi null field normalized to unit physical
pin motion. Indeed the differences from this field are pinned
Jacobi solutions with both endpoints zero and hence vanish by
coercivity. This field is strictly positive in the interior, and
the conversion from normal displacement to the vertical clock
at fixed label is positive and regular there. Compactness and
continuity of the half derivatives give the asserted separation
uniformly, including on both sides of the common pin.

Take central cells and restricted high-strip events as in
Proposition~\ref{prop:native-pin}'s lower proof, with
$h=c'(\log N_*)^{2/3}$. Space the pin trials by a sufficiently large
fixed multiple of $\sqrt h\,N_*^{-1/6}$. All original central
strip data for distinct trials are then disjoint, while all middle
cells of an individual trial use disjoint label intervals.
There are $N_*^{\gamma_*+o(1)}$ independent trials, each with
success probability at least
$\exp[-(4/3+\epsilon)h^{3/2}/\sqrt T]$ uniformly. If
$(4/3+\epsilon)(c')^{3/2}/\sqrt T<\gamma_*$, at least one succeeds
with probability tending to one. Select a successful trial using
only the two middle pieces. Its two outer caps have their unexposed
laws, hence negative deficits $O_P(N_*^{1/6})$ uniformly, and the
bounded deterministic center deficit is negligible on the same
logarithmic scale. Choosing $c'$ above any prescribed
$c<(3\gamma_*/4)^{2/3}$, then $T$ near one and the slack small,
proves the lower estimate. If $\gamma_*=0$, tightness on the
$N_*^{1/6}$ scale follows already from the stable-branch theorem.

A Poisson sandwich at $n\pm\sqrt n\log n$ moves the deterministic
center by $O(\log n)$. Hence the convergence in probability transfers
to a fixed iid sample. For positive $C^1$ profiles the
common-subdensity comparison for the length in the exact deterministic
rows and the iid model has $O_{L^p}(1)$ discrepancy for every finite
$p$. This proves the global convergence in the three models. The following argument gives the
separate transfer of the pinned rare-event probabilities.
\end{proof}

\paragraph{The rare-event rate in fixed-size and exact-row models.}
Equation~\eqref{eq:native-pin-rate} holds for the fixed-size iid and deterministic-row models with the
raw-label and raw-clock pin convention. Put
$K=\log n+h^{3/2}=n^{o(1)}$ and fix an exceptional rate $D>4/3$.
Poissonize the iid sample with upper and lower intensities
$n\pm C_D\sqrt{nK}$. Counts bracket $n$ except with probability
at most $\exp(-2D h^{3/2})$ for sufficiently large $C_D$, by the
Poisson Chernoff bound and increasing-sample coupling. The change
in square-root center is $O(\sqrt K)=o(hN^{1/6})$. Proposition
\ref{prop:native-pin}, applied at thresholds $(1\pm\epsilon)h$,
then gives the iid limit on sending $\epsilon\downarrow0$.

For exact rows, cut the row labels at $x_0$ and take independent uniform
iid labels separately in the two resulting intervals, with their
fixed grid counts. A possible grid label exactly equal to $x_0$ may
be dropped, shifting length by at most one. This stratified sample
obeys the same logarithmic limit: the two independent Poisson counts
in the same upper/lower sandwich now bracket the two desired counts
simultaneously, with the same exceptional bound after increasing
$C_D$ since $x_0$ is a fixed interior cut. Conditional on the ordered
uniform labels, the maximum rowwise log-rate discrepancy relative
to the corresponding grid labels is at most $C_D\sqrt{K/n}$ except
with probability $\exp(-2D h^{3/2})$, by the two empirical-distribution
inequalities and the Lipschitz bound on $\log f$.

Use the independent common-subdensity coupling of the two exponential
clocks in each row. Given either clock vector and the ordered labels,
its conditional mismatch probability at row $j$ is at most
$C\sqrt{K/n}(1+f_jt_j)$ on this good event. The maximum sampled
clock is at most $C_D K$ and the maximum chain length at most
$C_f\sqrt n$, outside an event of probability $O(\exp(-2D h^{3/2}))$.
For the latter bound the probability of an increasing score order
on any prescribed $k$ rows is at most $(\max f/\min f)^k/k!$ by
ordering iid exponential proposals, and one sums over the
$\binom nk$ row sets. Both bounds apply to either marginal uniformly
in its ordered labels. Select the longest chain compatible with
the prescribed pin using one marginal only. Conditional on its
data the mismatch count on it is a sum of independent indicators
with total mean at most $C_DK^{3/2}=n^{o(1)}$. A Chernoff bound makes
loss greater than $n^{1/7}$ have probability at most
$\exp(-2D h^{3/2})$ on the good data for large $n$. All surviving
clock values agree exactly, and their row order and sides of the
cut agree. Use the argument in both directions. The additive
$n^{1/7}$ and the possible single boundary row are $o(hN^{1/6})$,
and the exceptional rate can be chosen arbitrarily large.
The same increasing-threshold sandwich as above proves the exact-row
version of~\eqref{eq:native-pin-rate}.

\subsection{A quartic example and its smoothing}
\label{sec:quartic-example}
The correction in Theorem~\ref{thm:native-log-constant} can be
specialized without an unknown order of degeneracy. There exists
a smooth positive profile of rate ratio three with a unique
quartic global maximum at an interior cut. In this example
$p=2$, $\gamma_*=1/12$, and the coefficient in global edge units
is $16^{-2/3}$.

Use the three blocks in Section~\ref{sec:lis-global-degeneracy}
with rates $1,3,1$ and lengths $A^2,1,C^2$. The first cut survival
is $u$, the second is $v$, and the last two optimized terms of the
half-action sum to $\psi(u,C)$. Write $z=(3/C)^2v^2$ and
$y=z/(1+z)$. The stationarity relation in the second cut and the
condition for stationarity in the first give
\[
 u=(C/3)y^{1/2}(1-y)^{-5/6},\quad
 v=u(1-y)^{1/3},\qquad
 A=D(u,C):=C u^2\sqrt{1-u}/v^{5/2}.
\]
At fixed $C$ the parameter $u$ increases strictly with $y$ on the
admissible interval $0<u<1$. The derivative $D_u$ has the sign
of $8y-3-10yu$. Indeed
$d\log\psi'/d\log v=-1/2+4y/3$ and
$d\log u/d\log v=1+2y/3$.
Thus $D_u<0$ for $y\le3/8$; for $y>3/8$ its sign is the sign of
\[
 C_0(y)-C,\qquad
 C_0(y)=\frac{3(8y-3)}{10 y^{3/2}}(1-y)^{5/6}.
\]
The latter expression for the sign comes from a positive smooth
factor multiplying $C_0(y)-C$. The derivative of $\log C_0$
has the sign of $27-36y-16y^2$. Hence $C_0$ has a unique interior
nondegenerate maximum at $y_*=(-9+3\sqrt{21})/8$.
Set $C_*=C_0(y_*)$, $u_*=(8y_*-3)/(10y_*)$, and $A_*=D(u_*,C_*)$.
Then $D$ decreases from infinity to zero with a double zero of
$D_u$ at $u_*$. The derivative of the optimized half-action
$A\sqrt{1-u}+\psi(u,C)$ is $(D-A)/(2\sqrt{1-u})$.
Consequently $u_*$ is its unique global maximum at these controls,
and its first deficit is strictly positive and quartic. The
survival-to-clock change has nonzero derivative there, so the order
is also four in clock height.

For completeness, smooth both jumps by inserting transition intervals
of length $e$ as in Section~\ref{sec:lis-global-degeneracy}, keeping
the plateaus and the first cut at the right endpoint of the first
plateau. Near $(u_*,C_*)$ the optimized right half-action
$\psi_e(u,C)$ and its derivatives through order four converge to the
step ones as $e\downarrow0$, and depend smoothly on the parameters.
Here is the shooting justification. With the first cut fixed, the
middle plateau admits a unique interior connector to each second
cut and has nonzero derivative of final height with respect to
initial momentum (use the explicit straight line in survival
coordinates). At the optimizing second cut the derivative of the
remaining matching equation is nonzero, because the second derivative
of the middle-plus-last action in $v$ is strictly negative.
Through either smoothed transition the rescaled finite-clock ODE
has a smooth state vector field multiplied by $e$, with uniformly
bounded state and parameter derivatives of every fixed order near
the connector. The terminal plateau contributes its explicit
smooth action. The implicit function theorem gives the smooth
continuation at the fixed first cut. To see it is the right
optimizer, use the uniform $O(\sqrt e)$ action comparison by
collapsing the transitions. Every sequence of competing optima
then has second cut converging to the unique strict one. Shooting
momenta converge too: at the free entrance to the last plateau
the optimal momentum is $C e^{-T/2}$, which is bounded away from
zero there. Backward ODE continuation across the compact intermediate
segments recovers the reference data. Local uniqueness of the
matching equation excludes a second optimum. The same compactness
argument applies as the first cut and $C$ vary close to their
reference values.

Put $D_e=2\sqrt{1-u}\,\partial_u\psi_e$. At the step critical
parameters $D_u=D_{uu}=0$, $D_{uuu}<0$ and $D_{uC}\ne0$.
For the last claim differentiate the positive-factor formula for
$D_u$ at fixed $u$: the derivative through $y$ vanishes since
$C_0'(y_*)=0$. Thus the two equations
$\partial_uD_e=\partial_u^2D_e=0$ have a smooth solution in
$(C,u)$ near $(C_*,u_*)$ by the implicit function theorem
(using the smooth continuation of the local ODE through $e=0$).
Take $A=D_e$ there. The strict negative third derivative persists,
so the first cut is again a strict quartic optimum, locally unique.
Outside a fixed neighborhood the step action has a strict gap,
preserved by the uniform action comparison at these nearby
parameters. This proves global uniqueness. Rescaling the label
interval to $[0,1]$ preserves the maximizing cuts and the quartic
order. At the fixed first cut both half-forms are strictly coercive,
as also follows from their nonsingular shooting derivatives. Varying
the cut along the optimizing halves gives a nonzero full variation
of zero quadratic cost, certifying degeneracy.

\section{Record crossings from the residual clock race}
\label{sec:residual-high-crossings}
There is an exact finite counterpart to the cluster problem. Split the
labels after $m$. Let $A(t)$ be the longest increasing chain on the
left formed by clocks at most $t$, and $B(t)$ its counterpart on the
right formed by clocks greater than $t$. The complete processes are
independent, and $L_n=\max_t (A(t)+B(t))$ by cutting any chain
between its last left clock and first right clock. At a positive
integer threshold $u$, let $H_j$ be the first height where $A$ reaches
$j$, or $+\infty$ if it does not. Define
\[
 I_j={\bf1}\{H_j<\infty,\ B(H_j)=u-j\},\quad
 U=\sum_{j=1}^{\min(m,u)}I_j .
\]
All clocks are distinct almost surely, so $U$ counts precisely the
upward jumps through $u$. The below-threshold event is
$\{B(0)<u,U=0\}$. Thus inclusion--exclusion gives its exact
probability in terms of the factorial moments restricted to
$B(0)<u$. The short-cycle analysis in \cite{Short} also uses
factorial moments of rare events. In this problem repeated
crossings of the same level can be grouped: keep a success $I_j=1$
only if none of the preceding $d$ indices was a success. The first
success always survives. Thus the probability of zero is preserved
and the remaining starts are more than $d$ indices apart.

The right process has the residual-clock law used in \cite{Cache}.
At height $t$ the right labels survive independently with probabilities
$e^{-t\theta_i}$, and subtracting $t$ leaves their original exponential
rates. At two heights the survivor sets are nested. Conditional on
all left clocks with $H_j=t<H_{j+d}=s<\infty$, two upcrossings
require the right score to fall by exactly $d$. Any maximizing right
chain at $t$ must lose at least $d$ of its labels by $s$. Summing
over possible increasing $d$-tuples gives the bound
\[
 \mathbb P(I_jI_{j+d}=1\mid\text{left clocks})
 \le \min\left(1,\frac{[(s-t)\sum_{i>m}\theta_i e^{-t\theta_i}]^d}{(d!)^2}\right).
\]
One factor $d!$ comes from the volume of the ordered time simplex,
the other from summing products of the initial clock densities over
sets of distinct labels. For comparison, independent copies of the
two survivor configurations would violate nesting with probability
$1-\prod_{i>m}[1-e^{-s\theta_i}(1-e^{-t\theta_i})]$. This is close
to one when a positive fraction of labels have bounded, positive rates
and both times remain in a compact subset of $(0,\infty)$.

\paragraph{An exact two-block calculation.}
First sample just the relative clock order on each side. Conditional
on these orders, successive waiting times on each side are independent
exponentials: at any stage the total remaining rate is the waiting
rate, independent of the identity drawn. If $i,j$ clocks have
occurred on the two sides and the remaining totals are $r_i,s_j$,
the next clock is on the left with probability $r_i/(r_i+s_j)$.
The left prefix LIS values $a_i$ and right suffix LIS values $b_j$
are already fixed by the two orders. A left step records a crossing
with index $a_{i+1}$ precisely when
$a_i+b_j<u\le a_{i+1}+b_j$. Summing along this two-dimensional
recursion integrates the interleavings exactly. To test two specified
records or sets of records, two bits of state suffice, giving
$O((m+1)(n-m+1))$ operations per pair of internal orders for fixed
tests. For the complete joint record distribution one retains all the
record flags. This calculation allows arbitrary positive rates.

At rates $(3,1,4,2,6,5)$, $m=3$ and $u=4$, the recursion gives
$\mathbb P(I_1)=32/1001$, $\mathbb P(I_2)=189544841/2683961280$,
$\mathbb P(I_1I_2=1)=17/4312$ and
$\mathbb P(I_1I_3=1)=13/21420$, where $\mathbb P(I_j)$ denotes
$\mathbb P(I_j=1)$. Direct enumeration of all 720 rankings agrees
with the full joint distribution. At rates $(1,1,300,3000)$ the
survival probabilities $q_j=\mathbb P(L_4\ge j)$ satisfy
\[
 q_2=136801/249301,\quad
 q_3=810869795732331/12273697441646051411,\quad q_4=1/119898922.
\]
Here $q_3^2<q_2q_4$. Thus an upper-tail log-concavity assumption
for arbitrary finite Luce arrays would fail. Positive results on
uniform permutations and specific integrable ensembles use other
hypotheses \cite{Xia,Li,LC}.

\section{High scores at one and two crossing heights}
\label{sec:crossing-rates}

Consider one degenerate global maximizer in the action coordinates of
Theorem~\ref{thm:main}. Write $k$ for its signed potential and
$Q(f)=\int_0^1(f'^2+kf^2)$. The following calculation also applies to any
continuous potential on $[0,1)$ with $|k(t)|\le C/(1-t)$, nonnegative
Dirichlet form, and a positive Dirichlet null solution $g$. Normalize
$g(a)=1$ at a fixed $a\in(0,1)$. As proved above for a degenerate
branch, $g$ vanishes linearly at the ends. Equivalently this follows
from $g''=kg$, the terminal integral equation, and nontriviality.
The form restricted to functions vanishing also at $a$ is
gradient-coercive: uniform convergence on bounded subsets of $H^1_0$
along subsequences gives convergence of the potential integral
(the terminal contribution is $O(\epsilon\Vert f'\Vert_2^2)$ on
$[1-\epsilon,1]$). A gradient-unit sequence with form tending to zero
would therefore limit to a null function vanishing at $a$, hence to zero,
which contradicts its normalization.

For one standard directed landscape define
\[
 Z(v)=\sup_{x(0)=x(1)=0,\ x(a)=v}
           \left\{|x|_{\mathcal L}-\int_0^1 k x^2\right\},
\]
using continuous paths of finite landscape length. The same landscape
is used at all pins. Das and Tsai \cite{DT} solve a related marginal variational problem for the parabolic Airy process. This section concerns the continuum score at
a prescribed crossing height. An upcrossing count in an exponential
row array also depends on the scores at neighboring heights.

\begin{theorem}\label{thm:pin-entropy}
For fixed real $v$, $b>0$,
\[
 \lim_{H\to\infty}H^{-3/2}\log\mathbb P\{Z(\sqrt H v)>Hb\}
       =-\tfrac43 b^{3/2}.
\]
For two pins $v_1,v_2$ in these rescaled coordinates and unit thresholds,
put $\lambda=|v_2-v_1|$. Then the joint limit is
\[
 \lim_{H\to\infty}H^{-3/2}\log\mathbb P\{Z(\sqrt H v_1)>H,\ Z(\sqrt H v_2)>H\}
       =-\tfrac43 E(\lambda),
\]
where
\begin{align}
 E(\lambda)&=\inf_{0\le l<a<r\le1}
 \frac{(1+\lambda^2 C(l,r)/4)^{3/2}}{\sqrt{1-3(r-l)/4}},
 \label{eq:joint-interval-entropy}\\
 C(l,r)&=\left(\int_l^a g^{-2}\right)^{-1}
             +\left(\int_a^r g^{-2}\right)^{-1}.
 \nonumber
\end{align}
For $\lambda=0$ set $E(0)=1$, and use a zero reciprocal for a divergent
integral. The limits hold also with non-strict thresholds. The one-pin
upper estimate extends to the supremum over a fixed compact interval of
rescaled pins, with equality for any nonempty such interval.
\end{theorem}

\paragraph{The landscape input and compactness.}
Das, Dauvergne and Vir\'ag \cite[Theorem~1.1 and Section~6]{DDV}
give a good large-deviation principle for
$e_H(x,s;y,t)=H^{-1}\mathcal L(\sqrt H x,s;\sqrt H y,t)$
of speed $H^{3/2}$. The topology is uniform convergence on bounded
sets of ordered endpoints, including arbitrarily small positive
time gaps. A finite-rate metric $e_\mu$ has a nonnegative measure
supported on a countable collection of $H^1$ graphs. Its time density
on a graph is denoted by $\rho$. Its cost is $4K/3$, where
$K=\int\sqrt{\rho}\,d\mu$. Thus a disjoint segment of density $q$
costs $\int q^{3/2}$ in units of $K$. The $e_\mu$-length of an
$H^1$ path equals its reward $\mu(\mathrm{graph}\,x)$ minus
$\int x'^2$. Paths of infinite Dirichlet energy have length
$-\infty$: on any partition the sum of rewards available on its
disjoint time slabs is bounded by $K^{2/3}$, by H\"older. For the
Dirichlet metric $d(x,s;y,t)=-(y-x)^2/(t-s)$ one has
$d\le e_\mu\le d+K^{2/3}(t-s)^{1/3}$.

Here are details allowing the unbounded path optimization and the
singular potential in this application of the metric principle.
Write $W(x)=\sup_{0\le t<1}|x(t)|/(1-t)^{1/4}$.
Every bounded path of finite landscape length has finite $W$.
Indeed, on its bounded spatial range the landscape has an almost
sure upper parabolic bound $d+C$ including small time differences
\cite[Corollary~10.7]{DOV}. Splitting any length-bounded path at two
times gives a $1/2$-H\"older estimate, since both outer increments
are bounded above. This also applies in $e_H$.

On $W\le R$, existence of a path attaining an approximate score
threshold is closed at every finite-rate limit metric, allowing
compact pin constraints. To see this, $|\int kx^2|\le2CR^2$ bounds
the path lengths below. For a sequence of metrics approaching $e_\mu$
the same three-piece argument gives a uniform $1/2$-H\"older constant,
since their increments on the common bounded range are at most
$d+K^{2/3}+o(1)$. Along a uniformly convergent subsequence the length
is upper semicontinuous, by the infimum over fixed finite partitions.
The potentials converge by domination with $CR^2(1-t)^{-1/2}$.
These arguments also preserve a lower shell condition $W\ge1$:
the H\"older bound makes the weighted ratio uniformly small at the
terminal end. One can take the closure of the event in metric space
when using the large-deviation upper bound, since only finite-rate
limit points affect it.

To discard $W>R$, the closed unit annulus $1\le W\le2$ for
scores at least zero and pins of magnitude $\le\delta$ has strictly
positive rate when $\delta W(g)<1$. Otherwise goodness gives a
zero-rate witness in the Dirichlet metric. Such a witness must be
a null multiple of $g$, excluded by the annulus and pin. On a dyadic
shell $B\le W\le2B$ divide positions by $B$ and scores by $B^2$.
The new metric is exactly $e_{HB^2}$, and the fixed compact set of
pins shrinks into $[-\delta,\delta]$ when $B$ is large. The shell
probability is consequently at most $\exp(-cH^{3/2}B^3)$, uniformly
for large $H,B$. Sum over dyadic shells. For two witnesses a union
bound controls either leaving the bounded region. This proves the
upper bound by minimizing entropy subject to the existence of
$H^1_0$ paths with the specified pins and rewards at least
$b+Q(x)$ at level $b$. For one pin, $Q\ge0$ and H\"older gives
$K\ge b^{3/2}$. A constant density $b$ on $vg$ attains this value.

\paragraph{Computing the two-pin cost.}
Let $x_1,x_2$ be witnesses for unit scores, let $D=x_2-x_1$, and
let $m$ be the measure of the times where $D\ne0$. Give each graph
multiplicity one on the disjoint part and their common graph
multiplicity two. H\"older bounds their total collected reward by
$K^{2/3}(8(1-m)+2m)^{1/3}$. The two demands sum to at least
$2+Q(D)/2$, by the parallelogram identity and nonnegativity.
Consequently
\[
 K\ge(1+Q(D)/4)^{3/2}(1-3m/4)^{-1/2}.
\]
This is attained for each admissible difference path (with the
appropriate sign at $a$). Use the two paths $(v_1+v_2)g/2\pm D/2$,
which have equal form $Q(D)/4$ since $g$ is null. Plant density $c$
on each disjoint part and $4c$ once on the common graph, where
$c=(1+Q(D)/4)/(4-3m)$. Both demands hold with equality.

For $\lambda>0$ retain only the connected component $(l,r)$ of
$\{D\ne0\}$ containing $a$. Every omitted component has
nonnegative form, and the removal decreases the support measure.
To minimize energy on this interval use
$Q(D)=\int g^2 ((D/g)')^2$.
Integration by parts proves the identity by exhaustion. The boundary
term tends to zero because $|g'/g|=O(1/\min(t,1-t))$ and
$D(t)^2=o(\min(t,1-t))$ for $D\in H^1_0$.
Cauchy--Schwarz on each side of $a$ gives minimum
$\lambda^2 C(l,r)$. It is attained by taking $D/g$ proportional to
the integral of $g^{-2}$ from the finite nonphysical endpoint
towards $a$ on each side, with its value at $a$ fixed. At a physical
endpoint use the constant ratio on that side. The two pieces fit at
$a$, and $D$ has support closure $[l,r]$. This proves the entropy
formula.

\paragraph{An open event attaining the lower bound.}
A deterministic path can have infinite negative length in the random
metric, so the lower bound uses actual geodesics. Use one of the
explicit systems of witnesses just constructed, arbitrarily close to
the infimum. Increase the reward density by a small positive constant
on their union for a strict score margin. This changes the cost by
$o(1)$ as the added density tends to zero. The witness paths are
piecewise Lipschitz and the planted density is bounded by a constant
$D_0$. Thus the planted metric lies between $d$ and $d+D_0(t-s)$.
Take a common finite time mesh containing $a$ and join successive
witness sites by geodesics of $e_H$. On the open event that the two
metrics are within $\eta$ on a large bounded cylinder, a geodesic on
a cell of duration $h$ stays close to the chord. Indeed, at duration
$y$ into the cell the parabolic penalty for displacement $z$ from
the chord is $z^2(1/y+1/(h-y))\le D_0h+3\eta$.
This follows by comparison with the endpoint lower bound $d-\eta$
and the two upper increments. A first-exit argument makes the same
estimate valid on the whole cell. Summed lengths dominate the
planted path length minus the number of cells times $\eta$.
First choose the mesh fine and then $\eta$ small. Away from the
terminal endpoint the potential integrals approximate the prescribed
ones by uniform path approximation. At the terminal end the polygonal
interpolant of each witness is bounded by
$\Vert x'\Vert_2\sqrt{1-t}$ (Cauchy--Schwarz on the interpolant),
and the deviation on any cell is bounded by
$\sqrt{D_0h+3\eta}\sqrt{1-t}$.
Thus the integrals over $[1-\epsilon,1]$ are bounded by $C'\epsilon$,
uniformly. This proves that the open event forces all desired
exceedances. The metric lower bound at the planted measure, followed
by removal of score slack, completes the proof of
Theorem~\ref{thm:pin-entropy}.

\begin{corollary}\label{cor:pin-spacing}
As $\lambda\downarrow0$ the joint rate $4E(\lambda)/3$ is
$4/3+2\lambda+O(\lambda^2)$. It equals $8/3$ at every
$\lambda\ge\lambda_c$ for some $0<\lambda_c<\infty$ depending on
$g$ and $a$. For $0<\lambda<\lambda_c$ it lies strictly between
$4/3$ and $8/3$.
\end{corollary}
\begin{proof}
For a short interval let $h=a-l$, $j=r-a$, $m=h+j$. Since $g(a)=1$
and $g$ is locally Lipschitz, $C(l,r)=h^{-1}+j^{-1}+O(1)$,
uniformly in the split. Testing $h=j=\lambda$ gives
$E(\lambda)\le1+3\lambda/2+O(\lambda^2)$.
Every near minimizer for which the quotient is $1+O(\lambda)$
has $m=O(\lambda)$ and $\lambda^2 C=O(\lambda)$. Expanding there
gives $1+3(\lambda^2 C+m)/8+O(\lambda^2)$.
Use $h^{-1}+j^{-1}\ge4/m$ and minimize $m+4\lambda^2/m$.
Strict inequality $E(\lambda)>1$ for every $\lambda>0$ follows
also directly: approaching one would require $m\to0$ and
$\lambda^2 C\to0$ simultaneously.
The full interval has cost two. An interval with $m<1$ betters it
precisely when
\[
 \lambda^2 < \frac{4[(4-3m)^{1/3}-1]}{C(l,r)} .
\]
Define $\lambda_c^2$ as the supremum of this ratio over $m<1$.
It is positive. Since $g(t)\ge c t$ on $[0,a]$ and
$g(t)\ge c(1-t)$ on $[a,1]$, one has $C(l,r)\ge c^2(l+1-r)$,
also for physical endpoints. The numerator is $O(1-m)$,
which proves finiteness and the stated transition.
\end{proof}

The rates refer to probabilities on the logarithmic scale with
$\lambda$ fixed as $H\to\infty$. Equality with $8/3$ means equality
of exponential costs; the quotient of the joint probability by the
product of the single probabilities is undetermined. Likewise the
small-$\lambda$ expansion is an iterated limit. It does not identify
the cluster law at spacings shrinking with $H$.

\section{Two prescribed crossings in the original clock model}
\label{sec:native-pair}

Fix a degenerate globally maximizing branch and its normalized full
action chart $(u,v)$ with Poisson density $NR(u,v)$, where
$N=n(J_*/2)^2$. Fix the raw label whose horizontal action coordinate
is $a\in(0,1)$. Let $k,g$ be as in Theorem~\ref{thm:pin-entropy}, with
$g(a)=1$. Use the same sample for the two passages.

\begin{theorem}\label{thm:native-pair}
Fix $A>0$. Suppose $h=h_N\ge A(\log N)^{2/3}$, $h=N^{o(1)}$,
and write $\alpha=\sqrt h\,N^{-1/6}$. For $i=1,2$, prescribe
the pin $(u,v)=(a,a-2\alpha v_{i,N})$, where $v_{i,N}\to v_i$.
Let $L_i$ denote the passage compatible with this pin. In the Poisson
clock model, at $\lambda=|v_2-v_1|$,
\[
 \lim_{n\to\infty} h^{-3/2}\log
 {\mathbb P}\{L_1\ge2\sqrt N+hN^{1/6},\
                  L_2\ge2\sqrt N+hN^{1/6}\}
      =-\tfrac43 E(\lambda),
\]
with $E$ given by~\eqref{eq:joint-interval-entropy}. The same conclusion
holds for the fixed-size iid model and the deterministic rows using
the corresponding raw label and two raw clock values.
\end{theorem}

\begin{proof}
Put $s=(u+v)/2$ and $w=(u-v)/(2\alpha)$ in the \emph{same full chart}
for both paths. The prescribed sites have symmetric times
$a-\alpha v_{i,N}$ and moderate transverse positions $v_{i,N}$.
All the limits below apply also when the two thresholds are
$(1+o(1))h$.

\paragraph{Confinement in the common chart.}
Use a rough exceptional probability at most $\exp(-D h^{3/2})$ for
a fixed $D>8/3$. The rate can be prescribed arbitrarily in the
confinement proof of Proposition~\ref{prop:native-pin}. Apply it for
each of the two pins in the separately fitted stationary half charts.
Their joint stationary action is at most $J_*$, so a path at the
threshold here is high enough for that confinement. Radius and
probability constants absorb the ratios of the normalizations, which
tend to one. Other global branches have different heights at the fixed
label and cannot provide further optimizers at the reference pin.
The strict macroscopic gap and the half shooting estimates are thus
available also when there are several global branches.

The conversion to the reference chart preserves a bound
$|w|\le B$ and $|w|\le B(1-s)^{1/4}$ at the terminal end, for a
fixed $B$. On compact parts this follows from smooth coordinate
dependence, uniformly bounded inverse derivatives and the
$O(\alpha)$ change in raw pin height. For the terminal collar, write
$T_b(x)$ for the fitted raw stationary clock. The uniform analytic
expansion of $e^{-f(x)T_b(x)}/(1-x)$ and the terminal shooting inverse
give $|T_b(x)-T_*(x)|\le C\alpha$. Both terminal vertical coordinates
have derivatives comparable to $e^{-f(1)t}$, by the inverse-clock
momentum estimate of Section~\ref{sec:shots}. Thus their change of
vertical coordinate is uniformly Lipschitz and preserves comparability
of their distances to the top edge. Their horizontal distances to the
right edge are both comparable to $1-x$. The change of the reference
vertical coordinate between the two stationary clocks at label $x$
is $O(\alpha(1-x))$. Adding these two errors gives the claimed weighted
bound. This computation applies with the fixed positive scale factors
of the two half charts.

Use one vertical-envelope master for this one common chart at radius
$B\sqrt h$. The rough all-rectangle upper estimate and three-piece
argument of Proposition~\ref{prop:native-pin} then give, simultaneously
for each candidate path,
\begin{equation}\label{eq:native-pair-mod}
 |w(s)-w(t)|^2\le C_{A,B,D}(|s-t|+o(1))+o(1).
\end{equation}
In particular at the fixed time $a$ the ordinate on path $i$ is
$v_i+o(1)$. The random path still passes through its prescribed raw
site. We only used the modulus to relax this constraint for the upper
bound.

\paragraph{Upper bound for two paths.}
Fix a last time interval of duration $\delta>0$, and take a finite
common time partition of mesh at most $\Delta$ on $[0,1-\delta]$,
containing $a$. Snapshot both paths in bins of width $\xi$ in $w$
at every partition time. Allow initial and final ordinates only zero.
Write $v_{ij}$ for the bin representatives, $l_j$ for the slab
durations and $\phi_i$ for the resulting linear interpolants.
Use only itineraries consistent with the uniform bound and
modulus~\eqref{eq:native-pair-mod}. On every nonterminal slab the
necessary corridor for path $i$ has moderate positions within
$\xi+C\sqrt\Delta+o(1)$ of $v_{ij}$. Compare with the homogeneous
intensity $N(1+\alpha^2\lambda_{ij})$ on this corridor, where
$\lambda_{ij}=-k(s_j)v_{ij}^2+e_{ij}$ and the upper errors tend to zero
as in Proposition~\ref{prop:native-pin}. On the last slab use the
common rectified vertical envelope. Call a nonterminal slab separated
when the two necessary corridors are disjoint, for instance when
$|v_{1j}-v_{2j}|>2\xi+3C\sqrt\Delta$ with $C$ increased if necessary
for the fixed parameters and all sufficiently large $N$. Treat the
terminal slab as shared regardless of the paths.

For each itinerary the homogeneous masters can be chosen independent
across the slabs. In a separated slab use only the restriction of the
native Poisson cloud to the two indicated disjoint deterministic
corridors. Construct the two scalar majorants there, then complete
each independently to the rest of its homogeneous plane. The two
masters in this slab are independent. In any other slab the two
masters need only have their prescribed marginals; couple them
with the native cloud to dominate the indicated corridors by a
common Poisson height marking, then complete their marginal clouds.
In the terminal slab the two masters may use the same rectified data
inside the slab. In all cases their auxiliary noises outside the
respective original slab are independent of the entire native cloud.
Consequently the independent-filler argument of
Proposition~\ref{prop:native-pin} is valid simultaneously for both
witnesses. Select the two witnesses from the native cloud first.
Given their actual endpoints the finitely many auxiliary fillers all
reach their required lower heights with conditional probability at least
$1/2$ by a union bound. Independence between the two witnesses is
unnecessary.

Let $Y_{ij}$ be the centered extended homogeneous scores divided by
$N^{1/6}$, using extension time $\eta>0$. The energy estimate in
Proposition~\ref{prop:native-pin} gives, on the resulting extended
event, for each $i$,
\begin{equation}\label{eq:native-pair-budget}
 \sum_j Y_{ij}/h\ \ge\ 1+Q(\phi_i)-\varepsilon .
\end{equation}
Here and below $Q$ refers to the full reference chart. The error from
the terminal potential is bounded by $C(\sqrt\delta+\xi)^2$, since
the end ordinates of $\phi_i$ are zero and \eqref{eq:native-pair-mod}
bounds their size at $1-\delta$. The envelope costs at most
$CB^2\sqrt{2\delta}+o(1)$. The other errors tend to zero by taking
$\delta$ small, then the interior mesh $\Delta$ small, then the filler
time $\eta$ small relative to the fixed partition and the bin width
$\xi$ small relative to $\sqrt\eta$. This conclusion uses the
energy estimate before invoking nonnegativity of the form. All errors
can be made uniform over the finite itineraries, since the ordinates
and their modulus are bounded. In particular, when passing through a
sequence of finer fixed partitions one can arrange that the errors,
bin widths, and $\eta$ times the number of slabs all tend to zero.

Discretize the positive parts of the two collections $Y_{ij}/h$ on a
finite nonnegative mesh. Write $r_{ij}$ for their rounded-down values
and $L_j=l_j+2\eta$. One may first discard very high individual
values at an exponential rate greater than $D$, uniformly by the
sharp homogeneous one-point upper bound: all $L_j$ are at most two,
and a fixed sufficiently large cutoff suffices. For each fixed
partition the total errors from rounding can then be made arbitrarily
small. By the sharp homogeneous one-point estimate and independence
across slabs, the negative logarithmic cost in units of $4h^{3/2}/3$
is bounded below by
\[
 K=\sum_{j\ {\rm separated}}\frac{r_{1j}^{3/2}+r_{2j}^{3/2}}
                                      {\sqrt{L_j}}
      +\sum_{j\ {\rm shared}}\frac{\max(r_{1j},r_{2j})^{3/2}}
                                      {\sqrt{L_j}} .
\]
On a shared slab this follows by bounding the joint probability by
the smaller marginal probability. Separation gives the product bound.
The finite number of profiles at each fixed resolution and the
factor two for the fillers have zero logarithmic cost.

Let $m_\Delta$ be the total unextended duration of separated slabs.
In H\"older's inequality count each shared maximum twice, and each of
the two separated scores once. It gives
\[
 \sum_{ij}r_{ij}
 \le K^{2/3}\{8(1-m_\Delta)+2m_\Delta
                  +16\eta\,(\#\hbox{ slabs})\}^{1/3}.
\]
In the reverse direction \eqref{eq:native-pair-budget} bounds this
sum below by $2+Q(\phi_1)+Q(\phi_2)$ minus the errors.
Consider any sequence of finer fixed configurations at bounded cost
capable of approaching the resulting infimum. Their summed energies
are bounded: the ordinate bound controls their potential integrals
on compact times, and on the final collar the weighted bound
$|\phi_i(s)|\le C(1-s)^{1/4}$ holds up to vanishing bin errors.
More explicitly, pick the bins sufficiently fine that
$\xi^2|\log\delta|\to0$; on the nonterminal grid choose mesh
$\Delta=o(\delta)$ so the weighted bound holds with an absolute
factor uniformly there. On the straight terminal segment the preceding
bound by $C(\sqrt\delta+\xi)^2$ applies. Thus
$\sup\int|k|\phi_i^2<\infty$, and the budget and H\"older bound imply
$\sup\int|\phi_i'|^2<\infty$. Extract uniform and weak-$H^1_0$ limits
$x_i$. They satisfy $x_i(a)=v_i$. Their potential integrals converge
by the compact form bound at the terminal end.
Every compact subinterval on which $|x_1-x_2|$ is bounded away from
zero consists of separated slabs up to boundary errors for fine
enough resolution. Exhausting the open set where the limits differ
gives $\liminf m_\Delta\ge m=|\{x_1\ne x_2\}|$. Lower semicontinuity,
the parallelogram identity and $Q\ge0$ therefore yield
\[
 \liminf K\ \ge\
 \frac{(1+Q(x_2-x_1)/4)^{3/2}}{\sqrt{1-3m/4}}
 \ \ge\ E(\lambda)
\]
by the deterministic calculation in Theorem~\ref{thm:pin-entropy}.
This proves the upper bound.

\paragraph{Lower bound from native Poisson points.}
For $\lambda>0$, choose a near-minimizing interval $(l,r)$ in
\eqref{eq:joint-interval-entropy}. Use the corresponding piecewise
Lipschitz witnesses
$x_{1,2}=(v_1+v_2)g/2\mp D_0/2$, assigning signs to match the two
pins. They are distinct precisely on $(l,r)$. As in
Theorem~\ref{thm:pin-entropy}, prescribe reward density $q_i=c$
along each separate curve and $q_i=4c$ once on the common curve.
These give $\int q_i=1+Q(x_i)$. For $\lambda=0$ take the common
curve $v_1g$ and constant reward one. Increase the prescribed
densities on their union by a fixed $\epsilon>0$ to create slack.

First consider distinct limiting pins. Trim fixed terminal and initial
durations $\delta$ and partition the compact middle at all the
internal split and meeting times and at $a$, with maximum cell size
$\Delta$. On each path take native sites of moderate ordinate $x_i$
at the successive vertices. At the pin itself use its exact site
$(a,a-2\alpha v_{i,N})$, so its symmetric time changes by $O(\alpha)$
and its ordinate by $o(1)$. Each fixed neighboring cell retains positive
duration. In its deterministic center one uses the *actual* duration
so all first-order time shifts cancel upon summation. This perturbs
the discrete energy by $o(1)$ at fixed mesh. On common portions keep
identical vertices for the two trials.

For one compact cell of duration $d>0$, let $Q_0$ be its assigned
positive reward density after adding slack. Use a tube about the
straight segment between its actual sites, of physical half-width
$B\alpha d$ in the common action chart. On this tube the intensity
exceeds $N(1+\alpha^2\lambda^-)$ with
\[
 \lambda^-=-k(s_j)x_i(s_j)^2
       -O_{\delta,x,B}\big(\Delta+\omega_{k,\delta}(\Delta)\big)-o(1).
\]
The constants are uniform since the witnesses are Lipschitz and
bounded. For a homogeneous minorant in that tube, its exact
square-root-area center equals the original tangent plus
\[
   hN^{1/6}\{\lambda^- d-(x_i(s_{j+1})-x_i(s_j))^2/d+o(1)\}
\]
at the fixed mesh, with actual times and ordinates in this expression.
Request an additional $Q_0 d hN^{1/6}$ over this minorant's center.
The cell has limiting log cost $(4/3)Q_0^{3/2}d$ in units $h^{3/2}$.
Indeed the area-preserving axis dilation flattening the chord's
rectangle tends to the identity as $N\to\infty$ at fixed mesh,
and sends chord distance to a uniformly comparable distance from
the square diagonal. The normalized transversal parameter is at
least $cB\sqrt h\,d^{1/3}$. By Hammond--Sarkar, Theorem 2.6, the
probability of an escaping extreme geodesic is at most
$2\exp(-c'B^3h^{3/2}d)$. Choose $B$ first large enough to beat the
largest of the finitely many reward densities' exponents, then take
the compact mesh fine to control the intensity minorant. Subtract the
escape bound from the sharp one-point probability. This proves the
same logarithmic lower bound for the \emph{increasing} native event
that an adequately long chain exists inside the deterministic tube.

The trimmed caps need no extra reward. At each cap gate their true
stationary action in normalized units is at least $2\delta-C\alpha^2
\delta$. To check this, interpolate in the common chart along the
straight chord from the outer zero to the gate with moderate
displacement $O(\delta)$, using the Lipschitz bound on $x_i$. The
kinetic deficit is $O(\alpha^2\delta)$. At the terminal cap,
$|u-v|\le C\alpha(1-s)$, so the chart derivative bound
$|\partial_v\log R|\le C|u-v|/(1-v)$ gives
$|\log R|\le C\alpha^2(1-s)$ along this chord. The initial cap has
bounded mixed derivative. This proves the action claim. At fixed
$\delta$, the cap optimizers for the moving gates have uniformly
regular stationary charts by the pinned half compactness and local
shooting at the corresponding interior gate, also when its label
changes by $O(\alpha)$. The diagonal-block estimate of
Theorem~\ref{thm:tenth-logarithmic} supplies a cap chain reaching
this action times $\sqrt N$ minus $h^{1/2}N^{1/6}$ with probability
tending to one. The cap passage exceeds a deterministic threshold,
so its event too is increasing.

Impose the individual native tube events once per common cell,
twice per separate cell, and impose the cap lower events. Independent
data give products when the raw rectangles are disjoint. In every
case positive association of Poisson points gives the product
\emph{lower} bound for this finite family of increasing events;
the splitting vertices and overlapping strips do not invalidate it.
All successive native chains along each witness concatenate through
the prescribed sites. Summing their actual tangent baselines gives
$2\sqrt N$ for each. Riemann sums of squared chord slopes converge
to the Dirichlet energies and the compact potential sums to their
integrals. The removed potential, kinetic and reward integrals
are $O(\delta)$, since $x_i$ is Lipschitz and vanishes at the ends.
Choose $\delta$ and the compact mesh fine enough for the added
strict score margin. The resulting exponent divided by $4/3$
is no larger than the integral of $q_i^{3/2}$ over the two graphs
with common pieces counted once, up to the added slack and vanishing
errors. Letting the slack decrease and optimizing $(l,r)$ gives
$E(\lambda)$.

If the limiting pins coincide but the prescribed sites differ, choose
a fixed short interval of radius $\tau$ about $a$ and treat the
two paths as separate on that interval. Use the exact two pin sites,
the common curve outside, and the same limiting ordinates at the
other vertices. For every fixed mesh the altered energy and
potential errors still tend to zero. Counting the two rewards
separately on that interval costs only $O(\tau)$ in the rate.
Send $\tau\downarrow0$ to obtain $E(0)=1$.

Finally apply the two-sided Poisson count sandwiches of
Section~\ref{sec:native-pin} to the intersection event, which is
increasing. Scaling the intensity in those sandwiches changes $N$
by a $1+o(1)$ factor, the tangent by $o(hN^{1/6})$ and the
standardized pin ordinates by $o(1)$. For the deterministic grid use
the side-stratified label coupling at the common fixed label. Select
a witnessing chain at each of the two prescribed raw clock heights
and apply the proven conditional mark-loss bound to each by a union
bound. Their retained points preserve both raw clocks. The total
exceptional probability can be made $\exp(-D h^{3/2})$ for any fixed
$D$, larger than the joint cost. Threshold slacks can then be removed:
multiplying $h$ by $1\pm\epsilon$ replaces limiting ordinates by
$v_i/\sqrt{1\pm\epsilon}$, and $E$ is continuous. Indeed its
formula is an infimum of continuous functions and hence upper
semicontinuous. Lower semicontinuity at $\lambda>0$ follows by
taking convergent subsequences of near-minimizing intervals, whose
endpoints stay away from $a$ on the corresponding sides because
$C(l,r)$ diverges there; at zero use $1\le E(\lambda)\le1+O(\lambda)$.
This proves the two transfers and the theorem.
\end{proof}

\section{The leading constant for maxima of the continuum crossing process}
\label{sec:continuum-pin-maximum}

Use the hypotheses and normalization of Theorem~\ref{thm:pin-entropy}.
In the same landscape at all pins, almost surely,
\begin{equation}\label{eq:continuum-sharp-maximum}
 \lim_{T\to\infty}\frac{\sup_{0\le v\le T}Z(v)}{(\log T)^{2/3}}
       =(3/4)^{2/3}.
\end{equation}
The argument below compares lengths on common time slabs. In particular
it does not require a coupling of the Luce array to the landscape on
a pin window growing with the sample size.

\paragraph{Moving a constrained score.}
Let $I=[s,t]\subset[0,1]$, $p=vg$ and
$D_I(v)=v^2\int_I(g'^2+kg^2)$. Consider relative paths $z$ on $I$
with zero values at both ends, optionally imposing $z(a)\in V$ for a
compact $V$ when $a$ is in the interior. Write $S_I(x)=|x|_{\mathcal L}
-\int_I kx^2$. The following one-sided comparison will be used twice.
Given $R'>R$, the probability that some physical path $x=p+z$ has
$S_I(x)+D_I(v)>b$ with $\|z\|_\infty<R'$ is at least the corresponding
probability for $S_I(z)>b$, $\|z\|_\infty<R$, in the zero frame.
If $t=1$ use the weighted norm $\sup_{u<1}|z(u)|/(1-u)^{1/4}$
on both sides instead. All endpoint and pin constraints are transported
by the displayed shift.

Here are details requiring only the ordinary landscape symmetries.
Interpolate $p$ by polygons $p_m$ on refining meshes containing all the
constrained times. On each affine slab spatial translation and skew
stationarity produce a standard landscape in its translated frame.
Compose the independent slab landscapes to obtain one standard
landscape $\mathcal L_m$. For all paths simultaneously,
\[
 |z+p_m|_{\mathcal L}
   =|z|_{\mathcal L_m}-2\int_I p_m'\,dz-\int_I(p_m')^2 .
\]
The middle integral is the sum of affine slopes times path increments;
the identity follows by subdividing lengths at the finitely many slab
boundaries. Thus the only $z$-dependent error in replacing the score
difference by $-D_I(v)$ is $2\int_I z\,(d p_m'-k p_m\,du)$,
by summation by parts and zero relative endpoints. The measures $d p_m'$
on the open interval have uniformly bounded variation and converge weakly
against continuous zero-endpoint functions to $p''\,du=kp\,du$.
Indeed $g'$ is absolutely continuous and $g''=kg$ is bounded since
$g(1)=0$ and $g'$ is bounded. The polygonal slopes are cell averages
of $p'$ and their total variation is at most its variation.
Moreover $k p_m\to k p$ in $L^1$: at the possibly singular last end
$|p_m(u)|\le\|p'\|_\infty(1-u)$, and elsewhere use continuity.
The constant terms converge as well.

On paths in the radius-$R$ zero-frame class with $S_I(z)>b$,
the absolute potential cost is bounded deterministically (at the last
end use the weighted norm). Their lengths thus have a common
lower bound. In a bounded spatial region, the three-piece shape bound
of the preceding section gives them a common random $1/2$-H\"older
bound. Since $\mathcal L_m$ is marginally standard, except with any
prescribed probability these candidates belong to the same
\emph{deterministic} compact set of continuous paths, uniformly in $m$.
Weak convergence of the signed measures with bounded variation makes
the error uniform there. Also $p_m-p\to0$ in the specified norm:
at the last endpoint use uniform convergence of the polygonal slopes
to $p'$ off mesh vertices and $p_m(1)=p(1)$. Test any successful
zero-frame path in $\mathcal L_m$ as $x=z+p_m$ in $\mathcal L$.
Its constraint sites agree with those for $p$, and the larger radius
provides a buffer. First take a strict score margin and then let that
margin and the compactness exception decrease to zero. This proves
the comparison without requiring a pre-existing smooth-shear coupling.

On the full interval $p(0)=p(1)=0$ and $D_{[0,1]}(v)=0$.
Letting radii grow without bound covers every finite-length candidate
by the weighted bound in Section~\ref{sec:crossing-rates}. Applying
the comparison to $V$ with shift $v$ and to $V+v$ with shift $-v$
proves equality in law of $\sup_{w\in V}Z(w)$ and
$\sup_{w\in V+v}Z(w)$. Simultaneous tests of finitely many compact
pin sets and thresholds use the same polygonal frames and the union
bound for compactness exceptions. In particular the pin field is
strictly stationary. The one-sided version also gives, for each end
slab with physical endpoints on $vg$, a stochastic lower comparison
to its compensated zero-frame score, without a radius restriction.

\paragraph{An independent family of core trials.}
Fix a small $e>0$ with $a\in I=[e,1-e]$, and put $\tau=1-2e$.
For $H>1$ test centers $v_j$ spaced $3\sqrt H/\min_I g$ in $[0,T]$.
In the open tube $|x-v_jg|<\sqrt H$ optimize the core score with
the path pinned to $v_jg$ at $e,a,1-e$. These scores are functions
of independent local landscape noises. In detail, the internal
metric sigma-fields of disjoint rectangles are independent, and
factor over subdivisions
\cite[Theorem~1.9, property {\rm N3} and the local noise construction]{GGH}.
For each fixed $H,T$ the trial tubes are finitely many compactly
separated spatial bands on the common time slab. Subdivide time
finitely finely so they lie in disjoint spatial rectangles on each
subslab, using continuity of their center curves. The constrained
score in an open tube is measurable in the internal rectangle
metrics: subdivide along a candidate and use internal lengths in the
rectangles containing each piece, then take suprema over paths.
Internal and original lengths agree along a path that stays strictly
inside a spatial rectangle: by the global parabolic shape estimate,
unrestricted geodesics between sufficiently close successive path points
stay in the rectangle (the exact two-piece shape deficit controls
deviation from the chord). Use nested interior buffers, or restrict
first to paths with a positive buffer and exhaust. End sites at common
subslab times are obtained as limits from inside. Thus independence
concerns the local restricted scores; unrestricted metric queries
with endpoints in different tubes need not be independent.

For one trial, after adding $D_I(v_j)$ the moving-frame comparison
gives the zero-frame lower bound in a tube of radius $\sqrt H/2$.
For any fixed $\eta>0$, the probability $p_H$ that this zero-frame
score exceeds $(1+\eta)H$ satisfies
\[
 \liminf_{H\to\infty}H^{-3/2}\log p_H
   \ge -\frac{4(1+\eta)^{3/2}}{3\sqrt{\tau}} .
\]
Indeed plant constant reward density $q>(1+\eta)/\tau$ on the
zero line during $I$ in the DDV scaled coordinates; the rate is
$4\tau q^{3/2}/3$. In a small open bounded-cylinder metric
neighborhood of this planted metric, concatenate actual geodesics
between the zero endpoints of $[e,a]$ and $[a,1-e]$. The two-piece
parabolic inequality in the proof of Theorem~\ref{thm:pin-entropy}
puts them strictly inside scaled radius $1/2$, and the bounded
potential cost tends to zero with the neighborhood size. Their
combined score exceeds $1+\eta$. Apply the metric lower bound,
then decrease $q$. It is the resulting score event that is local
to the trial tube.

Select the first successful compensated core using only the noise on
the core time slab. On its two missing time intervals append paths
with endpoints at the selected $v_jg$. Conditional on the core,
the two end noises retain their marginal laws. Their compensated
scores have stochastic lower comparisons uniform in the selected
$v_j$: in the zero frame a homogeneous initial geodesic supplies
negative loss with every finite moment. On $[1-e,1]$ concatenate
zero-pinned geodesics on dyadic intervals of lengths $h\downarrow0$.
Their absolute lengths have moment norms $O_p(h^{1/3})$. The
moments of their squared transversal maxima are $O_p(h^{4/3})$
by homogeneous scaling and transversal tails, and $\int |k|$
on each such interval is bounded. These are summable estimates,
giving every finite moment for the lower loss on the terminal end.
The countably concatenated path has length at least the sum of its
piece lengths: for any finite partition insert the dyadic cuts
through the last cut before time one, bound by the sum on all
complete pieces and let the remaining diagonal endpoint increment
tend to zero by the homogeneous shape estimate. Thus the end
comparisons apply to finite-length candidates. Their deterministic
drifts and that on the core sum to $v_j^2Q(g)=0$.

\paragraph{Taking the maximum.}
For $c<(3/4)^{2/3}$ put $H=c(\log T)^{2/3}$ and take $e,\eta$ small
enough that $4c^{3/2}(1+\eta)^{3/2}/(3\sqrt{\tau})<1$.
There are order $T/\sqrt H$ independent tests, giving probability
at most $\exp(-T^\xi)$ that none succeeds, for some $\xi>0$.
Only the two end pieces corresponding to the \emph{selected} center
need succeed. Their probability of a combined loss above $\eta H$
is $O_p(H^{-p})$ for any fixed $p$. These two failure probabilities
are summable along $T=2^m$ if $p>3/2$. This yields the required
lower limit almost surely by Borel--Cantelli.

For $c>(3/4)^{2/3}$ bound the maximum on $[0,T]$ by a union over
unit pin intervals. Each has the same law by the two-sided
comparison, and Theorem~\ref{thm:pin-entropy} bounds its exceedance
probability by $\exp[-(4/3-o(1))H^{3/2}]$: the corresponding
rescaled interval $[0,H^{-1/2}]$ is contained in $[0,1]$.
The union bound is summable on dyadic $T$. The running maximum
is monotone and consecutive dyadic logarithms have ratio tending
to one. Taking countably many $c$ approaching the common constant
proves \eqref{eq:continuum-sharp-maximum}.

\section{The sharp tail at one pin}
\label{sec:pin-prefactor}
Under the hypotheses of Theorem~\ref{thm:pin-entropy}, $g(a)=1$,
\begin{equation}\label{eq:pin-correct-prefactor}
 \mathbb P\{Z(0)>H\}\sim
 \frac{\sqrt{2\pi}}{128\pi^2}\sqrt{-g'(0)g'(1)}
 H^{-9/4} e^{-4H^{3/2}/3}.
\end{equation}
This is a marginal tail, without any assertion on the extremes'
prefactor for a varying pin. We prove it by first treating a
coercive interval with both physical endpoints pinned at zero.

\paragraph{A tilted homogeneous passage.}
Normalize that interval to $[0,1]$. For this paragraph let $k$
denote its rescaled potential, with $|k|\le C/[t(1-t)]$ and
$Q(z)\ge\kappa\int z'^2$ on $H^1_0$, for some $0<\kappa<1$.
Let $X=\mathcal L(0,0;0,1)$, $\overline F(h)=\mathbb P(X>h)$,
$\pi_0$ its geodesic and $S=\sup_\pi\{|\pi|_{\mathcal L}-\int k\pi^2\}$.
Write $G(s,t)=\min(s,t)-st$ for the Brownian bridge covariance, and
$f(y)$ for a real linear combination of finitely many evaluation
functionals on $y$. Put $C_f=fGf$ (acting on both variables);
when $C_f=0$ the functional vanishes on zero-endpoint paths.
For any $h>0$ and real $\alpha$, direct polygonal shear gives
\begin{equation}\label{eq:exact-linear-tilt}
 X_\alpha:=\sup_\pi\{|\pi|_{\mathcal L}
                  +\alpha h^{-1/4}f(\pi)\}
        \ \stackrel d=\ X+\alpha^2 C_f/(4\sqrt h).
\end{equation}
Indeed use the zero-endpoint polygon $p=\alpha h^{-1/4}Gf/2$,
with $-2p''=\alpha h^{-1/4}f$ as measures.
Apply the affine-slab skew identity to $\pi=z+p$ and integrate
$\int p'\,dz$ by parts. The linear term cancels, and the constant
left is $\int(p')^2=\alpha^2 C_f/(4\sqrt h)$.

For an unpenalized high path write $Y_\pi=2h^{1/4}\pi$.
Uniformly for $h\ge h_0$, $x>0$, \eqref{eq:exact-linear-tilt} implies
\begin{equation}\label{eq:all-high-linear}
 \frac{\mathbb P\{\exists\pi:\ |\pi|\ge h,\ f(Y_\pi)\ge x\}}
      {\overline F(h)}\ \le\ C_0 e^{-x^2/(2C_f)} .
\end{equation}
Test such a $\pi$ in $X_\alpha$ with $\alpha=x/C_f$.
The resulting probability is at most
$\overline F(h+x^2/(4\sqrt h C_f))$, giving the claim by the
uniform bound $\overline F(h+u)/\overline F(h)\le C_0 e^{-2\sqrt h u}$
for $u\ge0,h\ge h_0$. This follows from the GUE Tracy--Widom right-tail
equivalent and convexity of $h^{3/2}$.

\paragraph{The entire near-high family.}
Fix $A>0$. In this paragraph use the common scale $H$ for the tilts
and for $Y_\pi=2H^{1/4}\pi$. Conditionally on $X>H-A/\sqrt H$,
\begin{equation}\label{eq:high-family-cluster}
 \sup_{|\pi|\ge H-A/\sqrt H}
     \left|\int k(Y_\pi^2-Y_{\pi_0}^2)\right|
              \ \longrightarrow\ 0\qquad\hbox{in probability}.
\end{equation}
First, given $X>h$, the pair $(\sqrt h(X-h),2h^{1/4}\pi_0)$
converges jointly to independent $(E,B)$, where $E$ is exponential
of rate two and $B$ a standard Brownian bridge. For the path use
Ganguly--Hegde--Zhang \cite[Theorem~1.1]{GHZ}; testing additionally
$X>h+s/\sqrt h$ uses that same theorem at the raised threshold
and the GUE tail ratio $e^{-2s}$, giving the independence.
For any fixed $\alpha,f$, testing $\pi_0$ yields
$X_\alpha^{\mathrm{geo}}=X+\alpha H^{-1/4}f(\pi_0)\le X_\alpha$.
At any fixed $s$ the two exceedance probabilities at $H+s/\sqrt H$,
divided by $\overline F(H)$, have the \emph{same} limit
$\exp[-2s+\alpha^2 C_f/2]$. To check the needed lower bound for
$X_\alpha^{\mathrm{geo}}$, restrict to $X>H-M/\sqrt H$.
Using the just established joint limit and the tail ratio, the
resulting lower bound is
\[
 \mathbb E\min\{e^{2M},\,e^{-2s+\alpha f(B)}\}
 \ \uparrow\ e^{-2s+\alpha^2 C_f/2}.
\]
The upper bound for $X_\alpha$ is exact by \eqref{eq:exact-linear-tilt}.
Consequently, on the conditioning $X>H-A/\sqrt H$,
$\sqrt H(X_\alpha-X_\alpha^{\mathrm{geo}})\to0$ in probability.
Indeed the gap crossing any prescribed finite grid threshold is
$o(\overline F(H))$ before conditioning, and the centered candidate
$\sqrt H(X_\alpha^{\mathrm{geo}}-H)$ is tight under the conditioning.
Enlarge a compact grid range then refine its mesh.

For any $|\pi|\ge H-A/\sqrt H$, testing this path in the positive
and negative tilts gives
\[
 \tfrac{|\alpha|}{2}|f(Y_\pi-Y_{\pi_0})|
 \le \sqrt H(X-H)+A+
 \max_{\sigma=\pm1}\sqrt H(X_{\sigma\alpha}-
                                  X_{\sigma\alpha}^{\mathrm{geo}}).
\]
The first term plus $A$ is tight independently of $\alpha$.
Take $H\to\infty$ and then $|\alpha|\to\infty$ to get closeness in
probability for any fixed evaluation, uniformly over these paths.
They also have a common tight H\"older constant for each
$0<\beta<1/2$. Indeed apply \eqref{eq:all-high-linear} at
$h=H-A/\sqrt H$ to the two signs of each adjacent dyadic increment,
whose bridge variance is at most its time duration. The conditional
probability of an increment exceeding $R 2^{-j\beta}$ in absolute
value at any level is at most
$2C_0\sum_{j\ge0}2^j e^{-cR^2 2^{j(1-2\beta)}}$.
The scales $h^{1/4}$ and $H^{1/4}$ are comparable. Dyadic chaining
gives the claim. Approximation with a fixed finite time mesh now gives
uniform-in-path supremum-norm closeness to $Y_{\pi_0}$ in probability.
The common H\"older bound and zero endpoints make the terminal and
initial contributions from the singular $k$ at most
$C R^2\delta^{2\beta}$ in collars of width $\delta$. This gives
\eqref{eq:high-family-cluster}. The same truncation verifies convergence
of $\int kY_{\pi_0}^2$ to $\int kB^2$ under the homogeneous conditioning.

\paragraph{Control of low unpenalized scores for a signed potential.}
A second consequence of \eqref{eq:all-high-linear}, uniform in
$h\ge h_0$, is
\begin{equation}\label{eq:low-path-rate}
 \limsup_{M\to\infty}\ M^{-1}\log\sup_{h\ge h_0}
 \frac{\mathbb P\{\exists|\pi|\ge h:\ -\tfrac14\int kY_\pi^2\ge M\}}
      {\overline F(h)}
 \ \le -2/(1-\kappa),\qquad Y_\pi=2h^{1/4}\pi .
\end{equation}
For clarity, apply the same dyadic argument at radius $R\sqrt M$
to confine all candidates $y=Y_\pi/\sqrt M$ to a compact set with
a fixed $\beta$-H\"older bound, outside an exception of relative
probability $O(e^{-cR^2M})$. The functional $\int ky^2$ is continuous
on this set by endpoint truncation. For each candidate in the closed
subset $-\int ky^2\ge4$, the Brownian bridge energy satisfies
$\frac12\int y'^2\ge2/(1-\kappa)$, with infinite energy allowed:
use coercivity on $H^1_0$. The dual characterization is
\[
 \tfrac12\int y'^2=
 \sup_{f:\,C_f>0} f(y)^2/(2C_f),
\]
over finite linear combinations of time evaluations. Indeed optimizing
over evaluations on one partition gives half its polygonal Dirichlet
energy, and refining partitions gives the identity, also when infinite.
Fix any $d<2/(1-\kappa)$; choose signs and a finite subcover of this
compact subset by strict half-spaces $f(y)>\sqrt{2d C_f}$.
The bound \eqref{eq:all-high-linear} at scale $\sqrt M$ makes their
union cost $O_R(e^{-dM})$ uniformly in $h$. Choose $R$ large and let
$d$ increase. This proves \eqref{eq:low-path-rate}.

Consider an exceedance $|\pi|-\int k\pi^2>H$ with
$H-(j+1)/\sqrt H\le|\pi|\le H-j/\sqrt H$.
Apply \eqref{eq:low-path-rate} at $h=H-(j+1)/\sqrt H$ to
$M=j\sqrt{h/H}$. The GUE tail ratio satisfies
$\overline F(h)/\overline F(H)\le C_\delta e^{2(j+1)}$ when
$h\ge(1-\delta)H$. For sufficiently small fixed $\delta>0$,
choose $d<2/(1-\kappa)$ with $d\sqrt{1-\delta}>2$.
Thus, summing integer bins from $A$ down to unpenalized height
$(1-\delta)H$ costs $O(e^{-cA})\overline F(H)$ for large $A$.
At the last bin one may enlarge $\delta$ by $H^{-3/2}$, which
leaves a strict margin. For still lower unpenalized scores one must have
$-\int k(\pi/\sqrt H)^2\ge\delta-o(1)$. The metric upper principle
from Section~\ref{sec:crossing-rates}, with this additional closed
potential constraint, costs strictly more than $4/3$ at speed $H^{3/2}$.
Indeed the compactness and annulus argument there works with zero
endpoints and coercive $Q$ even without an intermediate pin.
If both ends are singular, use $W=\sup_t|y(t)|/[t(1-t)]^{1/4}$
and apply the endpoint H\"older bound at both ends. The Dirichlet score is strictly negative on the unit
annulus. At equality $4/3$ the reward inequality forces $Q(y)=0$
and hence $y=0$, which violates the added constraint. Goodness and
the same confinement supply a strict gap. This last exception is
$o(\overline F(H))$ irrespective of the path's unpenalized lower height.

\paragraph{Brownian determinant and the two halves.}
By \eqref{eq:high-family-cluster}, conditional on
$X>H-A/\sqrt H$, the best penalized score among paths of
unpenalized length at least $H-A/\sqrt H$ differs from
$X-\int k\pi_0^2$ by $o_{\mathbb P}(H^{-1/2})$. The latter
supplies a lower bound and \eqref{eq:high-family-cluster} the upper.
The conditional joint limit has a continuous independent overshoot.
On multiplying by the GUE tail ratio at the lowered threshold
and taking $H\to\infty$, the probability that this restricted
score exceeds $H$, relative to $\overline F(H)$, tends to
$\mathbb E\min\{e^{2A},\exp(-\tfrac12\int kB^2)\}$.
The low-score estimates let $A\to\infty$, giving
\[
 \mathbb P(S>H)\sim D(k)\overline F(H),\qquad
 D(k)=\mathbb E\exp[-\tfrac12\int_0^1 k B^2] .
\]
The signed operator $G^{1/2} k G^{1/2}$ is trace class because
$\int |k|G(t,t)\,dt<\infty$; coercivity bounds identity plus this
operator strictly above zero. Gaussian diagonalization identifies
$D(k)$ with the inverse square root of its Fredholm determinant.

For a physical half $I=[l,r]$ of length $\ell$ the potential on the
unitized time interval is $\ell^2 k(l+\ell t)$ and the homogeneous
score is $\ell^{1/3}X$. The corresponding determinant is $y(r)/\ell$,
where $y(l)=0,y'(l)=1,y''=ky$; equivalently use the reversed
fundamental solution. For a direct verification the bridge Green
kernel on $[l,r]$ has determinant
$(t_1-l)(t_2-t_1)\cdots(t_m-t_{m-1})(r-t_m)/\ell$ on sorted sites.
This follows from the independent Gaussian increment densities
conditioned on the two endpoints. Its Fredholm expansion with factors
$k(t_i)$ is the Volterra series for $y(r)/\ell$; the series with
absolute values converges by the trace bound above, allowing
truncation of a singular coefficient. In the present case the
left and reversed right fundamental solutions are $g/g'(0)$ and
$g/[-g'(1)]$. Thus the two multiplicative constants have product
\[
 D_1D_2=\sqrt{\ell_1\ell_2[-g'(0)g'(1)]},\qquad
                \ell_1=a,\quad\ell_2=1-a .
\]
The half scores are independent. Their sum's tail relative to the
sum of the independent homogeneous half scores is asymptotically
$D_1D_2$. One direct comparison restricts each marginal above a large
fixed $u_0$: there its survival is between $(D_i-\epsilon)$ and
$(D_i+\epsilon)$ times the homogeneous survival. Give the discarded
mass location $-\infty$; the resulting subprobabilities are
stochastically sandwiched by the correspondingly multiplied truncated
homogeneous distributions. Contributions with one score $\le u_0$ are
exponentially smaller because the other interval has length $<1$.
For the comparison take $u_0$ large enough that the upper
subprobabilities have mass below one. Then send $\epsilon$ to zero.
Finally the Laplace computation for the sum of the two independent
GUE variables of scales $\ell_i^{1/3}$ gives survival equivalent
$\sqrt{2\pi}H^{-9/4}e^{-4H^{3/2}/3}/
(128\pi^2\sqrt{\ell_1\ell_2})$: the exponent at split $x=\ell_1H$
has curvature $1/(\ell_1\ell_2\sqrt H)$, and the density times
survival prefactor at that split is
$[128\pi^2\ell_1\ell_2 H^{5/2}]^{-1}$.
This proves \eqref{eq:pin-correct-prefactor}.

\section{A microscopic two-pin calculation for a point potential}
\label{sec:singular-microscopic}

Take $k=-[a(1-a)]^{-1}\delta_a$, $0<a<1$, and set $\ell_1=a$,
$\ell_2=1-a$. The tent function of height one at $a$ generates the
Dirichlet null space. Pinning at $a$ makes the potential deterministic.
The parabolas in the two independent homogeneous slit passages cancel
the potential, and so, in a common realization as a process,
\[
 S(v)=\ell_1^{1/3}\mathcal A_2^{(1)}(v/\ell_1^{2/3})
       +\ell_2^{1/3}\mathcal A_2^{(2)}(v/\ell_2^{2/3}),
\]
where the stationary Airy$_2$ processes are independent; spatial
reflection on the second side preserves its law. Let $E$ be exponential
of rate two and $B$ be an independent standard two-sided Brownian motion.
Then, on each compact set of times, conditionally on $S(0)>H$,
\begin{equation}\label{eq:tent-microscopic}
 \sqrt H\,\big(S(t/H)-H\big)\ \Longrightarrow\
                    E+2B(t)-4|t| .
\end{equation}
In particular, writing $\Phi$ for the standard normal distribution
function, for every fixed real $t$,
\begin{equation}\label{eq:tent-microscopic-pair}
 \lim_{H\to\infty}
 \frac{\mathbb P\{S(0)>H,\ S(t/H)>H\}}{\mathbb P\{S(0)>H\}}
                      =2\Phi(-2\sqrt{|t|}).
\end{equation}
This calculation concerns a singular point potential. It does not
assume an Airy-process representation for a smooth Luce profile.

\paragraph{Conditioning a single Airy profile.}
At fixed arguments the exact-height conditional limit for
$\sqrt u\,[\mathcal A_2(z/u)-\mathcal A_2(0)]$, given
$\mathcal A_2(0)=u$, is $\sqrt2 B(z)-2|z|$ by
Liu--Zhang \cite[Theorem~1.1(b) and Proposition~1.5(d)]{LZ}.
Here one must also allow $z$ to vary with the two central heights.
A compact-process justification is supplied by
Ganguly--Hegde--Zhang \cite[Theorem~2.17 and Lemma~2.19]{GHZ}.
Use their zero-temperature profile at time one,
$\mathcal A_2(x)-x^2$. Conditionally on its height $u$ at zero,
the restrictions to the positive and negative axes, read outwards up
to $b_u=\sqrt u/2$, are compared in total variation, with error
tending to zero, to two independent variance-two Brownian bridges
on $[0,b_u]$ plus the linear interpolations to the actual random
endpoint values. The bridges are independent of those endpoints.
The tent bound in Theorem~2.17 says their two interpolation slopes
are $-2\sqrt u+O_{\mathbb P}(u^{-1/4})$. Therefore, on writing
$x=|z|/u$ and multiplying heights by $\sqrt u$, the bridge terms
converge jointly on every compact interval of $z$ to two independent
variance-two Brownian motions, while both drifts converge to
$-2|z|$ there. This follows for instance from the representation
of each centered bridge as $B(x)-xB(b_u)/b_u$ with variance-two
Brownian motion $B$. Restoring $x^2$ costs $o(1)$ uniformly.
This proves compact convergence with the exact-height conditional
kernel defined by shrinking intervals. With this canonical kernel the conclusion holds along arbitrary deterministic $u\to\infty$ and moving observation points. In integrals over the central height any regular conditional version agreeing almost everywhere gives the same result.

\paragraph{The height saddle.}
Let $X_i=\ell_i^{1/3}\mathcal A_2^{(i)}(0)$ and
$S(0)=X_1+X_2$. The GUE Tracy--Widom density and survival
equivalents \cite{TW,LZ} give, by the one-dimensional Laplace method,
\[
 \mathbb P\{S(0)>H\}\sim
 \frac{\sqrt{2\pi}}{128\pi^2\sqrt{\ell_1\ell_2}}\,
 H^{-9/4}\exp[-4H^{3/2}/3] .
\]
Indeed integrate the density at $x$ for the first summand against the
survival at $H-x$ for the second. Their exponent on $0<x<H$ is
$(4/3)[x^{3/2}/\sqrt{\ell_1}+(H-x)^{3/2}/\sqrt{\ell_2}]$.
Its unique saddle is $x=\ell_1 H$, with second derivative
$1/(\ell_1\ell_2\sqrt H)$. Outside any fixed fractional
neighborhood there is a strict exponential gap, including the regions
where one variable is bounded or negative, by the other variable's
upper tail. The product of the two algebraic prefactors at the saddle is
$[128\pi^2\ell_1\ell_2 H^{5/2}]^{-1}$, giving the display.
Consequently $\sqrt H(S(0)-H)\mid\{S(0)>H\}$ tends to $E$,
by taking the survival ratio at $H+y/\sqrt H$ for $y\ge0$.
Conditionally $X_i/(\ell_i H)\to1$ in probability, by the same
saddle bound and the overshoot tightness.

Disintegrate over $X_1,X_2$; the condition on their sum changes only
their mixing law. Given these heights the two profiles are independent
with the exact-height kernels above at $u_i=X_i/\ell_i^{1/3}$.
The first or second component of the increment in
\eqref{eq:tent-microscopic} uses the rescaled argument
$z_i=tX_i/(\ell_i H)$ and the height multiplier
$\sqrt{\ell_i H/X_i}$. Every deterministic sequence
$X_i/(\ell_i H)\to1$ gives the same compact limit for the increments.
Thus their conditional joint law tends in probability, under the
height saddle, to the fixed product law. Equivalently test bounded
continuous functions and use the subsequence criterion. This gives
independence in the limit from the overshoot, which is measurable
with respect to the two heights. Adding the increments proves
\eqref{eq:tent-microscopic}. For $u=|t|>0$ the nonconstant term
$Y=2B(t)-4u$ is normal with mean $-4u$ and variance $4u$.
The exceedance probability is
$\mathbb P(Y\ge0)+\mathbb E[e^{2Y};\,Y<0]$; exponential tilting changes
its normal mean to $4u$ with no normalization factor. Each term equals
$\Phi(-2\sqrt u)$. At $t=0$ the result is one.

\section{Microscopic heights at smooth continuum crossings}
\label{sec:smooth-microscopic}

In the setting of Theorem~\ref{thm:pin-entropy}, for each finite set
of real $t$ the conditional law, given $Z(0)>H$, satisfies
\begin{equation}\label{eq:smooth-pin-microscopic}
 \big\{\sqrt H[Z(t/H)-H]\big\}_t
      \ \Longrightarrow\ \{E+2B(t)-4|t|\}_t ,
\end{equation}
where $E$ is exponential of rate two and $B$ is an independent
standard two-sided Brownian motion. In particular the two-pin
conditional exceedance probability tends to $2\Phi(-2\sqrt{|t|})$.
The law concerns the continuum field on fixed microscopic sets.
Uniform anti-clustering over growing sets and transfer to finite
permutations require further estimates.

\paragraph{The homogeneous marked law on one half.}
Normalize a half to unit time and orient it from the physical
outer endpoint to the interior cut. Thus any potential singularity
is at time zero, where all paths are anchored, and $k$ is bounded
near the moving endpoint at time one. For deterministic
$x_{i,h}\to x_i$, $x_{0,h}=x_0=0$, let
$X_i=\mathcal L(0,0;x_{i,h}/h,1)$, $W_i=\sqrt h(X_i-h)$,
$D_i=W_i-W_0$, and let $\pi_i$ be its geodesic.
Write $Y_i=2h^{1/4}\pi_i$.
Under the measures $\overline F(h)^{-1}\,\mathbb P$, locally in
the coordinate $w=W_0$, the vector $(W_0,D,Y_0)$ converges to
\begin{equation}\label{eq:marked-bridge-tent}
 2e^{-2w}\,dw\ \otimes\
 {\rm Law}\{\,\sqrt2 B_*(x_i)-2|x_i|\,\}_i\
 \otimes\ {\rm Law}(B_{\rm br}),
\end{equation}
where $B_*$ is a two-sided Brownian motion and $B_{\rm br}$ a
standard Brownian bridge. The unmarked marginal in $(w,D)$ follows
from the equal-time upper-tail field and the exact-height compact
Airy comparison of Section~\ref{sec:singular-microscopic}; the
parabolic corrections are $O(h^{-3/2})$ in $W_i$. The marginal
$(w,Y_0)$ follows from the conditional bridge and overshoot proof in
Section~\ref{sec:pin-prefactor}. Both statements apply on $w>-M$
for every fixed $M$, giving joint tightness there. We prove independence
for any subsequential locally finite limit $\nu$.

The macroscopic bridge marks agree asymptotically on $W_0>-M$.
Attach geodesics from each $(x_{i,h}/h,1)$ to the same future
point $(0,1+h^{-3/2})$. Their scores times $\sqrt h$ are tight
by scaling for this finite set of bounded offsets. They are independent
of the entire original slab, including the conditioning. Conditional on
$W_0>-M$, the $W_i$ are tight by their unmarked marginal. Thus, except
with arbitrarily small conditional probability, all the extended
paths have length at least $h-K/\sqrt h$ for a fixed $K$.
In an interval of length $1+h^{-3/2}$ the homogeneous upper probability
at that threshold divided by $\overline F(h)$ is bounded for fixed
$K$, by scaling and the GUE tail. Apply the simultaneous near-high path
closeness proved in Section~\ref{sec:pin-prefactor} (its proof gives
supremum-norm closeness before comparison of potentials) in this
common interval, rescaled to unit time. Its failure is
$o(\overline F(h))$. Restricting to the original interval yields
$\max_i\|Y_i-Y_0\|_\infty\to0$ in conditional probability.
This argument includes \emph{all} paths to these endpoints with
raw length at least $h-A/\sqrt h$ for a fixed $A$, since it uses
the same finitely many future connectors. Their scaled profiles have
a common tight $\beta$-H\"older bound for $\beta<1/2$ by the
extended-interval dyadic increment inequality.

For any real finite combination $f$ of interior time evaluations
let $C_f=fGf$. Apply to all endpoints the same polygonal tilt
$\alpha h^{-1/4} f$, as in \eqref{eq:exact-linear-tilt}.
Its vector of centered optimal scores $W_{\alpha,i}$ has exactly
the same law as $W_i+\alpha^2 C_f/4+o(1)$, with deterministic
coordinate errors uniform over the finite set. The zero-endpoint shear
has terminal slope $O(h^{-1/4})$, giving a terminal boundary term
of size $O(h^{-3/4})$ in $\sqrt h$ units. For each individual
endpoint the ordinary geodesic saturates the tilted leading tail as
in Section~\ref{sec:pin-prefactor}: affinely shear its endpoint to
zero; the deterministic parabolic shift is $O(h^{-2})$, and the
mark's deterministic chord shift is $O(h^{-3/4})$. The finite
threshold grid argument there gives
\[
 W_{\alpha,i}=W_i+\tfrac\alpha2 f(Y_i)+o_{\mathbb P}(1)
\]
conditionally on $W_i>-K$ for any fixed $K$. It therefore holds for
all $i$ conditionally on $W_0>-M$: first restrict to $W_i>-K$, using
the bounded ratio of the conditioning probabilities; then increase $K$
using tightness under the anchor. The common-future argument replaces
every $Y_i$ by $Y_0$.

Let $U=f(Y_0)$ denote the corresponding mark coordinate in $\nu$.
For every bounded continuous $F$ on increment vectors, smooth
compactly supported $\varphi$ on the real line, and real $\alpha$,
\begin{equation}\label{eq:tilt-moment-identification}
 \int F(D)\varphi(w+\alpha U/2)\,d\nu
   =\int F(D)\varphi(w+\alpha U/2)\,d\nu_* ,
\end{equation}
where $\nu_*$ is the proposed product in \eqref{eq:marked-bridge-tent}.
Indeed the actual joint tilted law evaluates the integral with
$W_{\alpha,i}-W_{\alpha,0}$ and $W_{\alpha,0}$ using the unmarked
marginal and the common shift $\alpha^2 C_f/4$. Under $\nu_*$
integration in $w$ and the normal moment generating function give
the same answer. For the left side, restriction to $w>-M$ allows
the probabilistic replacement above. The mass with $w\le-M$ and
tilted anchor in the compact support vanishes as $M\to\infty$:
the total tilted one-point probability above any fixed threshold is
asymptotically exhausted by the ordinary geodesic on $w>-M$, by
the saturation proof and its truncated Gaussian moment in
Section~\ref{sec:pin-prefactor}. Large positive $w$ has exponentially
small mass.

Differentiate \eqref{eq:tilt-moment-identification} $m$ times at
$\alpha=0$. The $(w,U)$ marginal on each side is $2e^{-2w}dw$
times a centered Gaussian of variance $C_f$. For $|\alpha|\le1$,
the derivative integrands vanish unless $|w|\le C+|U|$, an integrable
bound with every polynomial in $U$. The $m$-th distributional
derivative of the function
\[
 2e^{-2w}\left(\mathbb E_\nu[F(D)U^m\mid w]
                -\mathbb E_{\nu_*}[F(D)U^m\mid w]\right)
\]
is therefore zero. For $m\ge1$ the function is a polynomial of degree
$<m$, but its essential bound tends to zero as $w\to+\infty$ by
the conditional Gaussian moments and boundedness of $F$. Hence it
vanishes. The case $m=0$ is the unmarked marginal. Gaussian moment
determinacy, varying $f$ and a countable determining class of tests,
implies independence of the bridge from $(w,D)$. Use rational
evaluation sites and continuity to obtain \eqref{eq:marked-bridge-tent}.

\paragraph{Adding the potential.}
Let $S_i$ be the optimal signed-potential score to the same endpoints.
On joint upper orthants imposing a finite lower threshold also at
$i=0$, its centered vector $\sqrt h(S_i-h)$ in the rare-event
measures has the limit of
\[
   \left\{w+D_i-\tfrac14\int k B_{\rm br}^2\right\}_i
\]
under \eqref{eq:marked-bridge-tent}, with $D_0=0$.
On a bounded anchor-height window the uniform high-family comparison
and the common-future proof identify the potential on all paths
above raw score $h-A/\sqrt h$. At the anchored singular end the
common H\"older bound controls the integrals of $kY_i^2$ in a
collar of width $\eta$ by a tight constant times $\eta^{2\beta}$.
For a lower comparison use the ordinary geodesics, initially on
$W_i>-A$ for the finitely many $i$. For an upper comparison discard
an exceedance at height $h+b_i/\sqrt h$ witnessed only by paths
with raw score below $h-A/\sqrt h$. Its mass is
$O_b(e^{-cA})+o(1)$ uniformly over the finite endpoint set.
Here are details about the moving endpoint in this last estimate.
The affine shear by $tx_{i,h}/h$ changes raw lengths by the squared
endpoint displacement. The potential becomes $k(t)(z(t)+tx_{i,h}/h)^2$.
On a bounded H\"older set in \eqref{eq:low-path-rate}, at the bin
scale $M$ the new normalized chord has size
$O(h^{-3/4}/\sqrt M)\,t$ (here the bin height is comparable to $h$).
This vanishes uniformly and the integrated potential perturbation is
uniformly small even at the initial singular end. Thus the finite
half-space cover proof there retains the strict rate margin, shrinking
it slightly if necessary. The same perturbation tends uniformly to
zero on bounded DDV shells at the far-low macroscopic scale; it
decreases further under outer-shell division. Equivalently use the
DDV closed-shell argument directly for paths with terminal endpoint
$x_{i,h}/h^{3/2}\to0$, using only the initial-end weight since $k$
is bounded at time one. Fixed $b_i$ shifts the moderate-bin index by
only a bounded amount. This proves the stated uniform discard bound.
In particular the anchor itself may first be restricted to $W_0>-A$
up to that error. The lower and upper comparisons on fixed truncations,
then removal of the cutoffs, prove the orthant assertion.
Boundaries have zero mass by continuity in $w$.

Independence in \eqref{eq:marked-bridge-tent} lets integration in $w$
absorb the common penalty: the limit is exactly $D(k)$ times the
\emph{homogeneous} upper-orthant limit, where
$D(k)=\mathbb E\exp(-\frac12\int k B_{\rm br}^2)$ is finite.
Including arbitrary subsets of the other coordinates identifies the
conditional finite-dimensional law given a high penalized anchor.
Its overshoot tends to a rate-two exponential independently of the
local increments, which tend to $\{\sqrt2 B_*(x_i)-2|x_i|\}_i$.
All these conclusions hold for deterministic sequences $x_{i,h}\to x_i$.

\paragraph{Combining the two heights.}
The two physical halves, of lengths $\ell_1=a,\ell_2=1-a$, are
independent. Their scores have factors $\ell_i^{1/3}$ times the
unit-time scores, with coefficient $\ell_i^2k(l_i+\ell_i t)$
and time reversal on the terminal half. The high-sum saddle at
physical anchor heights $y_i/(\ell_i H)\to1$ persists for the
penalized scores. In detail their sum has the tail proved in
\eqref{eq:pin-correct-prefactor}. The contribution where one
height is bounded has a strictly larger exponential cost. On the
rest, apply the stochastic sandwich by multiples of homogeneous
tails also to increasing events such as
$\{S_1>(\ell_1+\epsilon)H,\ S_1+S_2>H\}$,
which have strict homogeneous saddle gap. A low first height at a
high sum forces a high second height. Thus there is a deterministic
$\epsilon_H\downarrow0$ sufficiently slowly so that conditional
saddle concentration holds on
$|y_i/(\ell_i H)-1|\le\epsilon_H$, also for sum thresholds
$H+b/\sqrt H$ for each fixed $b$.

No density estimate for the penalized heights is required.
Use bins of physical width $\delta/\sqrt H$ for fixed $\delta>0$.
If a lower bin endpoint $y_i$ is in the saddle range, the unit-time
threshold is $h_i=y_i/\ell_i^{1/3}$. The rescaled pin argument
$t\,y_i/(\ell_i H)$ tends to $t$, and the multiplier
$\sqrt{\ell_i H/y_i}$ tends to one. By the preceding half law
given exceedance of the lower bin endpoint, its overshoot in physical
$\sqrt H$ units converges to a rate-two exponential independently of
the increment vector. Restrict this overshoot to $[0,\delta)$.
Its limiting mass is positive and its boundary has zero mass, so
the same increment limit holds in each bin. This works with either
choice of endpoint convention and is uniform over bins in the
shrinking saddle range by the deterministic sequence criterion.
Conditionally on a pair of such bins the profiles are independent,
hence the limiting product law is uniform over the retained pairs.
Spatial reflection of a terminal profile preserves the two-sided
Brownian law.

For any overshoot test $b\ge0$ select bin pairs by whether their
lower endpoints sum to more than $H+b/\sqrt H$. The discrepancy
from testing the height sum is confined between two thresholds
separated by $2\delta/\sqrt H$, which costs relative mass
$O_b(\delta)+o(1)$ by \eqref{eq:pin-correct-prefactor}. Bins outside
a slightly enlarged saddle range have vanishing conditional mass.
Weight the uniform bin laws by their actual probabilities, then
let $\delta\downarrow0$. The sum overshoot has a rate-two exponential
limit independently of the two increment limits. These sum to
$2B(t)-4|t|$, proving \eqref{eq:smooth-pin-microscopic}.
The two-point formula follows from the same normal integral as
\eqref{eq:tent-microscopic-pair}.

\section{Independent blocks of cut heights}
\label{sec:cut-blocks}

Let $f>0$ be $C^1$ on $[0,1]$ and let the clock cloud have Poisson
intensity $n f(x)e^{-f(x)t}\,dx\,dt$.  Fix an interior label $x_0$.
Assume that there is a unique global maximizing curve, that its
Dirichlet form is degenerate, and that its clock at $x_0$ is $b_*$.
Write $J_*$ for its action and $L_n$ for the unrestricted passage.
In the following result the edge length in clock coordinates is
$n^{-1/6}$; fixed chart normalization factors are absorbed in constants.

\begin{proposition}
\label{prop:cut-independent-blocks}
Choose $K>6$, $q>2K+1$ and $Q>q$. In a fixed neighborhood of $b_*$
there are disjoint intervals of length at most
$n^{-1/6}(\log n)^Q$, separated by gaps of length
$n^{-1/6}(\log n)^q$, and independent random variables $Z_{n,i}$,
one for each retained interval, such that
\[
 L_n-\max_i Z_{n,i}
       =o_{\mathbb P}\big(n^{1/6}(\log n)^{-1/3}\big).
\]
The $Z_{n,i}$ depend only on disjoint subsets of the Poisson cloud
away from the initial and terminal label collars. The same scalar
approximation in distribution holds for fixed-size independent
samples and the deterministic regular grid.
\end{proposition}

\paragraph{Confinement input.}
We spell out what is used from the coercive-half and shooting
estimates.  For $b$ in a fixed closed interval $I$ about $b_*$,
fit the initial and terminal stationary halves through $(x_0,b)$.
In their normalized square charts $(u,v)$ put $s=(u+v)/2$. In a narrow
fixed tube about either half, the probability of a path with transverse
excursion in a dyadic annulus of radius $M n^{-1/6}$ and score at
least its stationary center minus $\nu M^2 n^{1/6}$ is at most
$C(1+M)^C e^{-cM^2}$. This holds for
$M_0\le M\le\delta n^{1/6}$. The late-half estimate measures the
excursion by $\sup |u-v|/(1-s)^{1/4}$; the early half uses
$\sup|u-v|$. The constants are uniform after narrowing $I$. Indeed
extension by zero shows both pinned forms are strictly
gradient-coercive: the full null field is positive at the cut.
The pinned spectral bound persists on $I$ by compactness of the
potential in the Dirichlet norm, including its common terminal
bound $C/(1-s)$. In the annular estimate's finite-list compactness
proof a sequence of parameters violating uniformity has a subsequence
converging in $I$. The coefficients converge on compact interiors,
the shooting estimates give the same terminal envelope bound, and the
limiting positive Dirichlet bound gives the same contradiction.
Only these fixed-interval estimates are invoked; no annular estimate
with its boundary at a shrinking collar is needed.

\begin{lemma}
\label{lem:cut-collar}
For a label collar of width $e$ at either endpoint, let $H_e(t)$
and $J_e(t)$ be its passage and action between the outer corner and
the gate clock $t$ on its inner boundary, in increasing order.
For every $D>0$, except with probability $O_D(n^{-D})$,
\[
 \sup_{t\ge0}|H_e(t)-\sqrt n\,J_e(t)|
 \le C_D\big[(ne)^{1/6}(\log n)^{2/3}+(\log n)^3\big].
\]
\end{lemma}

\begin{proof}
Truncate clocks at $T=C_D\log n$. The probability of any point beyond
$T$ is at most $ne^{-mT}$, where $m=\min f$. The discarded action is
uniformly $O_f(e^{-mT/2})$ by Cauchy--Schwarz. Divide each unit clock
band $[j,j+1]$ into $O_f(1+j)$ horizontal label intervals of width
at most $c_f/(1+j)$, inserting the collar boundary. Each portion in
the collar has label width at most $e$. In any positive subrectangle
of a tile the stationary inverse-clock shot and its normalized action
chart, as in the raw-tile estimate, give intensity $M R$ with
\[
 M\le Cne\,e^{-mj},\qquad |R(u,v)-1|\le (u-v)^2/32.
\]
The second inequality on both sides follows by making $c_f$ sufficiently
small in the mixed-log-derivative estimate. The shot realizes the
subrectangle action: a competitor at maximum displacement $d$ has
homogeneous half-action at most $1-d^2/4$ by splitting at a point
with $|u-v|=d$ and using Cauchy--Schwarz on its two rectangles.
Multiplication by $\sqrt{1+d^2/32}$ cannot increase this to more
than one. The diagonal attains one.

The raw-tile upper estimate has error
$C_D[M^{1/6}(\log n)^{2/3}+\log n]$ around $2\sqrt M$ with failure
$O_D(n^{-D})$. For the matching lower estimate use nonnegativity
when $M\le C_D'(\log n)^2$. Otherwise let
$d=B_DM^{-1/6}(\log n)^{1/3}\le1/2$, increasing $C_D'$ as needed.
Inside $|u-v|\le d$ the process dominates homogeneous intensity
$M(1-d^2/32)$. A homogeneous extremal geodesic stays in this strip
with failure $O_D(n^{-D})$ by Hammond--Sarkar, Theorem~2.6.
Its center changes by at most $C_D M^{1/6}(\log n)^{2/3}$.
The lower moderate-deviation estimate \cite[Theorem~1.2]{LMR}, loses at most another $C_D M^{1/6}(\log n)^{1/3}$
with the same failure bound. The deviation in local edge units tends
to infinity and is $o(M^{1/3})$ uniformly in this range. Separate
couplings of different tests suffice.

Grid possible endpoints in each tile with mesh $n^{-3}$ including its
boundary, then union over polynomially many subrectangles. Round
outwards for the upper bound and inwards for the lower bound. Clipping
the added or removed strips changes action by $O_f(n^{-3/2})$ by
Cauchy--Schwarz. This also bounds the action when inward rounding
empties a rectangle. A monotone path visits each tile in one portion.
For the lower bound split a near-optimal deterministic curve at its
tile crossings. The inward-rounded rectangles are coordinatewise
ordered, so their lower paths concatenate. Split an optimizing random
polygon for the upper bound. Both comparisons hold simultaneously at
all gates. Sum the edge errors using
$\sum_{j\ge0}(1+j)e^{-mj/6}<\infty$ and charge the additive logarithms
to $O_f((\log n)^2)$ tiles.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cut-independent-blocks}]
Put $e=(\log n)^{-K}$ and denote the collar lemma's error by $r_n$,
so $r_n=o(n^{1/6}(\log n)^{-1/3})$. On its event any
optimization over core paths, with arbitrary entry and exit gates,
changes by at most $2r_n$ when both cap scores are replaced by their
deterministic actions times $\sqrt n$. This is a pathwise comparison
of suprema, valid also for gates chosen from the entire cloud.

Use a deterministic mesh of width $n^{-4}$ in $I$. The probability
of two clock values within $2n^{-4}$ is $O(n^{-2})$ by the Poisson
factorial moment formula and bounded clock density, with the
corresponding estimate at the origin. Each increasing chain crossing
the label cut admits all clock heights between its last initial-side
point and its first terminal-side point; empty sides use $0$ and
$\infty$. Global uniqueness localizes every winning chain and its
admissible crossings into any fixed narrow neighborhood of the
maximizer with probability tending to one, by the compactified
shape bound. Consequently a winning mesh pin can be selected measurably
in the interior of $I$. Fill its two half polygons in their own
charts. In the late square $|u-v|\le2(1-s)$, so an ordinary tube
of width $a$ yields weighted width at most $C a^{3/4}$.
This puts all winning halves in the domain of the annular estimate.

Each winning half maximizes its own score at the selected pin. The
two-sided tile argument with the cut inserted and collar width at
most one gives, simultaneously, a lower score at least the stationary
half center minus $C n^{1/6}(\log n)^{2/3}$; each stationary half
is an admissible deterministic competitor. Apply the confinement
input with dyadic $M\ge\log n$ over both halves and all mesh pins.
Its sum is $O(n^4\,\mathrm{poly}(\log n)e^{-c(\log n)^2})$.
Thus a winning path lies within $|u-v|\le Cn^{-1/6}\log n$ in
each of its two fitted charts, with probability tending to one.

On the core $[e,1-e]$ these strips have raw clock width at most
$C n^{-1/6}e^{-1}\log n$. The late chart has
$1-u\asymp1-x$ and $|dt/dv|\le C/(1-v)$, and the early chart
has bounded inverse derivatives. The stationary raw clock $T_b(x)$
satisfies $\partial_b T_b(x)\ge c x$ on the two halves, uniformly
on a sufficiently small $I$. In the interior this follows from the
strictly positive null field at $b_*$ and continuous parameter
dependence. Its nonzero initial slope gives the corresponding
linear bound at zero. At the late boundary the terminal shooting
expansion $e^{-f(x)T_b(x)}/(1-x)\to c_b^{-2}$ holds together with
its parameter derivative by the uniform analytic contraction. The
map from terminal parameter $c_b$ to cut clock has nonzero derivative
by pinned coercivity. Hence $\partial_b T_b$ has a finite nonzero
terminal limit with its positive sign fixed in the interior.
The strips attached to pins separated by more than
$C n^{-1/6}e^{-2}\log n$ are therefore disjoint in the core.

Partition $I$ into retained intervals and gaps with the stated lengths,
allowing a truncated interval at the boundary. For each retained
interval $i$ define $Z_{n,i}$ by maximizing over its mesh pins and
over core paths through such a pin in its own two fitted strips,
with the deterministic cap costs at the free gates. Empty intervals
can be omitted. These scores are independent since their possible
core vertices belong to disjoint deterministic subsets. Choose the
phase of the periodic partition by averaging a uniform random
translation. For any selected winning mesh pin the chance to fall in
a gap under that translation is
$(\log n)^q/[(\log n)^Q+(\log n)^q]$. Thus a deterministic phase
attains at most this bound in probability under the Poisson model.
It is independent of the queried height threshold. With probability
tending to one a winning chain belongs to a retained strip and is
represented within $2r_n$. Conversely every retained core path admits
its two actual optimal cap completions and hence scores at most
$L_n+2r_n$ with its deterministic cap costs. This proves the claim.

For the scalar comparison couple fixed-count and Poisson-count samples
by uniform subsampling of the larger unordered sample. Given its
size and values, the expected deletion loss on a selected longest
chain is its length times the deleted fraction. Since $\mathbb E L_k
\le C\sqrt k$ and $\mathbb E|\operatorname{Pois}(n)-n|=O(\sqrt n)$,
the expected scalar discrepancy is $O(1)$. The regular-grid moment
comparison gives the same conclusion for the exact rows.
\end{proof}

Writing $p_{n,i}(u)=\mathbb P(Z_{n,i}>u)$, the proposition
approximates the full lower-tail probability by
$\prod_i(1-p_{n,i})$ with a threshold displacement $o(n^{1/6}
(\log n)^{-1/3})$ and an additive $o(1)$ probability error. Its
proof requires no value for a local cluster intensity. Theorem~\ref{thm:general-hook-gumbel} obtains the required change with threshold from the full crossing probabilities and transfers it to the independent cores.

\paragraph{A prefactor-free criterion at the implicit quantile.}
For the independent retained blocks of Proposition~\ref{prop:cut-independent-blocks},
put $p_i(h)=\mathbb P(Z_{n,i}>\sqrt n J_*+N_*^{1/6}h)$,
$\Lambda_n(h)=\sum_i p_i(h)$, $\kappa=4/3$ and
$b=(\gamma\log N_*/\kappa)^{2/3}$, with $\gamma=(p-1)/(6p)>0$.
For every fixed $t>0$ the native pin estimates give
\[
 b^{-3/2}\log\Lambda_n(tb)\longrightarrow \kappa(1-t^{3/2}).
\]
Indeed the all-pins action upper estimate at failure $O(N_*^{-D})$
excludes, for this expectation, pins beyond
$C_D N_*^{-1/(6p)}(\log N_*)^{1/(3p)}$ from the maximizing pin:
choose $D$ large before summing over all blocks. The remaining
$N_*^{\gamma+o(1)}$ edge-width windows each have probability at most
$\exp[-(\kappa+o(1))(tb)^{3/2}]$ by the native window upper bound.
Conversely $N_*^{\gamma+o(1)}$ distinct retained blocks have mesh
pins within $N_*^{-1/(6p)}$ of the optimum, so their center deficits
are $O(N_*^{1/6})$. Use the sharp native lower probability at one such
pin per block. Its exceptional paths outside the retained core strips
have arbitrarily small polynomial probability by the quantitative
confinement estimate; the simultaneous collar comparison has the
same confidence and $o(N_*^{1/6}/\sqrt b)$ score error. This proves
the assertion on both sides of $t=1$. Also $\max_i p_i(tb)=o(1)$,
since each retained block covers only a power of $\log N_*$ edge
windows.

Suppose, additionally, that $F_n=-\log\Lambda_n$ obeys one of the
following conditions on $[(1-\delta)b,(1+\delta)b]$ for fixed
$\delta>0$ and $C<\infty$: $F_n(h)+Ch^2/(2\sqrt b)$ is convex,
or $F_n(h)-Ch^2/(2\sqrt b)$ is concave. It suffices to impose the
condition on the linear interpolant of $F_n$ on a deterministic
mesh $o(b^{-1/2})$. A zero $b_n$ of the continuous function or its
interpolant exists and $b_n/b\to1$. Write
$f_n(t)=b^{-3/2}F_n(bt)$. In the convex case $f_n(t)+Ct^2/2$
converges to $\kappa(t^{3/2}-1)+Ct^2/2$. Secants based at
$1-\eta$ and $1+\eta$ bound its two one-sided slopes near $b_n/b$.
Let $n\to\infty$, then $\eta\downarrow0$; subtracting the quadratic
shows that every slope of $f_n$ there tends to $3\kappa/2=2$.
The concave case uses the reversed secant inequalities. Thus
$\Lambda_n(b_n+y/(2\sqrt{b_n}))\to e^{-y}$ for each real $y$.
For interpolation, monotonicity squeezes the original between adjacent
mesh values, whose logarithmic difference is $o(1)$. Independence
and $\max_i p_i\to0$ give
\[
 \mathbb P\!\left\{
 \frac{L_n-\sqrt n J_*-N_*^{1/6}b_n}{N_*^{1/6}/(2\sqrt{b_n})}
 \le y\right\}\longrightarrow \exp(-e^{-y}).
\]
The independent-block comparison and the $O_{\mathbb P}(1)$
scalar couplings apply since the physical denominator diverges.
Theorem~\ref{thm:general-hook-gumbel} derives the required ratio by a two-sided shift of a homogeneous initial recording row. This leaves open the curvature condition above for the individual core construction.

\paragraph{An exact deletion identity for the block probabilities.}
An alternative sufficient condition involves the effect of deleting a point.
Fix $n$ and keep all strip boundaries, admissible pins, and cap actions
in the preceding construction fixed, including their factors $\sqrt n$.
Vary only the common Poisson intensity multiplier $r$ of the block
cores. In this paragraph use physical lengths $u$ and write
$A_r(u)=\sum_i\mathbb P_r(Z_{n,i}>u)$. On block $i$ let $B_i(u)$
count the points whose deletion takes a score above $u$ to a score at most
$u$. Keeping the same gates and dropping one vertex preserves an
admissible polygon, so one deletion costs at most one unit. In
particular $B_i(u)=0$ outside $u<Z_{n,i}\le u+1$.
If the reference intensity measure of the core is $\mu_i$ and its
Poisson count is $M_i$, differentiating its count distribution gives
\[
 \partial_{\log r}\mathbb P_r(Z_{n,i}>u)
 =\mathbb E_r[(M_i-r\mu_i(\mathrm{core}))\mathbf 1_{\{Z_{n,i}>u\}}]
 =\mathbb E_r B_i(u).
\]
For the last equality, sum the exceedance indicator after deleting
each observed point and use the Poisson integration formula.
Let $D_r(u)$ be the conditional mean pivotal count averaged over
blocks with weights proportional to their boundary-shell probabilities
$\mathbb P_r(u<Z_{n,i}\le u+1)$. Summing before dividing yields,
when the denominators are positive,
\[
 1-\frac{A_r(u+1)}{A_r(u)}
 =\frac{\partial_{\log r}\log A_r(u)}{D_r(u)}.
\]
At levels $u_n=\sqrt n J_*+N_*^{1/6}h_n$ with $A_n(u_n)\to1$ and
$h_n\sim b$, a sufficient estimate is that the last quotient at $r=n$
be $(1+o(1))2\sqrt{h_n}/N_*^{1/6}$ uniformly for
$|u-u_n|\le C N_*^{1/6}/\sqrt{h_n}$, for each fixed $C$.
Telescoping the one-unit ratios and rounding by monotonicity then gives
$A_n(u_n+y N_*^{1/6}/(2\sqrt{h_n}))\to e^{-y}$.
For independent block indicators of probabilities $p_i$, their count
has total variation distance at most $\sum_i p_i^2$ from a Poisson
variable of mean $\sum_i p_i$: couple each indicator to a Poisson
variable of the same mean, at distance $p_i(1-e^{-p_i})\le p_i^2$,
and add them. This proves the Gumbel conclusion under the stated
estimate. The one-unit pivotal quotient remains an open refinement of the mesoscopic ratio proved in Theorem~\ref{thm:general-hook-gumbel}.

\paragraph{Homogeneous calibration.}
Let $L$ be the longest increasing chain of a homogeneous Poisson
sample of mean $t^2$ in the unit square. Conditional on $L=k$,
let $B$ be the number of points belonging to every chain of length
$k$. For fixed $C<\infty$, as $t\to\infty$,
\begin{equation}\label{eq:bessel-pivotal-edge}
 k\ge 2t-Ct^{1/3},\qquad k/(2t)\to1
 \quad\Longrightarrow\quad
 {\mathbb E}[B\mid L=k]\sim t .
\end{equation}
In the moderate upper tail, if the integer $k$ is written
$k=2t+t^{1/3}h$, where $h\to\infty$ and $h=o(t^{2/3})$, then
\begin{equation}\label{eq:bessel-hazard}
 1-\frac{{\mathbb P}(L\ge k+1)}{{\mathbb P}(L\ge k)}
       \sim 2t^{-1/3}\sqrt h .
\end{equation}
The estimates describe the homogeneous point-to-point model.

Write $j_m=J_m(2t)$ for the Bessel functions.
Johansson's discrete Bessel process on the integer particles
$\lambda_j-j$ has largest particle $L-1$
\cite[Theorem~1.3 and Lemma~3.7(ii)]{JohanssonBessel}.
Thus $F_k=\mathbb P(L<k)=\det(I-K_k)$ is the gap probability
on $\{k-1,k,\ldots\}$. Relabeling this set by $i=0,1,\ldots$ gives
\[
 K_k(i,j)=\sum_{m\ge0}j_{k+i+m}j_{k+j+m},\qquad
 a_i=j_{k+i},\quad b_i=j_{k+i-1},\quad R_k=(I-K_k)^{-1}.
\]
The kernel is a positive trace-class contraction with $F_k>0$
for $k\ge1$. Its fixed-$t$ index difference and fixed-$k$
parameter derivative telescope:
\[
 K_k-K_{k+1}=a\otimes a,\qquad
 \partial_tK_k=a\otimes b+b\otimes a .
\]
For the derivative use $\partial_t j_m=j_{m-1}-j_{m+1}$.
The Bessel series decays factorially in its order on compact
$t$-intervals, justifying differentiation in trace norm.
The rank-one determinant identity and Fredholm differentiation give
\[
 {\mathbb P}(L=k)=F_k\langle R_k a,a\rangle,\qquad
 \partial_t{\mathbb P}(L\ge k)=2F_k\langle R_k a,b\rangle .
\]
The deletion identity at $u=k-1$ now yields the exact quotient
\[
 {\mathbb E}[B\mid L=k]
       =t\,\frac{\langle R_k a,b\rangle}{\langle R_k a,a\rangle},
\]
since differentiation in log intensity is $(t/2)\partial_t$
at a fixed integer threshold.

In~\eqref{eq:bessel-pivotal-edge} the homogeneous Tracy--Widom limit
bounds $F_k$ away from zero. Hence $I\le R_k\le F_k^{-1}I$ by the
product formula for $F_k$. We show $\|a-b\|=o(\|a\|)$ directly.
With $d_m=j_m-j_{m-1}$, the Bessel recurrence and summation by
parts yield
\[
 \sum_{m\ge k}d_m^2=\sum_{m\ge k}(2-m/t)j_m^2-j_{k-1}d_k .
\]
Here $j_{k-1}^2+j_k^2=o(\sum_{m\ge k}j_m^2)$. Otherwise divide
all $j_m$ by $(j_{k-1}^2+j_k^2)^{1/2}$ along a violating subsequence
and pass to a limit of this initial unit vector. For each fixed
offset $s$, the normalized tail converges by the recurrence
$j_{m+1}+j_{m-1}=(m/t)j_m$ to a nonzero affine sequence in $s$,
since $k/t\to2$. Its squared partial sums grow without bound,
contradicting the bounded normalized tail norm. The summation
identity now gives $\|a-b\|=o(\|a\|)$. Apply it in the exact quotient
to get~\eqref{eq:bessel-pivotal-edge}.

For~\eqref{eq:bessel-hazard} set $\theta=\operatorname{arcosh}(k/(2t))$.
Then $\theta\sim t^{-1/3}\sqrt h\to0$ and $t\theta^3\to\infty$.
The homogeneous edge limit gives $F_k\to1$, hence
$T_k=\operatorname{tr}K_k\le-\log F_k\to0$. Positivity of the kernel
and the determinant product show $1-F_k\sim T_k$, while the exact
atom formula gives $\mathbb P(L=k)\sim\|a\|^2$.

The needed Bessel sums follow from the positive continued fraction.
Write $q_m=j_{m+1}/j_m$, $m\ge k$. Large-order factorial asymptotics
and backward recurrence show $0<q_m<1$, with
$q_m=[(m+1)/t-q_{m+1}]^{-1}$. Iteration with denominator
coefficient $2\cosh\theta$ and terminal upper bound one gives
$q_m\le e^{-\theta}$. Uniformly for $k\le m\le k+M/\theta$ at
fixed $M$, $(1-q_m)/\theta\to1$. Indeed iterate a lower bound
through $d=\lceil D/\theta\rceil$ steps from zero using the common
larger coefficient $2\cosh\theta'=(k+\lceil M/\theta\rceil+d+1)/t$.
The iteration gives $\sinh(d\theta')/\sinh((d+1)\theta')$.
At fixed $D,M$, $\theta'/\theta\to1$ because $t\theta^3\to\infty$,
so the upper limit of $(1-q_m)/\theta$ is at most $\coth D$.
Let $D\to\infty$ and use the global upper bound on $q_m$.
Consequently $j_{k+s}/j_k\to e^{-x}$ whenever $s\theta\to x\ge0$
at finite $x$, with the bound $e^{-s\theta}$ for every integer $s\ge0$.
Riemann sums and geometric domination give
\[
 \|a\|^2=\sum_{s\ge0}j_{k+s}^2\sim\frac{j_k^2}{2\theta},
 \qquad T_k=\sum_{s\ge0}(s+1)j_{k+s}^2
             \sim\frac{j_k^2}{4\theta^2}.
\]
Their ratio proves~\eqref{eq:bessel-hazard}.

\paragraph{Several maximizing curves.}
Suppose the finite family of global maximizers contains a degenerate
curve. With the contact orders $2p_j$ and exponents $\gamma_j$ of
Theorem~\ref{thm:native-log-constant}, retain the curves attaining
$p_*=\max_jp_j$. Its window-count upper proof, applied in the
neighborhood of curve $j$, bounds its leading logarithmic coefficient
in probability by $(3\gamma_j/4)^{2/3}$; a stable curve has tight
edge-scale score. The lower proof on one retained curve gives every
coefficient strictly below $(3\gamma_*/4)^{2/3}$. If any curves
are discarded, choose such a coefficient above all their upper
coefficients. Macroscopic localization to the finite family then
excludes all discarded curves from winning with probability tending
to one. Within each retained pin neighborhood Proposition~\ref{prop:cut-independent-blocks}
uses the same collar event and the corresponding uniform coercive-half
bounds. Its core strips are also disjoint across distinct neighborhoods,
after narrowing them. Indeed distinct global shots do not meet in the
interior and their initial slopes differ by initial-value uniqueness.
Their terminal parameters $c_j$ are distinct by uniqueness of the
terminal shooting construction: from
$e^{-f(x)T_j(x)}/(1-x)\to c_j^{-2}$ the terminal raw-clock difference
tends to $2\log(c_j/c_k)/f(1)\ne0$. The initial slope expansions and
terminal parameter expansions are uniform in the nearby fitted half
families. Together with compact interior separation these give pairwise
raw-clock distance at least $c x$, hence at least $c e$ on $[e,1-e]$.
The raw strip widths $O(n^{-1/6}e^{-1}\log n)$ are $o(e)$ for the
chosen logarithmic collars.

Choose periodic phases by averaging in all retained neighborhoods:
conditional on the selected winning pin lying there, the probability
over the phases of discarding it is the gap fraction. A deterministic
phase vector realizes at most this loss in probability. All resulting
core block scores are independent Poisson functionals and their maximum
has the same fine-scale approximation. Use only these retained blocks
in $\Lambda_n$. On each retained curve the relative-height logarithmic
upper estimate uses $N_*^{\gamma_*+o(1)}$ edge windows, and one retained
curve alone supplies the matching lower count. A finite sum therefore
preserves $b^{-3/2}\log\Lambda_n(tb)\to(4/3)(1-t^{3/2})$ with
$b=[(3\gamma_*/4)\log N_*]^{2/3}$, and preserves $\max_i p_i(tb)=o(1)$.
The implicit-quantile criterion applies to this total intensity.
The discarded curves enter only through the probability of winning,
so this conclusion needs no estimate of their rare-event contributions
to an expected block count.

\section{The finite-model law with a homogeneous initial interval}
\label{sec:flat-prefix-gumbel}
Let a fixed positive $C^1$ profile be constant up to an interior
label $x_0>0$, including its left limit at that label. Use $x_0$ as
the variational cut. Assume at least one global maximizer is degenerate.
Write $E=N_*^{1/6}$, $\mu=2\sqrt{N_*}$,
$\kappa=4/3$, and $b=(\gamma_*\log N_*/\kappa)^{2/3}$
with the largest contact exponent at that cut.
The following centering uses actual finite probabilities. Keep the
outer intervals of Proposition~\ref{prop:cut-independent-blocks} on
the branches of largest contact order, with a phase for which a
selected winning pin is retained with probability $1-o(1)$. In an
interval $I$ let $M_I$ be the \emph{unrestricted} full passage
with cut clock in $I$, in the original Poisson cloud, and let
$\Lambda_n(h)=\sum_I\mathbb P(M_I>\mu+Eh)$. Tiny outer intervals
may be closed at their endpoints. For each $n$ take the first
integer $k_n$ with $\Lambda_n((k_n-\mu)/E)\le1$, and put
$b_n=(k_n-\mu)/E$.
\begin{theorem}\label{thm:flat-prefix-gumbel}
We have $b_n/b\to1$ and for every real $y$,
\[
 \mathbb P\{L_n\le k_n+Ey/(2\sqrt{b_n})\}
       \longrightarrow \exp(-e^{-y}).
\]
This holds for the Poisson sample, the fixed-size independent sample
and the deterministic rows. In particular the flat initial plateau
of the smooth quartic example may be used up to its original cut.
\end{theorem}

\paragraph{Local native estimates.}
Fix a compact interval of positive values of $h/b$ containing one in
its interior. All statements of uniformity below are for this interval.
Take a sufficiently large fixed $D$. The raw-clock comparison with
failure $O(N_*^{-D})$ allows us to discard, in the expected sum, blocks
outside the $C_D N_*^{-1/(6p_*)}(\log N_*)^{1/(3p_*)}$ neighborhoods:
the negative deterministic action gap there exceeds the comparison's
error and the threshold excess. Enlarge the active neighborhoods by
one outer-block width at their edges so whole blocks can be retained.
This enlargement is $o(N_*^{-1/(6p_*)})$. The error remains negligible
relative to the sums below after multiplication by the polynomial
number of blocks; $D$ can be increased for any fixed compact range.
The number of active blocks, or of polynomially many in $\log N_*$
subwindows per block, is $N_*^{\gamma_*+o(1)}$. Throughout this
region write $S(z)=J_L(z)+J_R(z)$ for the optimized action through
the cut at clock $z$, using its two fitted stationary halves.
The active-center deficit $d_z=(\mu-\sqrt n S(z))/E$ is nonnegative
and $O_D(b)$. Its change over any outer block is $o(1)$, by
$S'(z)=O(|z-z_*|^{2p_*-1})$ and the polylogarithmic edge width.

For a gate interval $W$ of width at most $C\sqrt b/E$ centered at
$z$ in this region put $g=h+d_z$ and let $u=\mu+Eh$. The
scores of the two halves to a gate $t$ are $A(t),B(t)$, independent
as processes. Center them separately by their true deterministic
half-actions $m_L(t),m_R(t)$, already multiplied by $\sqrt n$.
Their sum is $\mu-Ed_z+o(E)$ throughout $W$. If
$d_j=J_j(z)/(J_L(z)+J_R(z))$, $j=L,R$, either half has the bound
\[
 \mathbb P\{\sup_{t\in W}(H_j(t)-m_j(t))\ge vEg\}
 \le \exp\{-[\kappa v^{3/2}/\sqrt{d_j}+o(1)]g^{3/2}\},
 \qquad v>0.
 \tag{F1}
\]
The constants $d_j$ stay in a compact subset of $(0,1)$.
For a one-edge-wide gate interval this is the independent-extension
proof of the native window estimate applied to a single half:
extend its fitted stationary shoot a short fixed distance past the
regular endpoint. The extra connector's derivative with respect to
the gate is the negative of the old center derivative. Their summed
centers thus differ from the fixed extended center by $O(E)$,
uniformly on that interval. The independent connector to a measurably
chosen witness reaches its own center minus $o(Eg)$ with conditional
probability at least $1/2$. The one-half sharp upper, followed by
shrinking the extension, gives (F1). Cover $W$ by $O(1+\sqrt b)$
such intervals. Positive parts outside a fixed bounded set of $v$
can be discarded at any fixed prescribed rate by increasing $v$.
All these bounds hold along deterministic sequences of fitted centers,
and hence uniformly by subsequences. The native fixed-pin lower,
at any clock in the window, gives
$P_W:=\mathbb P(M_W>u)\ge\exp[-(\kappa+o(1))g^{3/2}]$.

Fix a sufficiently small $\rho>0$. Except for probability $o(P_W)$
a winning witness at level $u$ has, at its actual gate, both half
excesses at least $(1-\rho)d_j E g$. Indeed bin their excesses
divided by $Eg$ on a fine fixed mesh, use the independence in (F1),
and note that the minimum of
$x_L^{3/2}/\sqrt{d_L}+x_R^{3/2}/\sqrt{d_R}$ on
$x_L+x_R\ge1$, $x_j\ge0$, is one, attained only at $x_j=d_j$.
A negative half excess can be replaced by zero in this upper bound.
Excluding a fixed neighborhood of the unique minimizer makes the
cost strictly larger; take the mesh fine enough to preserve the gap.
This argument bounds the probability that \emph{any} high gate
has anomalous allocation. It permits the same cost allocation for
fixed positive $h/b$ smaller or greater than one.

\paragraph{Keeping the first Plancherel row separated.}
By applying the exponential clock CDF on the flat prefix, its cloud
is homogeneous in a rectangle. As $t$ increases, $A(t)$ is the first row
of Poissonized Plancherel growth~\cite{BO} with parameter $\theta(t)$ and
$m_L(t)=2\sqrt{\theta(t)}$. Here $\theta\asymp n$ near all the selected
cuts and the transformed clock derivative is bounded above and below.
Take $W$ of width at most $\delta\sqrt b/E$, where $\delta$ is a
sufficiently small fixed constant. On a high event with the indicated
typical allocation, the first row at \emph{every} $t'\in W$ is at
least $m_L(t')+(1-2\rho)d_L E g$, outside an exception
$O(N_*^{-D})$. To verify this, split a maximizing prefix to its high
gate $t$ at label $x_0-s$, $s$ small and fixed. The polynomial-confidence
rough confinement on the fitted half puts its entry height within
$C_D\sqrt b/E$ of the straight homogeneous chord at $x_0-s$.
One can require this simultaneously for all admissible high gates:
grid clocks at mesh $N_*^{-D'}$ with $D'$ fixed large. Outside
probability $O(N_*^{2-D'})$ all consecutive clocks and the fixed
window endpoints are more than twice this mesh apart, except that
a truncated interval of length smaller than the mesh can be enlarged
to contain a grid endpoint. Monotonicity and continuity of the
stationary centers, with $O(\sqrt n N_*^{-D'})$ cost, also permit
grid comparison in each half separately. For probabilities one may
instead adjoin the two deterministic window endpoints to the grid,
and approximate the optimal half polygon by extending its last
segment to a neighboring mesh clock. The fixed-width macroscopic
exclusion is quantitative at this confidence by the native pin proof.

Within this homogeneous label collar the two-sided all-rectangle
estimate costs at most $C_Ds^{1/6}bE+O_D((\log n)^3)$ at every
entry and exit gate, by the collar comparison (or by direct inward
and outward rounding of homogeneous rectangles). For an entry at
transformed clock $v_0$ and an exit at $v$, the collar's deterministic
center is proportional to $\sqrt{ns(v-v_0)}$. At the straight chord
its $v$ derivative equals $m_L'(v)$ in transformed coordinates.
The actual $v_0$ differs by $O_D(\sqrt b/E)$, and $v-v_0\asymp s$.
The error in the center change after moving the exit to $t'$ and
subtracting $m_L(t')-m_L(t)$ is at most
$C_D(\delta+\delta^2)bE/s$ by Taylor expansion. Reuse the original
path up to the entry and a lower rectangle path to the new gate.
Take $s$ small first, then $\delta$ small, to obtain the stated
lower bound throughout $W$.

With probability $1-o(1)$ relative to $P_W$, the second row at
every $t\in W$ is at most $m_L(t)+(1-3\rho)d_L E g$ on the same high
event. Indeed Greene's identity~\cite{Greene} for the first two rows implies that
if the second row crosses a barrier, two disjoint chains each cross
that barrier: the optimal two-chain total is $\lambda_1+\lambda_2$,
and neither chain can exceed $\lambda_1$. Disjoint occurrence of the
increasing event of some crossing in $W$ has probability bounded by the
square of its probability by the Poisson BK inequality (alternatively
apply the product inequality~\cite{BK} on an increasingly fine Bernoulli grid
and pass to the Poisson limit). Use (F1) and multiply by the
independent requirement that the right half reaches its typical
allocation somewhere on $W$. The resulting cost in units of
$\kappa g^{3/2}$ is at least
$2(1-3\rho)^{3/2}d_L+(1-\rho)^{3/2}d_R>1$, choosing $\rho$
uniformly small since $\inf d_L>0$.
In particular the top gap is at least $c b E$ throughout $W$.

\paragraph{The hook comparison.}
Write $d(\lambda)=\dim(\lambda)/|\lambda|!$. On a parameter interval
$[\theta_0,\theta_1]$ the density of a complete Plancherel growth
trajectory starting at $\lambda$, ending at $\nu$, and with prescribed
added boxes and jump times is
\[
 e^{-\theta_1}\theta_0^{|\lambda|}d(\lambda)d(\nu)\prod_j d\theta_j .
\]
This follows from the initial Poissonized Plancherel law and the
branching probabilities
$d(\lambda+\square)/d(\lambda)$ at each rate-one jump.
Addition of an integer $a$ to the first row throughout the interval
preserves all jump row indices and times. It is injective, is
also valid with $-a$ when the gap is greater than $a$, and
moves the maximum over the entire independent right-hand barrier by
exactly $a$. Its density ratio is
\[
 R_a=\theta_0^a
 \frac{d(\lambda+a e_1)d(\nu+a e_1)}{d(\lambda)d(\nu)} .
\]
For particles $x_i=\lambda_i-i$ and a continuous top position
$r=x_1$ the hook formula, with any number $m$ of padded rows, gives
$\log d=\mathrm{const}+\sum_{i=2}^m\log(r-x_i)
-\log\Gamma(r+m+1)$. Its negative curvature is
$\sum_{i\ge2}(r-x_i)^{-2}$, since the trigamma term is the
sum over the vacuum particles $x_i=-i$ beyond $m$.

At each of the two deterministic endpoint diagrams, outside
probability $O(N_*^{-D})$, the number of particles above
$2T-R$, $T=\sqrt\theta\asymp\sqrt n$, is at most
$C_D(1+R^{3/2}/\sqrt T)$ simultaneously at dyadic
$R\ge bT^{1/3}$ up to $R\asymp T$. To see this first bound its
mean by the same expression with an absolute constant. The discrete Bessel~\cite{BOO}
kernel trace is $\sum_{j\ge0}(j+1)J_{\lfloor2T-R\rfloor+j+O(1)}
(2T)^2$. For $T^{1/3}\le w\le T$,
$|J_{2T-w}(2T)|\le C(Tw)^{-1/4}$, and in the turning zone of width
$T^{1/3}$ it is at most $CT^{-1/3}$ (see \cite[Theorems~1--2 and the Landau bound therein]{Krasikov}). On the positive side use the
decaying Bessel estimate from the exponential contour (geometric
decay beyond order $3T$). Summing the squared bounds gives the
claim; the turning-zone contribution is $O(1+RT^{-1/3})$.
A determinantal count is a sum of independent Bernoullis, so its
Chernoff bound with a sufficiently large $C_D$ gives failure
$O(N_*^{-D})$ since $b^{3/2}\asymp\log N_*$. Sum the dyadic
bounds, increasing the exponent initially. At a high good first
row, the top--second gap remains $\ge cbE/2$ even when the top
position is decreased by $|a|\le\eta_0 bE$, for small fixed $\eta_0$.
The first edge band thus contributes $O(1/(E^2\sqrt b))$ to the
reciprocal-square sum. The farther dyadic bands contribute at most
this bound times $C2^{-j/2}$; below depth $T$ the unit particle
spacing gives a remaining $O(1/T)$. These estimates and the top-row
separation hold on the high event up to relative error $o(1)$,
uniformly over active intervals and thresholds in the chosen range.
No condition is imposed on any of the suffix observations by the lift.

At an integer threshold $k$ denote the unrestricted interval
probability by $p_W(k)$. On the good part of the event,
$R_aR_{-a}\ge\exp[-C a^2/(E^2\sqrt b)]$. Integrating there,
Cauchy--Schwarz and both injections give
\[
 (1-o(1))p_W(k)^2\le
 e^{C a^2/(E^2\sqrt b)}p_W(k-a)p_W(k+a),
                         \qquad |a|\le\eta_0 Eb.             \tag{F2}
\]
The constants can be chosen independently of sufficiently small
$\delta$: all the propagation and good-gap estimates only improve
when $W$ is narrower. The confidence can initially be made large
relative to all lower bounds on the active region.

\paragraph{Removing multiplicities of nearby crossings.}
Inside each active outer $I$, partition into kept local intervals of
width $\delta\sqrt b/E$ alternating with gaps of width
$\delta^2\sqrt b/E$. Truncate the end intervals at the edges of
$I$. Average over uniform translations of this inner partition,
independently of all clocks. For each threshold and a measurably
chosen winning pin in $I$, the fraction discarded by averaging is
at most $\delta$. Put
\[
 P_n(k)=\sum_I\mathbb P(M_I>k),\qquad
 U_{n,\delta}(k)=\mathbb E_{\rm phase}\!
              \sum_{I}\sum_{W\subset I}^{\rm kept}p_W(k).
\]
For every fixed sufficiently small $\delta$ one has, at integer
$k=\mu+Eh$ in the chosen compact relative range,
\[
 (1-\delta-o(1))P_n(k)\le U_{n,\delta}(k)
                   \le(1+o(1))P_n(k).                         \tag{F3}
\]
The lower bound uses only the winning pin. For the upper bound use
the second Bonferroni inequality in each outer block and the angular
estimate: for each fixed gap $c\sqrt h/E$ the joint probability of
exceedances on two compact angular intervals in the same active block,
with mutual gap at least $c\sqrt h/E$, is bounded by
$\exp[-(\kappa+c')h^{3/2}]$ for some $c'>0$. The constants in $c'$
can depend on $c$ and the fixed compact relative range. One may use
the separated-slab proof of this estimate; the essential bookkeeping
is given below. There are at most $N_*^{\gamma_*+o(1)}$ such pairs:
each outer block has only a fixed power of $\log N_*$ inner
intervals. On the other hand
$P_n(k)\ge N_*^{\gamma_*+o(1)}\exp[-(\kappa+o(1))h^{3/2}]$,
since that many disjoint outer intervals have deterministic test
pins at action deficit $O(E)$ near one retained branch. These
bounds and the arbitrarily small polynomial error of inactive blocks
make the sum of pair corrections $o(P_n(k))$ for fixed $\delta$.
No configurations of the same outer block were treated as independent.

Here are details of the strict angular upper for varying centers. Subdivide each window into finitely many bins of radius
$\nu\sqrt h/E$, with representatives in the original intervals.
Continue the two half-shoots from each representative outwards a small
fixed label distance $e$ across the cut. Use independent synthetic
data for each of the four added intervals, even when their projections
overlap the original label domain. Conditional on two chosen successful
witnesses, all four added connectors reach their stationary actions
minus $o(Eh)$ with conditional probability at least $1/2$. The first
variations of the two added deterministic actions, summed at each
representative, are $-S'$. Taylor's formula and $S\le J_*$ then
require both extended score pairs to have excess at least
$(1-C_e\nu^2-o(1))Eh$ beyond their respective extended actions.
The action duration of each extended pair in the common $N_*$ units
is at most $1+Ce$. For these upper bounds one can restrict all paths
to fixed narrow extended branch tubes: macroscopic localization of
the original high paths is quantitative, and a short connector
can be chosen inside the corresponding tube in the diagonal lower
comparison. Thus only coercivity of the extended halves is required.
It persists uniformly for small $e$ by the compact shooting and
Dirichlet-gap argument.

Use the same rough estimate and normalized path modulus as in the
native-pair upper, with the respective fitted extended charts. The
constants can be taken uniform as $e$ decreases since these four
whole extended halves have positive limiting lengths and uniform
coercivity. Fix a short label slice $[x_0-2\tau,x_0-\tau]$ in the
original left domain. The two shoots on that slice differ by at least
$c_0\delta^2\sqrt h/E$: the derivative of their raw clocks with respect
to their pin value tends to one at the cut, uniformly in the nearby
fitted parameters. Any qualifying extended path on that slice is
within $C\sqrt{\tau+e}\sqrt h/E$ of its shoot, by the rough modulus
at the extended endpoint and the regularity of the chart there.
Choose $\tau$ sufficiently small for separation, then $e\ll\tau$.
This comparison is uniform even when the angular separation divided
by $\sqrt h/E$ tends to infinity.

Apply the finite-itinerary upper proof to both extended pairs on
a common fixed raw-label partition including the separated slice.
For the two candidates each slab has effective duration $l_{ij}$
in its own chart; at corresponding raw cuts these differ by $o(1)$
since both representatives tend to the same maximizing pin. The
stochastic fillers across a raw-label boundary are independent of
the sampled slab: in each chart this boundary is vertical, and
the interiors of the two ordered connector rectangles lie outside
the slab. At a fixed horizontal coordinate $u$ an actual gate has
symmetric time $u-\alpha w$ where $\alpha=\sqrt h/E$; using the
actual times makes their linear contributions telescope exactly.
Their $O(\alpha)$ variation does not affect the quadratic energy
of a fixed positive-duration cell. The same observation applies
at the cut at the start of the rectified terminal collar.
Consequently each pair requires net positive slab rewards, in units
$Eh$, totalling at least $1-C_e\nu^2-\epsilon$ after charging
its nonnegative fixed-endpoint forms and the mesh errors. Use the
larger of the two extended slab durations, including the usual short
fillers of time $\zeta$, to bound the homogeneous rates from below.
The sum of these durations is at most $1+Ce+2m\zeta+o(1)$ for
$m$ cells. As in the native-pair proof the two scalar masters use
independent Poisson restrictions on the separated slice, of action
duration at least $c_1\tau$; on all other cells the smaller of the two
marginal probabilities gives a valid upper bound. Synthetic layers
remain independent. H\"older's inequality with the two separate
rewards or the shared maximum therefore bounds the cost in units
$\kappa h^{3/2}$ below by
\[
 \frac{(1-C_e\nu^2-\epsilon)^{3/2}}
 {\sqrt{1+Ce+2m\zeta-3c_1\tau/4+o(1)}} .
\]
After fixing $\tau$, choose $e$ so $Ce\ll\tau$, then $\nu$, the
mesh tolerances and the filler lengths so the remaining losses are
smaller than the gain. The resulting lower bound on cost exceeds
one uniformly. The rough exceptional confidence can be prescribed
larger and the union over all fixed bins and itineraries does not
alter the exponential rate.

\paragraph{The implicit quantile and the fine-scale ratio.}
Apply Cauchy--Schwarz to (F2) over all inner intervals and phases.
By (F3), after increasing $C$, for fixed small $\delta$ the function
$F_n(k)=-\log P_n(k)$ obeys
\[
 F_n(k+a)+F_n(k-a)-2F_n(k)
     \le C a^2/(E^2\sqrt b)+O(\delta)+o_\delta(1)
                                                   \tag{F4}
\]
whenever all thresholds stay in the relative range and
$1\le |a|\le\eta_0 E b$.
The $C$ can be chosen independent of $\delta$. The expected intensity
calculation is directly for $P_n$:
\[
 b^{-3/2}\log P_n(\lfloor\mu+tEb\rfloor)
            \longrightarrow \kappa(1-t^{3/2}),\qquad t>0 .
\]
Its lower bound was used in (F3); the upper covers the active
neighborhoods by $N_*^{\gamma_*+o(1)}$ one-edge windows and
uses the native sharp upper. Thus $b_n/b\to1$.

Here is a discrete secant argument allowing the additive defect
in (F4). Subtract the quadratic
$C(k-k_n)^2/(2E^2\sqrt b)$ from $F_n(k)$, calling the result
$G_n(k)$. Its midpoint second difference is bounded above by
$\omega_n=O(\delta)+o_\delta(1)$. For a positive integer step $d$
and any admissible dyadic multiple $2^m d$ one obtains
\[
 \frac{G_n(k+2^m d)-G_n(k)}{2^m}-2\omega_n
 \le G_n(k+d)-G_n(k)
 \le \frac{G_n(k)-G_n(k-2^m d)}{2^m}+2\omega_n .
\]
Indeed double the rightward chord repeatedly, and use the middle
inequality once at $k$ for the leftward counterpart. For
$k=k_n+O(E/\sqrt b)$ and $d$ comparable to $E/\sqrt b$ choose
$2^md/(Eb)\in[\eta/2,\eta]$ for a small fixed $\eta$.
The macroscopic rate formula on that range gives each bounding
chord for $F_n$ as
$(d\sqrt b/E)(2+O(\eta)+o_\eta(1))$: its centered profile has
derivative $3\kappa/2=2$ at one. This statement is uniform over
the dyadic choice by monotonicity and continuity of the limiting
profile, or by passing to a convergent subsequence of its relative
lengths. Restoring the subtracted quadratic costs at most
$O(\eta d\sqrt b/E)+o(1)$. The same argument for $d=1$ yields
$F_n(k_n)-F_n(k_n-1)\le o(1)+O(\delta)$, so $F_n(k_n)\to0$ after
letting $\delta\downarrow0$. For fixed signed $y$, taking
$d=\lfloor |y|E/(2\sqrt{b_n})\rfloor$, base $k_n$ or $k_n-d$,
then sending $n\to\infty$, $\eta\downarrow0$ and $\delta\downarrow0$,
gives
\[
 P_n(\lfloor k_n+Ey/(2\sqrt{b_n})\rfloor)\longrightarrow e^{-y}.
\]

Finally compare the unrestricted $M_I$ to the independent
deterministic-cap core scores $Z_{n,I}$. At the threshold and its
fixed bounded fine shifts, a high true-window path in an active
$I$ is confined to its fitted core strip except with probability
$O(N_*^{-D})$. For this confidence take the core width
$C_D E^{-1}\log n$, union the native polynomial-confidence path
bounds over the clock mesh, and use the raw spacing estimate
(or include the two interval boundaries). The calibrated
stationary centers on the active region add to at most $\mu$.
The uniform cap error $r_n=o(E/\sqrt b)$ holds with the same
confidence. Thus, after summation, the independent mean exceedance
count at any such threshold is squeezed between $P_n$ evaluated at
threshold shifts $\pm 2r_n$ with an $o(1)$ additive error. This
squeeze uses actual completion for the reverse inequality, so it
does not require the proxy to come from a conditioned Plancherel
growth trajectory. Monotonicity and the proved ratio show that
both sides tend to $e^{-y}$. The greatest individual exceedance
probability tends to zero by the native window upper and the
polylogarithmic width of $I$. Multiplication of the independent
avoidance probabilities and the high-probability scalar block
approximation give the stated Gumbel limit. The $O_{\mathbb P}(1)$
scalar comparisons with fixed-count iid and with deterministic rows
preserve it because the physical normalization diverges.

\section{Quantitative upper tails of coercively pinned passages}
\label{sec:quantitative-pinned}

In the action charts of Section~\ref{sec:native-pin}, consider a
fixed finite list of independent point-to-point pieces with positive
limiting durations $d_i$, strictly coercive pinned index forms, and
unique stationary maximizers. A common normalization makes the
diagonal density $N$, the piece domains squares of sides $d_i$, and
$\sum_i d_i=1$. Here the $d_i$ can vary with $N$. Put $E=N^{1/6}$,
$h\asymp(\log N)^{2/3}$, and $\kappa=4/3$. Write $L$ for the
sum of the passages. In each square write $s=(u+v)/2$ and
$z=E(u-v)/2$, translating the time at the start of a new piece.
Let $W$ be the maximum of $|z|$ over the regular pieces and of
$|z|/(d_i-s)^{1/4}$ over the piece with singular terminal end,
using local time there. Fixed factors in these norms are immaterial.

\begin{proposition}\label{prop:quantitative-native-pin}
There is a finite $C$ such that
\[
 h^{-C}e^{-\kappa h^{3/2}}\le
 \mathbb P\{L\ge2\sqrt N+hE\}\le h^C e^{-\kappa h^{3/2}} .
\]
Fix $D>0$ and $1/4<\beta<1/2$. Up to an exceptional probability
$h^{-D}e^{-\kappa h^{3/2}}$, every trajectory attaining this threshold
satisfies $W\le r_0=A h^{-1/4}\sqrt{\log h}$. Its initial displacement
on a fixed regular initial interval also satisfies
$|z(s)|\le C r_0 s^\beta$. The constants can be chosen uniformly
on a compact regular family of the preceding pieces with uniformly
positive durations, unique fitted optima, and a uniform pinned
gradient gap.
\end{proposition}

\paragraph{A single homogeneous exponential moment.}
For the length $L_t$ in a homogeneous Poisson rectangle of mean
$t^2$, for an absolute $C$, all $t\ge0$ and $0<q\le q_0$,
\begin{equation}\label{eq:quantitative-clock-mgf}
 \mathbb E e^{q(L_t-2t)}
    \le C\exp\{t[4\sinh(q/2)-2q]\}.
\end{equation}
Indeed the discrete Bessel kernel \cite{JohanssonBessel} of the Poissonized Plancherel particles $x_i=\lambda_i-i$, whose
largest site is $L_t-1$, has diagonal
$\sum_{j\ge1}J_{x+j}(2t)^2$. Bounding the exponential maximum by
the sum over all particles gives
\[
 \mathbb E e^{qL_t}\le (1-e^{-q})^{-1}
        \sum_{m\in\mathbb Z} e^{qm}J_m(2t)^2
   =(1-e^{-q})^{-1} I_0(4t\sinh(q/2)).
\]
The last equality follows by the generating functions of the two
Bessel factors and taking their constant Fourier coefficient. The
integral for $I_0(v)$ is bounded by $Ce^v/\sqrt{1+v}$. When
$tq^3\ge1$ this proves \eqref{eq:quantitative-clock-mgf}. If $t\ge1$
and $q\le t^{-1/3}$ the homogeneous right deviation bound gives
$\mathbb E\exp[(L_t-2t)/t^{1/3}]\le C$. Explicitly its upper tail
is $Ce^{-c y^{3/2}}$ up to $y=c_1t^{2/3}$ in edge units; the
macroscopic right-tail bound gives $e^{-c't}$ between this range
and $L_t=C_1 t$, and the elementary chain count gives
$(et/k)^{2k}$ at $k\ge C_1t$ for sufficiently large $C_1$.
Tail integration proves the stated bound (adjust the constant over
bounded $t$). For $t<1$ use domination by a Poisson count.
This proves the remaining cases of \eqref{eq:quantitative-clock-mgf}.

\paragraph{Probing a fixed number of gates.}
Use $q=2\sqrt h/E$. Given a prescribed itinerary on a bounded
number $m$ of consecutive slabs, dominate each portion on its
necessary deterministic strip by a homogeneous master (vertically
rectified on an envelope slab). The masters can be completed
independently across slabs. On a fixed time boundary round the
transverse variable in edge units to within $\xi=c h^{-1}$, and
extend the rectangle on either end in the diagonal direction by
$\eta=h^{-3/2}$. For two neighboring gates at distance $l$ in
\emph{rectified} symmetric time set
\[
  \eta=\min(h^{-3/2},l/8),\qquad
  \xi=c\min(h^{-1/4}\sqrt\eta,E\eta).
\]
Use these smaller choices also on the adjoining exterior rectangles;
they still have at most $m$ fillers. Coincident test gates at an
endpoint are omitted. If using fixed original antichains for the
terminal rectification, extend from the transformed representative;
its position and time errors relative to the transformed actual
site are $O(\xi/E)$ at a fixed regular gate and zero at the fixed
terminal endpoint. The rectifying derivative is uniformly bounded at the regular gate. The terminal endpoint stays fixed. Because the original antichain remains decreasing, the open
coordinate rectangles from a chosen extended corner to its actual
gate are outside the transformed slab. All fillers thus use noise
independent of the original trajectory chosen to witness the event.
A common small constant $c$ ensures positive filler sides, even
when $l$ is tiny.

The exact deficit of a filler below its diagonal tangent is at most
$C E\xi^2/\eta\le C E/\sqrt h$. Its score is at least its square-root
center minus $C_m(1+E\eta^{1/3})$ except with probability at most
$1/(4m)$: large homogeneous rectangles have tight lower tails in
their own edge units, and bounded sizes use nonnegativity. This
holds uniformly at the already selected actual endpoints. Thus
all required connections succeed with conditional probability at
least $1/2$, a multiplicative cost in the upper bound. The linear
tangents involving the actual sites cancel exactly against the
subtracted filler tangents, also when a rectification changes
symmetric time. At fixed $m$ the cost in length is $O_m(E/\sqrt h)$.
The sum of the extended square-root areas $t_j$ is at most
$\sqrt N(1+O_m(h^{-3/2})+O(r^2/E^2))$ at radius $r=O(\sqrt h)$;
use tangents, and the integral envelope estimate below. Consequently
\eqref{eq:quantitative-clock-mgf} gives
\[
 \sum_j t_j[4\sinh(q/2)-2q]\le \tfrac23 h^{3/2}+O_m(1)
\]
by Taylor expansion, uniformly over the durations, even if some
shrink to zero. If the total extended centers after subtracting
fillers are bounded by $2\sqrt N-E D_0$, the itinerary therefore
has probability at most
\begin{equation}\label{eq:quantitative-pin-test}
 C_m\exp[-\kappa h^{3/2}-2\sqrt h D_0+O_m(1)] .
\end{equation}
Here $D_0$ can have either sign. For a fully homogeneous square
with no rate increase the cubic estimate is valid at every radius:
its extended square-root areas are bounded by the diagonal tangents
irrespective of the chosen transverse gates.

\paragraph{A modulus at the relative probability scale.}
The known pinned confinement first removes paths with $W>C\sqrt h$
at cost $e^{-D_1 h^{3/2}}$ for arbitrarily large fixed $D_1$.
On the dyadic shell $r\le W\le2r$, dominate the pieces by their
respective vertical envelopes with $a=r/E$. Normalize the
rectification by the side length, so its endpoints form a diagonal
square again. The tangent gains sum to $O(E r^2)$ and the transformed
ordinates are $O(r)$; these are the total integral estimates of
\eqref{eq:tenth-envelope}, also valid for any fixed bounded profile
slope as $a\to0$. Regular pieces simply use $|R-1|\le C|u-v|^2$
in their necessary strip. Test each adjacent dyadic increment in a
single rectified piece, taking only its two gates, all fixed pieces
and endpoints as above. Test lengths here are comparable to
$l=2^{-j}$. An increment larger than $A_1r l^\beta$ survives the
rounding with at least half its size: $\xi\le c h^{-1/4}\sqrt l$
and $r\ge r_0$. The middle square-root-area estimate
$\sqrt{(l')^2-d^2}\le l'-d^2/(2l')$ for half-separation $d$,
$l'=l+2\eta\le 5l/4$, pays at least
$c E A_1^2 r^2 l^{2\beta-1}$. Rectangles which cannot contain the
actual monotone segment contribute no event. Use tangents elsewhere.
The two rounded heights and $O(2^j)$ test locations give at most
$h^{C_1}2^{C_2j}$ choices, by the explicit $\xi$ above and the
bound $r=O(\sqrt h)$. Their total tail from
\eqref{eq:quantitative-pin-test} is at most
\[
 C h^{C_1}2^{C_2j} e^{-\kappa h^{3/2}}
  \exp\{-\sqrt h r^2[c A_1^2 2^{j(1-2\beta)}-C]\}.
\]
Choose $A_1$ large for the profile, then $A$ in the definition of
$r_0$ large for the desired polynomial confidence. The sum over all
$j$ and dyadic shells is at most $h^{-D-1}e^{-\kappa h^{3/2}}$.
Use $r=r_0$ also for $W\le r_0$. Dyadic chaining and continuity of
the monotone interpolations give a simultaneous rectified
$\beta$-H\"older seminorm at most $CA_1 r$ in edge units.

\paragraph{Charging the signed potential.}
On a compact interval away from the singular end the normalized
vertical derivative of the envelope rectification differs from one
by $O_\delta(a^2)$. Thus original and transformed ordinates divided
by $r$ differ by $O(a)$ at corresponding sites; their symmetric
times differ by $O(a^2)$. On the initial interval the error in
vertical position is at most $C a^2 v\le 2 C a^2s$, and the two
times are comparable also at $s\downarrow0$. This yields the
claimed original initial displacement whenever $W\le r_0$.

An excursion on the shell is visible on a fixed compact portion.
For the singular piece write $H$ for the time remaining at a point
attaining weighted radius $r$. Such a site requires $H\ge c a^{4/3}$
since half-separation is bounded by $H$ and is at least $aH^{1/4}$
up to fixed scales. Its vertical distance $v_*$ to the upper edge
is at most $2H$. The excess or deficit of the envelope integral over
the final interval of width $v_*$ is $O(a^2\sqrt{v_*})$ above width
$a^{4/3}$ and $O(a^{8/3})$ below it, by
\eqref{eq:tenth-envelope}. Normalizing the square adds $O(a^2v_*)$.
It follows that the absolute vertical error is $O(a^2\sqrt H)$.
The rectified time remaining is comparable to $H$; the transformed
half-separation is at least $c' aH^{1/4}$. The rectified modulus
bounds it by $C A_1 a H^\beta$, impossible for $H<\delta_0$ with
fixed sufficiently small $\delta_0$. Thus on a fixed compact the
normalized path has excursion bounded below, and on all other
terminal sites the original upper-shell bound gives
$|z|\le2rH^{1/4}$.

Choose a fixed final collar of duration $\delta\ll\delta_0$. On a
small fixed mesh outside it, snapshot the ordinates with
$\xi=c h^{-1}$. For each itinerary, on its necessary corridor the
density expansion is
$R=1-E^{-2}k(s)z^2+o_\delta(r^2/E^2)$, uniformly for
$r_0\le r\le C\sqrt h$. Use the upper scalar intensity on each
slab from the snapshot and the just proved compact modulus, as in
the one-pin upper bound. The total signed potential error in units
$Er^2$ tends to zero by refining this fixed mesh and then taking
$N\to\infty$. The square-root center on each extended slab subtracts
the Dirichlet energy of the linearly interpolated snapshot heights,
with relative error $o(1)$ due to $\eta\to0$ at fixed mesh and
additive error $o(Er^2)$ since $\xi/r_0\to0$. All filler
tolerances remain $O_m(E/\sqrt h)$. On the last slab use the
vertical envelope; its integrated tangent gain is at most
$CEr^2\sqrt{2\delta}$. At the initial gate of this fixed slab
the transformed ordinate changes by $o(r)$; its quadratic kinetic
cost is preserved. The terminal interpolant reaches zero linearly
from an ordinate $O(r\delta^{1/4})$, so its signed potential has
absolute value at most $C r^2\sqrt\delta$ in the index form
($|k|\le C/H$). The actual upper shell bound gives the same
allowance if its integral is used. These comparisons justify using
the full pinned index form on the fixed interpolants.

Uniform pinned coercivity bounds that form below by a positive
multiple of the squared derivative norm. The compact excursion and
modulus ensure this norm is at least $c r^2$ for the interpolants
on every sufficiently fine fixed mesh. Choose the terminal collar
and the other fixed tolerances in that order to retain a deficit
$c' E r^2$. Each of the finitely many snapshot heights requires
only polynomially many choices in $h$. Equation~\eqref{eq:quantitative-pin-test}
now excludes these shells at total cost
$h^{-D-1}e^{-\kappa h^{3/2}}$ on enlarging $A$. Inside the smallest
tube the global upper envelopes gain only $O(E r_0^2)$ in total.
Using \eqref{eq:quantitative-pin-test} on the full independent
squares with no extra gates proves the polynomial-factor upper,
because $\sqrt h r_0^2=A^2\log h$.

\paragraph{Lower tail comparison.}
On a tube of radius $A_3 h^{-1/4}\sqrt{\log h}$ take the reciprocal
vertical envelopes and complete the independent lower masters to
homogeneous squares after rectification. Their total shape loss is
at most $C E A_3^2 h^{-1/2}\log h$. In each square request excess
$d_i E h'$ above its own true center, where
$h'=h+C' A_3^2 h^{-1/2}\log h$ and $C'$ is large enough to offset
the loss. The one-point Bessel saddle estimate at its actual size
gives probability at least $h^{-C''}\exp[-\kappa d_i(h')^{3/2}]$:
the change in square-root-area fraction is $O(r_0^2/E^2)$, whose
effect on this exponent is $o(1)$. The same homogeneous upper and
lower estimates hold uniformly for $d_i$ bounded away from zero.

Apply the homogeneous dyadic increment test at this \emph{raised}
threshold to a single square, using the radius
$A_2 h^{-1/4}\sqrt{\log h}$ in its weighted norm and its own
optimal tilt. There is no envelope gain. One can sum directly over
all dyadic shells up to the deterministic $W\le C E$; the logarithm
of the number of bins at level $j$ is now only
$O(\log h+j+\log(1+r))$, absorbed by
$c\sqrt h r^2 2^{j(1-2\beta)}$. A path reaching weighted radius
$r$ either has a dyadic increment violating the bound with a small
fixed coefficient times $r l^\beta$, or its global
$\beta$-H\"older bound from the zero endpoints forces
$W<r$. Thus at the raised threshold the probability of an escaping
high chain is smaller than the one-point probability by any prescribed
inverse power of $h$ on choosing $A_2$ large. All these constants
may be chosen uniformly for $h'/h\to1$: both the base estimate and
the comparison probability use exactly the same $h'$ and actual
square size. This proves the required bound for weighted excursions
even for shells beyond $C\sqrt h$. Choose $A_3$ greater than a
suitable fixed multiple of $A_2$. At a first crossing of the original
tube boundary the preceding terminal integral estimate would still
give transformed half-separation at least $c A_3
h^{-1/4}\sqrt{\log h}\,H^{1/4}/E$. Hence confined trajectories in
the lower masters are native trajectories in the larger tube.
Multiply the independent square probabilities. Since
$(h')^{3/2}-h^{3/2}=O(\log h)$, this proves the lower estimate and
finishes Proposition~\ref{prop:quantitative-native-pin}.

\begin{corollary}[Moving interior gates and fixed positive action fractions]
\label{cor:quantitative-pin-gates}
At finitely many fixed raw labels allow the regular clock endpoints
of the preceding pieces to range over windows of widths at most
$h^M/E$, for fixed $M$. The windows tend to their reference endpoints.
Assume the deterministic admissible family is nonempty. For an admissible gate vector $v$ write $L_i(v)$ for the score and
$m_i(v)$ for $\sqrt n$ times its own fitted action. Normalize at a
representative so $m_i=2\sqrt N d_i$, $\sum_i d_i=1$. If
$c h\le g\le C_0h$, then for some fixed $C_1$
\[
 h^{-C_1}e^{-\kappa g^{3/2}}\le
 \Pr\{\exists v:\ \textstyle\sum_i[L_i(v)-m_i(v)]\ge Eg\}
 \le h^{C_1}e^{-\kappa g^{3/2}} .
\]
For every $D$ there is $A_D$ such that, except on an event of
probability at most $h^{-D}e^{-\kappa g^{3/2}}$, every such gate
has all its component excesses within
$A_D E h^{1/4}\sqrt{\log h}$ of $d_i E g$, provided one also
discards the event that the total excess exceeds
$E(g+A_D h^{1/4}\sqrt{\log h})$. The latter event has the same
negligible bound. The fractions can be evaluated at the actual
gate: their uniform variation is $O(h^M/E)$.
\end{corollary}

\begin{proof}
Split the gate windows into bins of raw radius $c/(Eh)$, so the
number of bin vectors is polynomial in $h$. Around each bin
representative continue the appropriate stationary shoots at the
moving finite ends for an additional action length
$\eta=h^{-3/2}$, using independent copies of the original Poisson
noise beyond the original fixed raw label boundary. At a single
moving gate this means one independent outward extension for the
left piece and another for the right piece. Coincident projections
of these added strips do not identify their noises. The fixed
extensions are the stationary extremizers for their extended data
for all sufficiently large $N$: compact uniqueness and the
nonconjugate shooting inverse persist under the parameter change.
Their durations and regular endpoint calibrations converge to the
original ones.

Consider one actual endpoint within its assigned bin, in the
calibrated coordinates of the continued shoot. The true horizontal
coordinate at the original cut is fixed, and the vertical coordinate
differs by $\Delta v=O((Eh)^{-1})$ from the representative. The
connector to the extended diagonal point has side lengths $\eta$
and $\eta\pm\Delta v$, positive with ratio tending uniformly to
one. Its tangent, in units of $\sqrt N$, is precisely
$2\eta\pm\Delta v$. Its square-root-area center differs from this
tangent by at most $C\sqrt N(\Delta v)^2/\eta=O(E/\sqrt h)$.
The old fitted action in the same coordinates changes at first order
by the opposite tangent term: the Euler endpoint momentum of the
diagonal with unit normalized density is one. The old positive-length
piece has bounded endpoint second derivatives in these coordinates by
regular shooting. Its remaining Taylor term is
$O(\sqrt N(\Delta v)^2)=O(E/h^2)$; the same bound holds for mixed
errors when both endpoints move. Thus, adding the actual connector
tangents to any moving fitted center reproduces the extended center
up to $O(E/\sqrt h)$ after square-root-area errors.

A native connector can reach its homogeneous center to this accuracy
with probability bounded below uniformly, even though the filler
duration now shrinks. On a tube of width $C_m E^{-1}\eta^{2/3}$
about its chord, the distance from the continued diagonal is
$O_m((Eh)^{-1})$, since $\eta^{2/3}=h^{-1}$. The density ratio is
at least $1-C_m/(Eh)^2$ there by the bounded mixed derivative in
the regular interior. The resulting center loss is
$O_m(E\eta/h^2)=o(E/\sqrt h)$. A homogeneous minorant in the tube
has its entire extreme geodesic there with probability at least
$1-1/(8m)$ by the homogeneous transversal estimate \cite[Theorem~2.6]{HS} after the
area-preserving axial stretch, on choosing $C_m$ large. Its passage
is at least its center minus $C'_m E\eta^{1/3}=C'_mE/\sqrt h$
with the same probability by one-point lower tightness: its size
$t\asymp\sqrt N\eta$ tends to infinity. The physical tube in this
argument is intersected with the connector rectangle, all of which
lies in the synthetic label strip. Select the actual event witnesses
first. Conditional on their data, a union bound gives probability
at least $1/2$ of all required native filler successes. In particular
this is a relative comparison for an existential gate event; simply
subtracting the probability of a failed synthetic connector would
not suffice.

Combining the resulting fixed, independent extended pieces and using
Proposition~\ref{prop:quantitative-native-pin} gives the upper
bound at each gate bin. Its total duration is
$1+O(\eta+h^M/E)$ in the reference units. Rescaling a duration
$T_0$ multiplies the cubic rate by $T_0^{-1/2}$, so this changes
the exponent by $O(h^{3/2}\eta+h^{3/2+M}/E)=O(1)$. The corner
shift $O(E/\sqrt h)$ also costs only $O(1)$ in that exponent.
A fixed admissible gate supplies the lower bound. These comparisons
also imply the same weighted confinement at all high gates,
with arbitrarily large polynomial relative confidence. Indeed append
the independently successful fillers to any offending witness and
apply the exceptional part of Proposition~\ref{prop:quantitative-native-pin}
to the entire extended high path at threshold $g-O(1/\sqrt h)$.
Sum the polynomially many bins, increasing the input confidence.
Changing the fitted representative within a bin moves the diagonal
by $O((Eh)^{-1})$ on regular compact sets, by
$O((Eh)^{-1}s)$ at a common fixed initial end and by
$O((Eh)^{-1}(1-s))$ at a common singular terminal end. The two
endpoint bounds follow from smooth regular shooting at the initial
end and the terminal clock and momentum estimates used in
Section~\ref{sec:native-pair}, respectively. Thus these changes
are absorbed by $O(r_0)$ and preserve the corresponding weights.
The initial $Cr_0s^\beta$ assertion applies about the common
fixed starting point. At a synthetically extended moving starting
point it yields $Cr_0(s+O(\eta))^\beta+O(h^{-1})$ with $s$ measured
from the original cut. These parenthetical offsets are unnecessary
at a physical endpoint shared by the original family.

For the allocation, the same single-piece argument on the full window
gives, uniformly for $c_1 h\le x\le C_2h$,
\[
 \Pr\{\exists v:\ L_i(v)-m_i(v)\ge Ex\}
   \le h^{C_3}\exp[-\kappa x^{3/2}/\sqrt{d_i}].
\]
The $O(\eta+h^M/E)$ variation in the corresponding extended
fraction again costs only $O(1)$ in the exponent. Distinct original
pieces are independent as processes on their gates, since their
raw-label intervals are disjoint. First exclude cases outside a
compact fractional neighborhood of all $d_i g$ at cost
$e^{-(\kappa+c_4)g^{3/2}}$. To see this, cap each positive excess
at a sufficiently large constant times $g$ (the cap exceedance
already has this cost), round the rest down in a sufficiently fine
fixed mesh in units of $g$, and use independence. Negative
components cost zero. At normalized sum at least one,
$\sum_i y_i^{3/2}/\sqrt{d_i}$ on nonnegative components has its
unique minimizer $y_i=d_i$; continuity on the compact truncated
range supplies a strict gap. Replacing a negative component by
zero only enlarges the upper event; a missing positive allocation
then stays away from the unique minimizer. Mesh values zero
require no individual probability estimate. The single-piece bound
is used only at positive fixed fractions in this argument.

Within the retained fractional range bin each excess $x_i$ in
edge units at width $h^{-1/2}$. There are polynomially many choices,
and lowering to bin endpoints changes the total exponent by $O(1)$.
Taylor's formula uniformly on this range gives
\[
 \sum_i\frac{x_i^{3/2}}{\sqrt{d_i}}
 \ge g^{3/2}+\tfrac32\sqrt g\,(\textstyle\sum_i x_i-g)
          +\frac{c_5}{\sqrt h}\sum_i(x_i-d_i g)^2 .
\]
The total in the constraint exceeds $g-O(h^{-1/2})$. Consequently
a single allocation deviation of $A_D h^{1/4}\sqrt{\log h}$ pays
any prescribed multiple of $\log h$ by enlarging $A_D$. Summing
the bins proves the asserted exceptional bound. The upper bound
already proved at the higher total threshold controls the stated
overshoot exception; the Taylor argument in fact covers the joint
event with a component deviation directly.
\end{proof}

\paragraph{An initial trim with positive-length remaining pieces.}
All constants above remain uniform when an initial cut approaches
the original finite initial endpoint and the nearby fitted remaining
piece converges regularly to its reference connector. More
explicitly, let the cut raw label tend to zero, its prescribed clock
tend to the finite original initial clock, and let the other moving
clock values tend to the regular reference pins. Require every
remaining piece to have positive limiting action, unique limiting
maximizer, and no pinned zero mode. At a finite end the smooth
positive clock density and the regular shooting inverse keep the
calibration derivatives and the finite-end action Hessians bounded
uniformly, after local translation of that endpoint. Nonconjugacy
follows from the limiting pinned gradient gap, by the implicit
function theorem in the shooting parameter. Compactness excludes
distant competing extrema along any such sequence, since otherwise
a different limiting maximizer would result. On compact portions
the pinned coefficients converge; at a singular end the uniform
bound $|k(s)|\le C/(d_i-s)$ makes the form error of a terminal
collar bounded by $C\delta\|z'\|_2^2$. The gradient gap and
weighted-envelope constants are therefore uniform, and the rough
polynomial-confidence confinement used above has the same constants.
The synthetic closures of a moving regular gate have regular
interior data in a neighborhood of that finite endpoint. When the
trimmed initial cut is itself a moving gate and outward extension
would cross the original physical boundary, continue $f$ a fixed
short distance as a positive $C^1$ function and generate the added
strip independently there (finite clock densities extend smoothly
also through time zero). This is solely a law for the independent
comparison noise and preserves the original half. If the available
physical collar has size much greater than $h^{-3/2}$, no extension
of $f$ is necessary. These statements concern the positive-length
remaining pieces; the vanishing removed prefix has its own
normalization and cannot be treated as a positive limiting fraction
in this corollary.

\section{Comparison with homogeneous growth near the initial point}
\paragraph{Replacing a shrinking initial slab of a fixed regular chart.}
Use a stationary action chart with density $NR$ near the initial corner,
$R(s,s)=1$ and bounded mixed log derivative there, hence
$|R(u,v)-1|\le C_f|u-v|^2$ near that corner. Suppose the rough
confinement comparison at the high crossings under consideration
is available as in Proposition~\ref{prop:native-pin}: outside a set
of probability $\exp(-D h^{3/2})$ all paths of interest satisfy a
bounded weighted excursion at radius $\alpha=N^{-1/6}\sqrt h$,
their total allowed deficit below tangent is $O(hN^{1/6})$, and
their rectified vertical envelope has
$\|G-\mathrm{id}\|_\infty\le C\alpha^2$.
One may prescribe $D$ first, at the cost of changing the constants.
Here $h\ge A(\log N)^{2/3}$ and $h=N^{o(1)}$. The rough conclusions
apply on any individual coercive pinned half if the other half has
the usual rough upper excess. For two specified nearby pins the same
assumptions hold in the common full chart as in the native pair theorem.
Take $\ell=h^{-1}$, or a fixed comparable length $\ell=b^{-1}$ when testing a range of thresholds $h\asymp b$, and use the fixed initial slab $0\le s\le\ell$ with
$s=(u+v)/2$.

Uniformly at every $s\le\ell$ on these paths, one has
$|u-v|\le C\alpha\sqrt\ell$. Indeed split the rectified path at the
specified site, bound the remaining center by its tangent, and use
the exact initial shape inequality
$2\sqrt{xy}\le x+y-(x-y)^2/[2(x+y)]$ on the initial rectangle.
The all-rectangles moderate comparison contributes
$O_D(hN^{1/6})$ in total. Therefore at a point with
$w=(u-v)/(2\alpha)$,
\[
  (\alpha|w|-C\alpha^2)_+^2\le C\alpha^2(s+C\alpha^2).
\]
This is uniform in shrinking times: the errors came from the
same physical full-domain grid and the global bound on $G-v$, with
no lower time separation. Since $\alpha^2=o(\ell)$ it gives the
claim throughout the prefix.

Choose fixed large gate tolerance $B$, depending on the desired
rough confidence. All the gates at $s=\ell$ with
$|u-v|\le B\alpha\sqrt\ell$ can use one homogeneous prefix field.
More precisely couple $NR$ on a fixed enlarged strip
$|u-v|\le B'\alpha\sqrt\ell$ to homogeneous densities $N(1-\rho)$,
$N$ and $N(1+\rho)$ there by a common marked Poisson process, with
$\rho=C_{f,B'}\alpha^2\ell$. Complete the two homogeneous clouds
outside the strip to the full short slab. They may be coupled on
the whole slab in the same nested order, independent of the native
noise on later time slabs. For all gates in the stated set,
the homogeneous upper and lower passages (and the unit-intensity
reference between them) differ by $o(N^{1/6}/\sqrt h)$, apart from
an event of probability $o(\exp(-D h^{3/2}))$. The native score
\emph{restricted to the enlarged strip} is sandwiched too. A global
high witness uses only this restricted score by the preceding
confinement bound. Conversely every constructed lower prefix can
be used in the native process with the same gate.

Here is a direct uniform choice of the marked path comparison.
In the homogeneous upper master the two extreme gate sites determine
extreme geodesics. Every intermediate gate admits a geodesic between
the leftmost one to the left gate and the rightmost one to the right
gate. This is the planar ordered geodesic property, or follows by
splicing any path with the two extreme geodesics at their crossings.
By Hammond--Sarkar, Theorem 2.6, after the area-preserving axial
stretch taking each endpoint rectangle to a square, these two extremal
paths lie within the enlarged strip except with probability
\[
 C\exp[-c(\sqrt h\,\ell^{-1/6})^3].
\]
Indeed the side scales are comparable to $\ell$, since
$\alpha/\sqrt\ell=o(1)$, the natural transverse scale is
$N^{-1/6}\ell^{2/3}$, and the additional strip margin is a fixed
multiple of $\alpha\sqrt\ell$. The axial stretch has bounded factors
tending to one. The bound is $o(\exp(-D h^{3/2}))$ at $\ell=h^{-1}$.
The restriction to the parameter slab causes no boundary issue:
the whole rectangle below a gate at $s=\ell$ belongs to that slab.

For each gate the strip-restricted feasible \emph{point set}
is determined by which upper-clock point coordinates are below its two
coordinates. There are at most $(P+1)^2$ such sets when $P$ is the
total upper count in $[0,2\ell]^2$. Choose a measurable optimal chain
for each set before revealing its thinning marks. The strip is convex,
so connecting its vertices to the gate by straight segments stays
in the strip. The preceding planar event ensures the selected
restricted chain attains the unrestricted upper score. Uniformly
the lengths are at most $C\sqrt N\ell$, apart from probability
$\exp(-c\sqrt N\ell)$, by domination by the single homogeneous larger
square and its one-point tail (a first-moment count also suffices).
Also $P\le N^2$ except with superpolynomially small exponential error.
Conditionally on the upper cloud each selected chain loses
a binomial number of vertices between the upper and lower intensities.
Its mean is at most $C\rho\sqrt N\ell=C N^{1/6}h\ell^2$.
At $\ell=h^{-1}$ the threshold $N^{1/6}h^{-3/4}$ is larger by a
factor of order $h^{1/4}$, yet is $o(N^{1/6}/\sqrt h)$.
Chernoff's bound and a union over those polynomially many chains
give failure $\exp(-N^{1/6-o(1)})$. The same surviving chain works
for each gate giving that point set. This proof establishes
samplewise comparison across the allowed gates and does not condition
the thinning marks on the globally selected witness.

The same construction works on the vertical cut $u=\ell$, for
which the entire homogeneous prefix along the gate coordinate $v$
is ordinary Poissonized Plancherel growth and is independent of
the noise at $u>\ell$. At a crossing of that cut, put $d=|u-v|$.
The initial two-piece inequality above applies at arbitrary $s$
and gives $d\le C\alpha^2+C\alpha\sqrt{s}$; here
$s\le\ell+d/2$. Completing the square gives
$d\le C'(\alpha^2+\alpha\sqrt\ell)$. Every earlier point has
$s\le2\ell$ and the same fixed strip bound. Use the lowest and
highest gates on the vertical line as the extreme endpoints in
the planar argument: at each horizontal coordinate the intermediate
geodesic can be chosen between the lower and upper extremal
geodesics, by the same splicing at crossings. Their endpoint
rectangles have side lengths $\ell$ and
$\ell+O(\alpha\sqrt\ell)$, so their fluctuation estimates and all
mark and chain bounds above are unchanged. The common Poisson
construction may now be completed on the whole prefix $u\le\ell$
independently of the remaining cloud. Relative to the unit-rate
reference in the proof, the original rate is $N$ in chart area,
so the Plancherel parameter at the gate is $N\ell v$.

More generally the same prefix approximation holds whenever
$\ell=h^{-3/4}/w_h$ with $w_h\to\infty$ and
$w_h=h^{O(1)}$. The largest expected number of lost points is then
$O(N^{1/6}/(\sqrt h\,w_h^2))$; use the error threshold
$N^{1/6}/(\sqrt h\,w_h)$ and the same polynomial union. The two
geodesic failure exponent is of order $h^{3/2}/\sqrt\ell$,
and $\alpha^2=o(\ell)$, as before. This allows the action fraction
$\ell$ to be closer to $h^{-3/4}$ if a subsequent argument needs
the prefix moderate-deviation speed $\ell h^{3/2}$ to be larger.

\section{Separation of the top recording row on a shrinking prefix}
Use the homogeneous replacement at the vertical action cut $u=\ell=h^{-1}$ in the chart fitted to the reference original pin. Write $E=N^{1/6}$, $H=\ell h$, $v_*=\ell$, and $\kappa=4/3$. The observation gates lie in a deterministic interval $V$ of width at most $C\delta\ell\sqrt h/E$ containing or lying this same distance from $v_*$. The initial homogeneous cloud is independent of all the later points. Its top row at the cut gate $v$ is $A(v)$, with center $m(v)=2\sqrt{N\ell v}$. The effective moderate-deviation speed of this row is $q^{3/2}=\ell h^{3/2}$, where $q=\ell^{2/3}h$ in the prefix's own edge units. In particular $q^{3/2}\gg\log h$.

The argument below uses the following allocation estimate for the original local pin window in the hybrid comparison. On its high event, outside negligible relative probability, \emph{every} successful gate has prefix excess in $[(1-\rho)HE,(1+\rho)HE]$, for an arbitrarily small fixed $\rho>0$. The independent remaining cloud, if it succeeds in combination with such a gate, satisfies a window event with probability at most
\[
 h^C\exp\{-\kappa h^{3/2}[1-(1+\rho)\ell]^{3/2}/\sqrt{1-\ell}+o(\ell h^{3/2})\}.                 \tag{S1}
\]
Here and below $h$ denotes the local excess including the deterministic center deficit; the choice $\ell$ can equivalently be made at the global reference excess provided the two are comparable. The benchmark full probability is at least $h^{-C}e^{-\kappa h^{3/2}}$. The two-gate estimate is proved below by extending the two positive-duration pieces. It suffices that its centers plus $m(v)$ do not exceed the benchmark center by $o(E\ell h)$, that its action fraction equals $1-\ell+o(\ell)$ (use the actual fractions if necessary), and that the ordinary pinned upper bound there holds up to polynomial factors, uniformly with the two gates discretized at polynomial cost in $h$. The two-sided allocation then follows by binning prefix excess at spacing $o(\ell h)$, using independence and the strictly positive quadratic increment of
\[
 x^{3/2}/\sqrt\ell+(1-x)^{3/2}/\sqrt{1-\ell}
\]
above its minimum at $x=\ell$. When $|x-\ell|\ge\rho\ell$, the cost increment is $c_\rho\ell$; use $x_+,(1-x)_+$ at the two ends. The hybrid coupling must permit the local event and the restricted gate set $V$ before applying this calculation. A coarse relative $o(h^{3/2})$ upper probability for the suffix alone is insufficient.

\paragraph{Moving the prefix gate.}
For any fixed $D$ and small $\rho>0$, first choose a small fixed $s>0$, then a small fixed $\delta>0$. Except for a prefix-only event of probability $h^{C_s}e^{-D\ell h^{3/2}}$, if $A(v)\ge m(v)+(1-\rho)EH$ for some $v\in V$, then
\[
 A(v')\ge m(v')+(1-2\rho)EH\quad\hbox{for all }v'\in V.       \tag{S2}
\]
We prove the estimate at the exponential speed of the prefix. Split a successful chain at the vertical label $u_0=(1-s)\ell$ and call the entry ordinate $w$. Apart from the indicated exception it satisfies $|w-(1-s)v|\le B\ell\sqrt h/E$ for a fixed $B=B_D$ (which can also depend on $s$). To check this, use the two polynomial-grid upper probes of the quantitative pinned estimate at the raw labels $u_0,\ell$. The exact sum of the two homogeneous centers through $(u_0,w)$ is at most
\[
 m(v)-c\sqrt N\,[w-(1-s)v]^2/\ell .
\]
Indeed, putting $J=w/v$, the relative center is $\sqrt{(1-s)J}+\sqrt{s(1-J)}$; the Hellinger square distance of these two Bernoulli probability vectors is at least a constant times $[J-(1-s)]^2$. In an annulus with $|w-(1-s)v|$ of order $2^jB\ell\sqrt h/E$ the deficit is at least $c4^jB^2EH$. Use the common exponential moment tilt $2\sqrt h/E$. The full cubic term costs $O(\ell h^{3/2})$, and the negative deficit costs $c4^j B^2\ell h^{3/2}$. For the fixed small interface rounding below the relative decrease of this deficit is $o(1)$ uniformly in $j$: after attaching diagonal duration $\eta$ each side, the two extended positive rectangles still incur, relative to their tangents, a loss at least $c\sqrt N [w-(1-s)v]^2/\ell-O(E\delta^2 H)-O(E\xi^2/\eta)$ by the exact square-root/parabola bound. This reasoning also covers sites very near an axis. There are at most $2^{Cj}h^{C_s}$ itineraries at that radius. Summing gives the claimed exception with arbitrarily large $D$.

For precision in these probes, take the added/removed label lengths $\eta=h^{-12}$ and transverse bin widths $\xi=h^{-8}$ in global edge units. Both are only auxiliary. On each admissible bin at a vertical cut the physical height error is $\le\xi/E=o(\eta)$. Upper-bound probes extend toward the two actual random endpoints using independent outside filler clouds, with conditional success probability bounded below (the witness must be chosen first). Their centered fluctuation error is $O(1+E\eta^{1/3})$, and the tangent loss is $O(E\xi^2/\eta)$. The affine vertical endpoint increments are retained and cancel on removing the filler centers. For example if $t$ is a true corner and $\bar t$ its representative, the connector from $(u,t)$ to $(u+\eta,\bar t+\eta)$ has center $\sqrt N[2\eta+\bar t-t+O((\bar t-t)^2/\eta)]$. The all-duration homogeneous exponential moment applies to the enlarged deterministic rectangles. Rounding endpoints does not change the raw noise in the disjoint original label slabs.

Uniformly over the reduced range of $w$ and over $v\in V$, the last collar score differs from $2\sqrt{Ns\ell(v-w)}$ by at most $\rho HE/4$, outside another prefix-only exception of the stated size. To see the upper bound, apply the just-described two-endpoint probes in the homogeneous collar and take the optimizing moderate tilt for excess $\rho HE/5$ and duration comparable to $s\ell$. The polynomial number of bins changes only $O(\log h)$ in the exponent. The cost is at least $c\rho^{3/2}\ell h^{3/2}/\sqrt s$; choose $s$ small after $D,\rho$. The propagation can be performed with $B$ chosen \emph{after} $s$: for each fixed $B$ and all sufficiently large $N$, $v-w=(1+o(1))s\ell$ in the relevant range.

For the matching lower bound, shorten each collar rectangle to the deterministic labels $u_0+\eta$ and $\ell-\eta$ and the rounded gate ordinates moved by the diagonal amounts $+\eta,-\eta$. The resulting central rectangles are deterministic, polynomially many in $h$, and have action length $(1+o(1))s\ell$ in global units. Each loses less than $\rho HE/5$ relative to its own center except with probability $\exp[-c_{\rho,s}(\ell h^{3/2})^2]$, by the homogeneous moderate lower tail. The local lower-tail parameter has size $\asymp \ell^{2/3}h/s^{1/3}\to\infty$ and is subpower in its mean. To attach \emph{all} actual endpoints, use the uniform two-sided raw-rectangle estimate on the two tiny collar ends of width $\eta$. Its physical error is $O_D(E\eta^{1/6}h+(\log N)^3)=o(EH)$, with failure $O_D(N^{-D})$. The sum of the three exact centers loses at most $O(E\xi^2/\eta)+o(EH)$ relative to the original center: subtract the affine tangent along the original collar slope, which is $1+O(B\sqrt h/(sE))$. The two connectors' slope mismatches and the corresponding change of slope of the central rectangle cost $O(\sqrt N\eta B^2 h/(s^2 E^2)+E\xi^2/\eta)=o(EH)$. This argument retains the large \emph{linear} dependence on the true height; simple monotone rounding on a vertical cut would lose too much. Thus both collar estimates hold simultaneously as asserted.

Reuse the initial path through its entry $w$ and the lower collar chain to $v'$. The derivative of the collar center with respect to its terminal height agrees with $m'(v)$ at $w=(1-s)v$. Its error elsewhere in the reduced range is at most $C_s B\sqrt N\sqrt h/E$. Integration over $|v-v'|\le C\delta\ell\sqrt h/E$ (including the $O_s(\delta)$ change along the integration interval) costs $C_s(B\delta+\delta^2)EH$. Choose $\delta$ after $s,B$ to obtain (S2). Multiplying its prefix-only exceptional probability by (S1), on the allocated high event, makes the error negligible relative to the full benchmark. The bad-allocation contribution is already negligible.

\paragraph{Bulk particles and interlacing.}
At an endpoint of $V$ put $T=\sqrt{N\ell v}\sim\ell\sqrt N$ and $q_v\asymp\ell^{2/3}h$. The dyadic Bessel count bounds of the fixed-prefix proof hold outside $h^C e^{-Dq_v^{3/2}}$ at the two endpoints, for any prescribed fixed $D$. Multiply this error by (S1), using independence. The homogeneous prefix window itself has
\[
 \mathbb P\{\exists v\in V:\ A(v)>m(v)+x EH\}
 \le h^C\exp[-(\kappa x^{3/2}+o(1))\ell h^{3/2}],\qquad x>0\ \hbox{fixed}.
\]
Use the same upper probes at the final gate, the exact scalar exponential moment and the saddle tilt $2\sqrt{xh}/E$. The ratio $\sqrt{N\ell v}/\sqrt N=\ell(1+o(1))$ uniformly here. The fillers' tangents cancel the linear variation of $m$ to error $o(EH)$ for the polynomial binning, or substitute the true $m'(v)$ at each representative. Greene and Poisson BK now bound the probability that the second row exceeds $m(v)+(1-3\rho)EH$ somewhere by the square of this window probability. After multiplying by (S1) the cost coefficient, in units of $\kappa h^{3/2}$, is at least
\[
 2(1-3\rho)^{3/2}\ell+
  [1-(1+\rho)\ell]^{3/2}/\sqrt{1-\ell}+o(\ell)
 =1+\ell[2(1-3\rho)^{3/2}-1-3\rho/2]+o(\ell).
\]
Choose $\rho$ fixed and sufficiently small. The margin $c\ell h^{3/2}\gg\log h$ dominates every polynomial prefactor. Replacing (S1) by a loss proportional to $\rho$ times the full suffix height would destroy this margin. Equations (S1)--(S2) thus imply a gap $\ge c E\ell h$ on \emph{all} of $V$ relatively on the high event and the endpoint bulk bounds there. As in the fixed-prefix proof, the resulting negative hook curvature at both endpoint diagrams, after lifting by any integer $|j|\le c' E\ell h$, is bounded by $C/[T^{2/3}\sqrt{q_v}]=C/(E^2\ell\sqrt h)$. All uses of independence concern a prefix-only exceptional event and a separately defined suffix-only event.

\paragraph{Independent suffix-window estimate in regular action charts.}
Here is a direct verification of the window input used in (S1) from the quantitative positive-duration pinned estimate. Use the common chart fitted to the reference original cut $b_0$, with fixed early raw label $x_c=x(\ell)$ and original label $x_0$. The dimensions of the two raw gate windows are constant multiples of $\ell\sqrt h/E$ and $\sqrt h/E$. The raw gate derivative is bounded above and below on these regular collars, including the start as $x_c\to0$. Partition both into bins of diameter at most $\xi/E$; there are polynomially many bin pairs in $h$. Let $J(w,b)$ denote the sum of native deterministic actions for $(x_c,w)$ to $(x_0,b)$ and $(x_0,b)$ to the terminal endpoint; in the next Taylor formula the ordinate letters denote raw clock values. Both pieces have positive limiting action fractions and coercive fixed-endpoint forms. Their shooting inverses, velocities, and finite-gate derivatives are uniformly regular as $x_c\downarrow0$. This follows from compactness and the regular fixed-endpoint family at the limiting cut of each half. A different global optimizer for a shrinking pair of nearby boundary values would produce a different optimizer in that limiting family, contrary to the established uniqueness and local shooting inverse.

At the representative $(\bar w,\bar b)$ continue the respective stationary shoots by raw label length $\eta$ at their finite gates. Use one backwards synthetic strip at $x_c$, and distinct independent forward/backward strips at $x_0$ for the two pieces. The resulting deterministic connector endpoints stay in the clock domain, since $x_c\asymp\ell\gg\eta$ and $w\asymp\ell$. The extended two pieces retain the same uniform coercivity and have the law of two independent native clock passages: each synthetic strip uses the original smooth intensity independently of the original data in either half. For a true pair $(w,b)$ in the bin, let $F(w,b)$ be the sum of the three deterministic connector actions to the synthetic fixed endpoints. First variation along the stationary shoots at $(\bar w,\bar b)$ gives $\nabla F=-\nabla J$ there. Throughout the bin $\|D^2F\|\le C/\eta$. One way to see the connector bound is to use the horizontal coordinate rescaled by $\eta$, vertical displacement divided by $\eta$, and the fixed positive local slope as the dimensionless shooting variable. The rescaled clock ODE is a uniformly smooth perturbation of the constant-density straight connector with nonzero endpoint derivative in the shooting parameter. The action is $\eta$ times a dimensionless function with bounded second derivative in slope; the raw ordinate Hessian gains two factors $\eta^{-1}$. For $C^1$ native rates, the original finite-endpoint shot gives the same bound by differentiating the endpoint momentum once; on the regular collar the coefficient and its first derivatives are bounded. Equivalently use the inverse-clock equations, whose first state derivatives depend only on the first profile derivative. Thus if $J^+$ is the extended fixed pair's action,
\[
 \sqrt n\,|J(w,b)+F(w,b)-J^+|\le C E\xi^2/\eta=o(E\ell h).
\]
The fixed representative's continuations remain maximizing by compactness and the uniformly nondegenerate fixed-endpoint shooting inverse. After selecting a true successful pair independently of all synthetic noises, the raw-rectangle lower estimate on these short bounded-clock strips places the three fillers simultaneously above their own centers minus $O_D(E\eta^{1/6}h+(\log N)^3)=o(E\ell h)$ except with arbitrarily high polynomial confidence. The argument upper-bounds a suffix-window event by twice the corresponding sum of deterministic extended-pair upper probabilities; synthetic noises for different bin pairs need not be coupled.

In global units $d^+=J^+/J_*\le1-\ell+o(\ell)$ (normalize at the local fitted center if desired). To check the required center upper bound before extension, in the fitted early chart use the straight segment to its allowed gate $v=\ell+O(\ell\sqrt h/E)$. It stays within $O(\ell\sqrt h/E)$ of the diagonal and $|R-1|\le C(u-v)^2$ there. Thus the native early deterministic score is at least $m(v)-O(E\ell^3h)$. Its concatenation with the two optimal suffix halves cannot exceed the optimal action through $b$. Throughout the active original small window that action differs from the reference action by $o(E\ell h)$ in score units: indeed at contact order $2p\ge4$ its first derivative is $O(|b-b_*|^{2p-1})$ and the entire active neighborhood is bounded by $N^{-1/(6p)}$ times a fixed power of $\log N$. Hence $m(v)+\sqrt n J(w,b)$ is at most the benchmark full center plus $o(E\ell h)$, uniformly. Since $m(v)/(2\sqrt N)=\ell(1+o(1))$ and the added durations are $O(\eta)=o(\ell)$, this also proves the asserted bound on $d^+$. Apply the positive-duration two-piece quantitative upper estimate with reference duration $d^+$ to each extended pair. An excess $xEh$ with $x$ bounded near one costs at least $\kappa h^{3/2}x^{3/2}/\sqrt{1-\ell}+o(\ell h^{3/2})$ in the usual upper-probability sense. The Taylor and filler errors above change the logarithm by $o(\ell h^{3/2})$ and the polynomial bins cost $O(\log h)=o(\ell h^{3/2})$. This proves (S1), and proves the same upper for thresholds in the binning used in the allocation argument.

\paragraph{Uniform prefix upper estimate and the two tails of the allocation.}
Fix $c>0$. The preceding moving-gate prefix probe gives, simultaneously in deterministic $c\le\alpha\le1/(2\ell)$,
\[
 \log\mathbb P\{\sup_{v\in V}(A(v)-m(v))\ge E\alpha\ell h\}
 \le-\kappa\ell(\alpha h)^{3/2}+O(\log h)+o(\ell h^{3/2}).        \tag{S3}
\]
For details, grid $v$ at mesh $\xi/E$ and continue the representative's straight chord at label $\ell+\eta$. The connector center has the opposite gate derivative to $m(v)$ at the representative and its second derivative is $O(\sqrt N/\eta)$. Its loss after subtracting the endpoint-dependent centers is $O(E\xi^2/\eta)$. The raw-rectangle lower error is $O(E\eta^{1/6}h+(\log N)^3)$ with arbitrarily high polynomial confidence; for the probe one only needs conditional probability $\ge1/2$ in the independent filler given a successful gate, even when the target probability is smaller than every power of $n$. Thus the old event is bounded by twice the extended rectangle probability at its new center plus $E\alpha\ell h-O(E/h+(\log N)^3)$. Its square-root-area duration in global units is $\ell+O(\ell\sqrt h/E+\eta)$. Use the all-duration tilt at $z=2\sqrt{\alpha h}/E$. Multiplying the physical filler error by this $z$ costs $O(1)$ uniformly (as $\ell=h^{-1}$), the duration error in the cubic term is $O((\ell\sqrt h/E+\eta)(\alpha h)^{3/2})=o(1)$, and the error from $Tz^5$ is $o(1)$ even at $\alpha=1/(2\ell)$. The optimized cubic and linear terms give $-\kappa\ell(\alpha h)^{3/2}$; the polynomial number of gate bins contributes $O(\log h)$. The same proof works when $\ell=b^{-1}$ and $h/b$ stays between fixed positive constants. Equivalently one can use the scalar relative Bessel moderate tail at the deterministic shifted threshold.

For the saddle exclusion use $c=1/8$. If the prefix excess at a successful gate is $\le cE\ell h$, including every negative value, discard the prefix event. The necessary positive suffix level $1-c\ell-o(\ell)$ alone costs coefficient $1+(1-3c)\ell/2+o(\ell)>1+c'\ell$. At the other extreme a prefix above $Eh/2$ has, by (S3) at $\alpha=1/(2\ell)$, cost of order $h^{3/2}/\sqrt\ell$, and the suffix may be ignored. On the intervening range bin $\alpha$ at spacing $h^{-1}$, retaining the lower endpoint for the prefix and the upper endpoint for the independent suffix. The latter's normalized threshold belongs to $[1/2-o(1),1]$, where (S1)'s proof is uniform. This binning changes the cost coefficient by at most $C\ell/h$ through the suffix term. The convex coefficient $\ell\alpha^{3/2}+(1-\ell\alpha)^{3/2}/\sqrt{1-\ell}$ has its unique minimum one at $\alpha=1$, decreases to this point and increases afterwards. Its minimum outside $(1-\rho,1+\rho)$ thus exceeds one by $c_\rho\ell$, via its expansions at the two fixed boundary points. Summation over $O(h^2)$ bins costs $O(\log h)$. Together with (S1), (S3), and the polynomial full-event lower benchmark this proves the full two-sided saddle used above.

\section{The finite-model law at a degenerate maximizing curve}
\label{sec:general-hook-gumbel}

Let $f$ be a fixed positive $C^1$ function on $[0,1]$. Use the
cut, action and contact exponents of the preceding sections.
Write $2p$ for the largest contact order among all global maximizers,
and assume $p\ge2$. Put
\[
 \begin{gathered}
 \gamma=(p-1)/(6p),\qquad N=N_*=n(J_*/2)^2,\qquad E=N^{1/6},\\
 \mu=2\sqrt N,\qquad \kappa=4/3,\qquad
 b=(\gamma\log N/\kappa)^{2/3}.
 \end{gathered}
\]
In the neighborhoods with contact order $2p$, take the retained
intervals $I$ and a deterministic choice of phases from
Proposition~\ref{prop:cut-independent-blocks} and its
several-maximizer extension. Let $M_I$ be the unrestricted original
Poisson passage with cut clock in $I$. Define the nonincreasing function
and its first integer crossing by
\[
 P(k)=\sum_I\Pr(M_I>k),\qquad
 k_n=\min\{k\in\mathbb Z:P(k)\le1\},\qquad b_n=(k_n-\mu)/E.
\]
These probabilities refer to the actual full cloud. This definition
also covers different largest-order branches with different contact
coefficients.

\begin{theorem}\label{thm:general-hook-gumbel}
We have $b_n=b+O((\log b)/\sqrt b)$ and, for each $y\in\mathbb R$,
\[
 \lim_{n\to\infty}\Pr\{L_n\le k_n+yE/(2\sqrt{b_n})\}
       =\exp\{-e^{-y}\}.
\]
The conclusion holds for the Poisson clock sample, the fixed-size iid
sample, and the Luce permutation with deterministic row rates
$f((i-1)/n)$, $1\le i\le n$. The right-endpoint convention $f(i/n)$
gives the same conclusion.
\end{theorem}

\begin{proof}
All the estimates below are uniform for $h=(k-\mu)/E$ with $h/b$
in a fixed compact neighborhood of one. The auxiliary length
$\ell=b^{-1}$, retained sets, charts, and gate apertures are held
fixed across these thresholds. Use the same diagonal intensity
$N=N_*$ in every fitted chart. Explicitly, for each half $i$ of the
shoot fitted through the center of a window $W$, write $J_i(W)$
for its action. Its unit-square chart has diagonal intensity
$n(J_i(W)/2)^2$. Multiplying both coordinates by
$d_i(W)=J_i(W)/J_*$ gives a square of side $d_i(W)$ with
diagonal intensity exactly $N$ and raw diagonal score
$2\sqrt N\,d_i(W)=\sqrt n J_i(W)$. Each side stays bounded away
from zero. The sum of the sides is $S(t_0)/J_*$ at the reference
clock $t_0$ of $W$ and differs from one by $O(b/E^2)$ in the active
region. Using the exact sides in moderate-deviation bounds changes
the logarithmic rate relative to total duration one by
$O(b^{3/2}b/E^2)=o(1)$. We use the exact common $N$ in score
centers throughout.

\paragraph{Accuracy of the block intensity.}
In the active neighborhoods let $S(t)$ denote the action through
the cut at clock $t$. Their radii may be taken to be
$C N^{-1/(6p)}(\log N)^{1/(3p)}$.
The raw comparison in Section~\ref{sec:flat-prefix-gumbel} discards
all other retained intervals with arbitrarily small polynomial
error, even after summation. It uses neither a homogeneous prefix nor
a bound on an individual discarded maximizing branch's rare tail.
There are at most $N^\gamma b^C$ active intervals, including after
subdivision into raw bins of width $(Eb)^{-1}$. At a reference pin
$t$ put $d_t=(\mu-\sqrt n S(t))/E$. We have $0\le d_t\le Cb$.
By the contact derivative bound
$|S'(t)|\le C|t-t_*|^{2p-1}$, the change of $d_t$ throughout a
polylogarithmic-edge outer interval is $o(b^{-D})$ for each fixed
$D$. Proposition~\ref{prop:quantitative-native-pin} and
Corollary~\ref{cor:quantitative-pin-gates} give the upper probability
$b^C\exp[-\kappa(h+d_t)^{3/2}]$ per bin.
For a lower bound take one test pin in each retained block wholly
inside $|t-t_*|\le cN^{-1/(6p)}b^{-1/(4p)}$, on any one retained
branch. This interval contains at least $N^\gamma b^{-C}$ such
blocks irrespective of the phase. Their deficits are $O(b^{-1/2})$,
so the fixed-pin probability is at least
$b^{-C}\exp[-\kappa h^{3/2}]$. Consequently
\begin{equation}\label{eq:general-quant-log}
 \log P(k)=\gamma\log N-\kappa h^{3/2}+O(\log b).
\end{equation}
In particular the claimed estimate on $b_n$ follows by evaluating
this bound on either side of the level-one crossing.

\paragraph{A common, short recording process.}
Inside each active $I$ take the local retained intervals $W$ of
width $\delta\sqrt b/E$, separated by gaps of width
$\delta^2\sqrt b/E$, averaging their translations as in
Section~\ref{sec:flat-prefix-gumbel}. End intervals may be truncated.
Fix one $W$ centered at $t_0$, and write $g=h+d_{t_0}\asymp b$.
In the fitted chart of its initial stationary half take the fixed
vertical cut $u=\ell$. The fitted ordinate of any pin in $W$
there differs from $\ell$ by at most $C\delta\ell\sqrt b/E$:
the common initial point and the uniform shooting derivative give
an additional factor $O(\ell)$ at that label. At a high actual
gate the relative-confidence initial modulus in
Corollary~\ref{cor:quantitative-pin-gates} gives additional error
$O(b^{-1/4}\sqrt{\log b}\,\ell^\beta/E)$, for any
$1/4<\beta<1/2$. In passing from symmetric time to the vertical cut
use $s=\ell+O(|u-v|)$: if
$|u-v|\le C r_0s^\beta/E$, either $s\le2\ell$ or
$s\le C(r_0/E)^{1/(1-\beta)}=o(\ell)$. The relative error in
$g$ from the negligible variation of $d_t$ on $W$ costs $o(1)$
in the logarithm. Thus, except on a set of probability at most
$b^{-D}e^{-\kappa g^{3/2}}$ for any prescribed $D$, a high
crossing admits its initial cutoff gate in the fixed interval
\[
 V=[\ell-C_0\delta\ell\sqrt b/E,\;
         \ell+C_0\delta\ell\sqrt b/E].
\]
Here $C_0$ is fixed and $n$ is taken sufficiently large after
$\delta$. Indeed the modulus term divided by $\ell\sqrt b/E$
is $O(b^{1/4-\beta}\sqrt{\log b})=o(1)$.

Apply the preceding marked comparison on the initial vertical slab.
It gives one homogeneous prefix $A(v)$, $v\in V$, independent of
the later native cloud; it is a first Plancherel row at parameter
$N\ell v$, so its raw square-root-area center is exactly
$2\sqrt{N\ell v}$ before any comparison with a native action. Let $B_W(v)$ be the optimum in the
later cloud starting at this gate and crossing the original cut in
$W$. Define $\widetilde M_W=\sup_{v\in V}(A(v)+B_W(v))$ and
$\widetilde p_W(k)=\Pr(\widetilde M_W>k)$. The fitted chart and
both constraints in this definition are independent of $k$.
There is an integer $a_n=o(E/\sqrt b)$, uniform over $W$, such
that the original high-window probability lies between
$\widetilde p_W(k+a_n)$ and $\widetilde p_W(k-a_n)$ up to additive
error $o(b^{-D_0}e^{-\kappa g^{3/2}})$, for arbitrary $D_0$.
For the upper comparison choose an original witnessing path before
revealing any synthetic filler. Its typical early portion is in
the rough permitted strip and its gate is in $V$ by the preceding
modulus. For the reverse comparison the lower homogeneous chain
which survives the marks yields a feasible native path at each
gate simultaneously and uses the same suffix as the hybrid.
The rough failures have probability $O(N^{-D})$ for arbitrarily
large $D$. The marked perturbation in score may be taken
$C E b^{-3/4}+O(1)$. A deterministic test pin and the polynomial
lower bound now give
$\widetilde p_W(k)\ge b^{-C}\exp[-\kappa g^{3/2}]$.
This argument compares thresholds with a displacement; it has not
assumed continuity of the survival probability.

\paragraph{The two rows and the complement.}
We record the scales needed from the preceding shrinking-prefix
separation argument. At $v\in V$ subtract the homogeneous prefix
center $m(v)=2\sqrt{N\ell v}$. Its local edge threshold is
$q=g\ell^{2/3}$, hence $q^{3/2}=\ell g^{3/2}\asymp\sqrt b$.
At all original and short gates the sum of $m(v)$ and the native
complementary action is at most $\mu-E d_{t_0}+o(E\ell g)$.
Indeed the straight early chord has native action at least
$m(v)-O(E\ell^3 b)$ by $|R(u,v)-1|\le C(u-v)^2$ in the regular
corner; concatenate it with the complementary maximizers and use
the contact estimate on $W$. The complementary action fraction is
at most $1-\ell+o(\ell)$. Its two pieces retain positive lengths
and uniform fixed-endpoint coercivity as the initial label tends
to zero. The trimmed-gate application of
Corollary~\ref{cor:quantitative-pin-gates} therefore bounds a
complementary excess $yEg$, for $y$ in a compact subset of $(0,\infty)$,
by $b^C\exp[-\kappa g^{3/2}y^{3/2}/\sqrt{1-\ell}
+o(\ell g^{3/2})]$. The bound describes a suffix-only event.
Its simultaneous use at both variable gates follows by the
independent extensions in that corollary: the microscopic bins
for both regular end clocks cost a power of $b$ even at the near-initial
cut, where $\ell\gg b^{-3/2}$. Conditional filler successes for the
selected witness cost a fixed factor.

For completeness the convex allocation at the short cut uses the
coefficient
\[
 \ell\alpha^{3/2}+
   \frac{(1-\ell\alpha)^{3/2}}{\sqrt{1-\ell}},
 \qquad
 \alpha=\frac{A(v)-m(v)}{E\ell g}.
\]
Its minimizer is $1$, with value $1$, and exclusion of
$|\alpha-1|<\rho$ costs at least $c_\rho\ell$.
The uniform homogeneous prefix bound and the complementary estimate
apply on $1/8\le\alpha\le1/(2\ell)$ by binning $\alpha$ at
mesh $b^{-1}$. For $\alpha<1/8$ the complement alone has this
strict gain, and for $\alpha>1/(2\ell)$ the prefix alone does.
Thus an atypical successful split is negligible relative to
$\widetilde p_W(k)$, since $\ell g^{3/2}\gg\log b$. On a typical
split the suffix pays at least the cost with $y=1-(1+\rho)\ell$.
The simultaneous one-row propagation estimate on $V$, with failure
$e^{-D\ell g^{3/2}}b^C$, puts the top row at least
$m(v)+(1-2\rho)E\ell g$ at every gate. Multiply this failure and
the two endpoint Bessel-count exceptions by the preceding independent
suffix probability. For a second-row breach use Greene's identity
and the Poisson disjoint-occurrence bound on the prefix window.
Adding the suffix cost to twice the one-row crossing cost gives,
in units of $\kappa g^{3/2}$, at least
\[
 2(1-3\rho)^{3/2}\ell+
       \frac{[1-(1+\rho)\ell]^{3/2}}{\sqrt{1-\ell}}+o(\ell)
       \ge 1+c\ell
\]
for fixed sufficiently small $\rho$. The full high event therefore
has gap $cE\ell b$ on all of $V$ and the required endpoint particle
counts outside a relatively negligible exceptional set.
For $T=\sqrt{N\ell v}\asymp\sqrt N\ell$ the resulting top-coordinate
curvature at the two endpoints is bounded by
$C/(T^{2/3}\sqrt q)=C/(E^2\ell\sqrt b)$, even after a small
fixed fraction of this gap is removed. These are precisely the
two-row estimates proved above; the confidence required for the short
prefix is at speed $\ell g^{3/2}$ and is used only after the
complement has paid its share.

\paragraph{Fine-scale differences.}
The two injective hook lifts of Section~\ref{sec:flat-prefix-gumbel}
translate the whole hybrid barrier event by $j$ points. This is
where the independence of the entire process $B_W(\cdot)$ from the
prefix matters. Integrating the lifts over the good set and applying
Cauchy--Schwarz gives, uniformly for $|j|\le c E\ell b$,
\[
 \widetilde p_W(k)^2\le
 (1+o(1))\exp\{Cj^2/(E^2\ell\sqrt b)\}
       \widetilde p_W(k-j)\widetilde p_W(k+j).
\]
Let $U_\delta(k)$ be the translation-averaged sum of these hybrid
probabilities over all local kept windows of the active outer
intervals, and $F(k)=-\log U_\delta(k)$. A second Cauchy--Schwarz
applies over windows and translations, without coupling their
different hybrid charts. Thus, for fixed sufficiently small $\delta$,
\begin{equation}\label{eq:general-semi}
 F(k+j)+F(k-j)-2F(k)
       \le K j^2+o_\delta(1),\qquad K=C_\delta/(E^2\ell\sqrt b).
\end{equation}
On the original full windows the angular joint bound of
Section~\ref{sec:flat-prefix-gumbel} gives negligible pair
corrections in each retained outer block. It uses the separation
on a fixed raw-label slice before the original cut, independently
of any homogeneous early construction. Its strict gap in the
exponent dominates the polylogarithmically many neighbors per
block. Conversely a chosen winning pin is retained, on translation
averaging, with probability at least $1-O(\delta)$. Combining this
with the two shifted probability comparisons, including their
summably small relative errors, gives
\begin{equation}\label{eq:general-shift}
 (1-C\delta-o(1))P(k+a_n)
       \le U_\delta(k) \le(1+o(1))P(k-a_n).
\end{equation}
Inactive outer intervals have already been discarded at a negligible
relative error. In particular \eqref{eq:general-quant-log} also
holds for $\log U_\delta(k)$, since
$\sqrt b\,a_n/E=o(1)$.

Fix any integer $k$ with $(k-\mu)/(Eb)\to1$ and any fixed
$x>0$. Set $d=\lfloor xE/(2\sqrt b)\rfloor$ and
$w=b^{-1/4}$. Double $d$ to $D=2^m d$ so $D/E\in[w/2,w]$.
This is admissible because $w\ll\ell b$ but $w\sqrt b\to\infty$.
Subtract $K(t-k)^2/2$ from $F(t)$ in \eqref{eq:general-semi}.
Repeated doubling traps the resulting increment at $d$ between the
right and left chords of length $D$, divided by $2^m$, with error
at most twice the uniform midpoint defect. Restoring $F$ costs
$O(KdD)=O_\delta(w/(\ell b))=o(1)$. The $O(\log b)$ error in
\eqref{eq:general-quant-log} costs only
$O(\log b/(w\sqrt b))=o(1)$ after division by $2^m$.
The leading chords give $(3\kappa/2)d\sqrt b/E+o(1)=x+o(1)$.
Applying the result also at $k-d$ handles negative increments.
Monotonicity and arbitrarily small fixed $x$ absorb
$o(E/\sqrt b)$ shifts, including a unit lattice step.

In particular \eqref{eq:general-shift} bounds $P(k)$ between
$U_\delta(k+a_n)/(1+o(1))$ and
$U_\delta(k-a_n)/(1-C\delta-o(1))$.
At the true first crossing $P(k_n)\le1<P(k_n-1)$ the unit and
$a_n$ controls imply $1-C\delta-o(1)\le U_\delta(k_n)\le1+o(1)$.
Apply the signed increment limit at this same $k_n$ and use
\eqref{eq:general-shift} again, then let $\delta\downarrow0$.
It follows that
\[
 P(\lfloor k_n+yE/(2\sqrt{b_n})\rfloor)\longrightarrow e^{-y}.
\]

Finally the actual and independent-core mean exceedance sums squeeze
one another at offsets $o(E/\sqrt b)$ with additive $o(1)$ error at
these levels. This is the high-confidence collar and simultaneous
core-confinement comparison of Section~\ref{sec:cut-blocks}, applied
at the following adjustable confidence. Given $D$, choose a clock
mesh of spacing $m=n^{-D'}$ with $D'>D+3$, adjoining both endpoints
of every retained outer interval, including truncated intervals.
For a fixed local-window partition its endpoints may be adjoined as
well; the estimates are uniform in its phase. Almost surely no raw
clock equals a fixed endpoint. The Poisson second factorial moment
bound and the bounded marginal clock density give probability
$O(n^2m)$ that two sampled clocks differ by at most $2m$. If
needed the chance of a clock within $2m$ of the clock origin is
$O(nm)$. Each chain permits every crossing between its last left
and first right clock, with the empty sides extended to $0$ and
$\infty$. On the spacing event any such interval meeting a retained
block contains a mesh pin in that block: use a block endpoint if
the admissible interval is clipped, and an interior mesh point if
it is contained in the block. This also handles a truncated block
shorter than $m$. Each mesh has polynomial cardinality, even with
the adjoined endpoints. The stationary half scores at its high pins
are bounded below by the uniform tile estimate. At a fixed pin
each half can be chosen maximizing; distant competing trajectories
are excluded by the compact action gap and the simultaneous
high-confidence tile bound. The remaining annular failures summed
over the mesh are $n^{O(D')}\exp[-c(\log n)^2]$. The simultaneous
collar error is $r_n=o(E/\sqrt b)$ at any prescribed polynomial
confidence. Thus the forward comparison holds simultaneously in the
active blocks, and every core witness admits both original cap
completions for the reverse inequality. Choose $D$ larger than the degree of a polynomial bounding the
number of blocks before summing their exceptional probabilities in
the mean comparison. The maximal individual exceedance
probability tends to zero by the single-window upper bound and the
polylogarithmic width of a block. The product of the independent
avoidance probabilities therefore tends to $\exp(-e^{-y})$.
The scalar block approximation excludes smaller-order and stable
branches in probability, and the fixed-size and deterministic-row
scalar comparisons have $O_{\mathbb P}(1)$ error. For the alternative
right-endpoint grid the same quantile coupling uses
$|U_{(i)}-i/n|\le |U_{(i)}-(i-1)/n|+1/n$ and the Lipschitz bound
on $\log f$. Since
$E/\sqrt{b_n}\to\infty$, these comparisons preserve the law.
\end{proof}

\begin{corollary}[Centering at the median of the actual length]
\label{cor:general-hook-median}
In any one of the sampling models of
Theorem~\ref{thm:general-hook-gumbel} let $m_n$ be a median of its
own $L_n$, and put $s_n=E/(2\sqrt b)$. Then
\[
 \begin{gathered}
 \frac{m_n-k_n}{s_n}\longrightarrow -\log(\log 2),\\
 \Pr\{L_n\le m_n+y s_n\}\longrightarrow
          \exp[-(\log 2)e^{-y}],\qquad y\in\mathbb R.
 \end{gathered}
\]
In particular the second formula uses only the model's own median,
the optimal action, and the maximal contact order.
\end{corollary}

\begin{proof}
Since $b_n/b\to1$, the theorem gives convergence with the fixed
scale $s_n$ to the strictly increasing continuous distribution
$G(y)=\exp(-e^{-y})$. Write $a=-\log(\log 2)$. For each
$\epsilon>0$, the limiting distribution values at $a-\epsilon$
and $a+\epsilon$ lie strictly on opposite sides of $1/2$.
The median inequalities therefore place every median of $L_n$
between the corresponding two physical thresholds for all large
$n$ (enlarging the thresholds by one point, if desired).
Here $s_n\to\infty$. This proves the quantile displacement, and
$G(a+y)=\exp[-(\log 2)e^{-y}]$ gives the median-centered law.
The distributional convergence used in this argument holds for
each deterministic endpoint convention by the grid coupling in the
theorem; the medians can be taken separately in those two models.
\end{proof}

\section{Explicit fine centering for the three-plateau quartic profile}
\label{sec:step-explicit}
Return to the unsmoothed profile of Section~\ref{sec:quartic-example},
with rates $1,3,1$ and the critical widths $A_*^2,1,C_*^2$
there, divided by their sum. Write $w_i$ for the normalized widths,
$r_i$ for the three rates, and $F_i(t)=1-e^{-r_i t}$. For two raw
cut heights $t,s$ set $t_0=0,t_1=t,t_2=s,t_3=\infty$ and put
\[
 J(t,s)=2\sum_{i=1}^3\sqrt{w_i[F_i(t_i)-F_i(t_{i-1})]}.
\]
Take its unique interior maximizer $(t_*,s_*)$, $d=J_*/2$,
$N=nd^2$ and $E=N^{1/6}$. At this maximizer put
\[
 a_i=\sqrt{w_i[F_i(t_i)-F_i(t_{i-1})]}/d,\qquad
 j_i=\frac{F_i'(t_i)}{2d}
                \sqrt{\frac{w_i}{F_i(t_i)-F_i(t_{i-1})}}
 \quad(i=1,2\text{ for }j_i).
\]
Here $\sum_i a_i=1$. For $J$ optimized over $s$ write $s=v(t)$.
Let $c=-[d^4 J(t,v(t))/dt^4]_{t_*}/24>0$ and
$a=-J_{ss}(t_*,s_*)>0$. These are ordinary derivatives of the
displayed finite-dimensional action. Define
\begin{equation}\label{eq:step-amplitude}
 \mathcal A=\frac{j_1j_2\,\Gamma(5/4)}
                   {4\pi^2\sqrt{a_1a_2a_3}}
       \left(\frac{d}{2c}\right)^{1/4}\sqrt{\frac{\pi d}{a}} .
\end{equation}

\begin{theorem}\label{thm:step-explicit}
For the critical three-plateau permutation, let $B=(\log N/16)^{2/3}$,
$s_n=E/(2\sqrt B)$ and
\[
 u_n=2\sqrt N+EB+s_n[\log\mathcal A-(11/8)\log B].
\]
For each real $y$, $\Pr(L_n\le u_n+ys_n)\to e^{-e^{-y}}$.
This holds for deterministic rows with the block counts rounded
within $O(1)$, for fixed-size iid sampling, and for the Poisson sample.
In particular the physical median is $u_n-s_n\log(\log 2)+o(s_n)$.
Numerically $d\simeq0.8856497505$, $c\simeq0.009454676$,
$a\simeq0.423358101$ and $\mathcal A\simeq0.0205844461$.
Formula~\eqref{eq:step-amplitude} specifies the constants without
simulation or a finite-sample quantile.
\end{theorem}

The calculation has two different transverse widths. A stable
direction at a pair of cuts has thermal width $E^{-1}h^{-1/4}$
in clock units at edge excess $h$ (the exponent changes by order
one over this width). The quartic direction has width
$E^{-1/2}h^{-1/8}$. Within these ranges the width of an individual
high excursion is of order $(Eh)^{-1}$. The following argument
calibrates the probability of a small box in the two cut clocks
against a single free homogeneous rectangle split at two labels.
Throughout $h\asymp(\log N)^{2/3}$.

\subsection{Three homogeneous slabs and a finite two-gate estimate}
\label{sec:step-pair-proof}

Consider three consecutive label intervals of widths $w_i>0$ and
constant clock rates $r_i>0$. Put $F_i(t)=1-e^{-r_it}$.
For cut clocks $t=(t_1,t_2)$, with $t_0=0,t_3=\infty$, write
$L(t)$ for the greatest length compatible with both cuts in
the original Poisson sample. In the coordinates $(x,F_i(s))$
the three contributing passages are independent homogeneous Poisson
rectangle lengths with square-root areas
\[
 T_i(t)=\{nw_i[F_i(t_i)-F_i(t_{i-1})]\}^{1/2}.
\]
Write $2\sqrt N=\sqrt n J_*$ for the globally optimal deterministic
score, $E=N^{1/6}$, $h\asymp(\log N)^{2/3}$, $\kappa=4/3$, and
\[
 d_i(t)=T_i(t)/\sqrt N,\qquad
 \Delta(t)=(2\sqrt N-2\textstyle\sum_i T_i(t))/E.
\]
We work on a regular neighborhood of an interior maximizing pair,
so that every $d_i$ stays bounded above and away from zero.
The same formulas apply to a homogeneous square with two fixed label
interfaces. All constants below can be chosen uniformly on compact
families satisfying these bounds.

\begin{lemma}[Sum of independent rectangle lengths]
\label{lem:step-pinned-prefactor}
Let $r$ be fixed and $L_i$ independent homogeneous Poisson lengths
with $T_i=d_i\sqrt N$, $d_i>0$ bounded away from zero, $\sum_i d_i=1$.
If $g\to\infty$ and $g=N^{o(1)}$, then
\[
 \Pr\{\textstyle\sum_i L_i>2\sqrt N+Eg\}
 \sim \frac{1}{16\pi}
       \left(\frac{\sqrt{2\pi}}{8\pi}\right)^{r-1}
       \frac{g^{-3(r+1)/4}}{\sqrt{\prod_i d_i}}\,
       e^{-\kappa g^{3/2}} .
\]
If $D=\sum_i d_i\ne1$, apply the formula at
$N'=ND^2$, $g'=g/D^{1/3}$, $d_i'=d_i/D$ to the excess over
$2\sum_iT_i$. In particular, for the three pinned slabs with
$\Delta(t)=O(h)$ the probability to exceed $2\sqrt N+Eh$ is
\begin{equation}\label{eq:step-three-pin}
 (1+o(1))\,
 \frac{[h+\Delta(t)]^{-3}e^{-\kappa[h+\Delta(t)]^{3/2}}}
      {512\pi^2\sqrt{d_1(t)d_2(t)d_3(t)}} .
\end{equation}
\end{lemma}

\begin{proof}
For $X_i=(L_i-2T_i)/E$ and $x\to\infty$ of subpower growth the
one-point discrete Bessel saddle gives
\[
 p_i(x)=\Pr(X_i>x)\sim
 \frac{\sqrt{d_i}}{16\pi x^{3/2}}\,
       \exp[-\kappa x^{3/2}/\sqrt{d_i}].
\]
To see the absolute constant, write $T=T_i$ and
$k=2T+T^{1/3}a$ at the integer threshold, and
$\omega=\operatorname{arcosh}(k/(2T))\sim T^{-1/3}\sqrt a$.
Here $a\to\infty$, $a=T^{o(1)}$ in the saddle range.
On the circle of radius $e^\omega$ the coefficient integral for
$J_k(2T)$ has Gaussian width $(2T\sinh\omega)^{-1/2}$; its
rescaled cubic phase is $O((T\omega^3)^{-1/2})=o(1)$.
The Gaussian prefactor is $(4\pi T\sinh\omega)^{-1/2}$, and
$2T\sinh\omega-k\omega=-(2/3)a^{3/2}+O(T^{-2/3}a^{5/2})$.
The positive discrete Bessel kernel \cite{BOO} gives tail trace
$\sum_{j\ge0}(j+1)J_{k+j}(2T)^2$ as in \eqref{eq:bessel-hazard}.
For bounded $\omega j$, the same saddle gives
$J_{k+j}(2T)/J_k(2T)=(1+o(1))e^{-\omega j}$ uniformly.
For all $j\ge0$, evaluating the shifted coefficient on the original
circle and taking the absolute integral bounds this ratio by
$C e^{-\omega j}$: its Gaussian absolute-integral bound is the same
order as the saddle prefactor at $k$. Therefore the trace is
asymptotic to $J_k(2T)^2/(4\omega^2)$ and tends to zero.
The determinantal union and second factorial moment bounds make
the survival asymptotic to the trace. Substitution gives the asserted
constant. This is uniform on the stated compact range of $d_i$;
one unit of integer rounding changes the exponent by $O(\omega)$.
Integrate over the
first $r-1$ coordinates of the excess, taking the last survival
at $x_r=g-\sum_{i<r}x_i$. The saddle is $x_i=d_i g$.
For the sum of the exponents, the derivatives in the unconstrained
coordinates at the saddle are all $2\sqrt g$, while the Hessian
on the constraint, in the first $r-1$ coordinates, is
\[
 g^{-1/2}\big\{\operatorname{diag}(1/d_i)_{i<r}
                +d_r^{-1}{\bf1}{\bf1}^{\mathsf T}\big\}.
\]
Its determinant is $g^{-(r-1)/2}/\prod_i d_i$.
The Gaussian integration consequently contributes
\[
 (2\pi)^{(r-1)/2}g^{(r-1)/4}\sqrt{\prod_i d_i}.
\]
The $r-1$ integrated density factors at the saddle, excluding
their exponentials, are $1/(8\pi d_i g)$ and the remaining survival
factor is $1/(16\pi d_r g^{3/2})$.

For precision, no lattice derivative of an asymptotic equivalent
is needed. In $|x_i-d_i g|\le M g^{1/4}$ use bins of width
$\epsilon/\sqrt g$ for $i<r$. For fixed $\epsilon>0,M$, the upper to
lower endpoint ratio of the two survivals is
$e^{-2\epsilon}+o(1)$ uniformly, and the last survival may be
squeezed at the two extreme values of its argument. These fixed-width
differences divided by the bin widths tend to the stated density
factors within a multiplicative factor tending to one as
$\epsilon\downarrow0$. On a fixed fractional saddle neighborhood
positive uniform convexity gives an integrable Gaussian bound in
the variables $(x_i-d_i g)/g^{1/4}$ after factoring out the leading
exponential; fixed $\epsilon$ bins suffice for this bound.
Outside that neighborhood the positive-part exponent on total at
least $g$ has a strict additional cost $c g^{3/2}$, by strict
convexity and the positivity of all $d_i$. One may discretize a
bounded fractional range, discard negative excesses in the upper
bound, and separately bound excesses above a large multiple of $g$
by the scalar exponential moment \eqref{eq:quantitative-clock-mgf}.
Thresholds within a sufficiently small fixed fraction of zero
require only probability one in that truncation. These estimates
allow $M\to\infty$ and removal of the fractional restriction.
Multiplying the factors proves the lemma. Finally
$D=1-\Delta/(2E^2)$, so the change of its cubic exponent from
$D=1$ is $O(h^{5/2}/E^2)=o(1)$ in \eqref{eq:step-three-pin}.
\end{proof}

\begin{lemma}[Two observations of an outer rectangle]
\label{lem:step-two-time}
Let $L_s,L_t$ denote the lengths at two gates in one of the outer
slabs. Regard them as a single vertical nested-rectangle Plancherel
process, reversing both axes in the last slab. Write $s,t$ for the
interior parameters $(\log x-\log y)/2$ of its two rectangles in
unit-intensity coordinates, choose $s\le t$, and put
$\delta=t-s$, $\bar T=(T_s+T_t)/2$, $z=\sqrt h/E$.
For $T_s,T_t\asymp\sqrt N$,
\begin{equation}\label{eq:step-two-time-moment}
 \mathbb E\exp\{z[L_s-2T_s+L_t-2T_t]\}
 \le C h^{-3/4}
       \exp\{\bar T(4\sinh z-4z)-c\sqrt N z^2\min(\delta,z)\}.
\end{equation}
\end{lemma}

\begin{proof}
Use particles $x_i=\lambda_i-i+1/2$ and put
$S_s(z)=\sum_i e^{zx_i(s)}$,
$A=4T_s\sinh(z/2),\,B=4T_t\sinh(z/2)$.
If $s<t$, the exact connected two-time sum is
\begin{equation}\label{eq:step-bessel-cov}
 \operatorname{Cov}(S_s(z),S_t(z))=
 \frac1{2\sinh z}\sum_{j\ge1} e^{(z-\delta)j}
                 (1-e^{-2zj})I_j(A)I_j(B).
\end{equation}
Indeed, the connected two-point density for distinct times is
$-K_{st}(x,y)K_{ts}(y,x)$. In \cite[Theorem~3.3(ii)]{BO}
the forward kernel is the negative spectral sum on half-integers
$m<0$, whereas the reverse uses $l>0$; their exponential
multiplier is $e^{-\delta(l-m)}$. The two Bessel generating functions
give, by coefficient extraction,
\[
 \sum_{x\in\mathbb Z+1/2} e^{zx}J_{x+m}(2T)J_{x+l}(2T)
      =e^{-z(m+l)/2}I_{l-m}(4T\sinh(z/2)).
\]
Set $j=l-m\ge1$. Summing $e^{-z(2l-j)}$ for
$l=1/2,3/2,\ldots,j-1/2$ gives
$e^{zj}(1-e^{-2zj})/(2\sinh z)$.
All interchanges are absolute for each fixed pair of rectangles.
For example $|J_k(2T)|\le C_{T,R}e^{-R|k|}$ for every $R>0$
by its two circular contours. Writing $v=x+(m+l)/2$, we have
$|x+m|+|x+l|=2\max(|v|,j/2)\ge |v|+j/2$.
The absolute endpoint sum is at most
$C_{T,z,R}e^{-z(m+l)/2-Rj/2}$ for $R>z$; the product of the
two such bounds is summable over the preceding indices.

Put $w=(z-\delta)_+$. Drop $1-e^{-2zj}\le1$ and extend the positive
sum to all integer $j$ after replacing $z-\delta$ by $w$. The
modified Bessel generating function gives the addition identity
\[
 \sum_{j\in\mathbb Z}e^{wj} I_j(A)I_j(B)
      =I_0(C_*),\qquad C_*=(A^2+B^2+2AB\cosh w)^{1/2}.
\]
Here $C_*\le4(T_s+T_t)\sinh(z/2)\cosh(w/2)$.
The elementary integral bound $I_0(v)\le C e^v/\sqrt{1+v}$
gives the prefactor $O((\sqrt N z^3)^{-1/2})=O(h^{-3/4})$
in \eqref{eq:step-bessel-cov}. Its exponent lies below
$4\bar T\sinh z$ by at least $c\sqrt N z^2\min(\delta,z)$, since
$\cosh(z/2)-\cosh(w/2)\ge c z\min(\delta,z)$ at small $z$.
The one-time means are $I_0(A)/(2\sinh(z/2))$ and the corresponding
quantity at $B$. Their product has prefactor $O(h^{-3/2})$ and
exponent $4(T_s+T_t)\sinh(z/2)$, with a gain $c\sqrt N z^3$
against the same bound. Since $e^{zL_s}\le e^{z/2}S_s(z)$,
subtracting the exact centers proves \eqref{eq:step-two-time-moment}.
At coincident times use the single-time particle sum directly:
$\mathbb E e^{2z L_s}\le e^z I_0(4T_s\sinh z)/(2\sinh z)$.
This gives the stated prefactor without treating the same-site
two-time determinantal formula as an equal-time covariance.
\end{proof}

\begin{proposition}[A finite joint bound at the two cut clocks]
\label{prop:step-unit-pairs}
For two deterministic cut pairs $t,t'$ in the regular neighborhood,
write $D_{tt'}=\|t-t'\|_\infty$ in raw clock units. Then
\begin{align}
 &\Pr\{L(t)>2\sqrt N+Eh,\ L(t')>2\sqrt N+Eh\}\notag\\
 &\quad\le C h^{-3}
  \exp\{-\kappa h^{3/2}-\sqrt h[\Delta(t)+\Delta(t')]
         -c\min(hE D_{tt'},h^{3/2})\}.                 \label{eq:step-true-pair}
\end{align}
The same bound, with modified constants, holds for simultaneous
exceedances in two entire two-dimensional gate boxes of raw side
at most $C_0/(Eh)$, using their representatives in the right side,
provided throughout the boxes
$\|\nabla S\|\le C_1\sqrt h/E$, where $S=2\sum_iT_i/\sqrt n$.
This gradient condition holds in the active band $\Delta=O(h)$
of the isolated quartic/quadratic optimizer of
Section~\ref{sec:quartic-example}, and in the corresponding
nondegenerate band of a free homogeneous square. For a single such
box the sharper one-box first-moment bound is
\[
 C h^{-3} \exp\{-\kappa h^{3/2}-c\sqrt h\,\Delta(t)\}
 \quad\hbox{when }\Delta(t)=O(h).
\]
\end{proposition}

\begin{proof}
Set $q=2z$. For a single middle rectangle of square-root area
$T\asymp\sqrt N$ and every real centered raw threshold $a$,
\begin{equation}\label{eq:step-scalar-tangent}
 \Pr(L_T-2T\ge a)\le C h^{-3/2}
                 \exp\{T[4\sinh(q/2)-2q]-qa\}.
\end{equation}
When $a$ lies between two fixed positive multiples of $Tq^2$, use
the one-point saddle in Lemma~\ref{lem:step-pinned-prefactor}, with
its $O(h^{-3/2})$ prefactor, and the convex tangent inequality
$-\kappa(a/T^{1/3})^{3/2}\le Tq^3/12-qa$. Rounding costs $O(q)$.
Below $c_0Tq^2$ for small fixed $c_0$, the right side exceeds one
for large $N$, including negative thresholds. Above $C_0Tq^2$,
Chernoff at $2q$ using \eqref{eq:quantitative-clock-mgf} earns
an extra $cTq^3$ when $C_0$ is large. Here $Tq^3\asymp h^{3/2}$
and $Tq^5=o(1)$. This proves the bound at all thresholds.

Condition on the two independent outer clouds. For each cut pair let
$a,a'$ be the required centered excess on its middle rectangle.
The joint middle probability is bounded by the geometric mean of
the marginal bounds \eqref{eq:step-scalar-tangent}; the two middle
scores may be arbitrarily dependent. Integrate over the outer
clouds. Each carries the tilt $q/2=z$ at both times, so
Lemma~\ref{lem:step-two-time} applies. The two outer prefactors
$h^{-3/4}$ and the middle $h^{-3/2}$ give $h^{-3}$.
The total linear tilt pays $2h^{3/2}+\sqrt h(\Delta(t)+\Delta(t'))$.
The sum of the averaged square-root areas of the three slabs is at
most $\sqrt N$, so the cubic reward is at most
$(2/3)h^{3/2}+o(1)$. On the compact raw gate range the interior
parameter for each outer slab has derivative bounded above and away
from zero. Thus the larger outer separation gives the last term
in \eqref{eq:step-true-pair}.

For the whole-box assertion select a successful pair of witnesses
using the original clouds only. In the first slab add a single common
independent label strip of relative width $\eta=h^{-3/2}$ at the
moving gate. Extrapolate each representative's chord linearly to
that same new label line. Both extrapolated CDF heights are multiplied
by $1+\eta$, so their extended passages remain two observations of
one vertical Plancherel process with exactly the original
interior-time difference. Reflect both axes for the last slab and
do the same in its survival coordinate. Extend the middle slab at
both of its variable ends by strips of relative width $\eta$,
continuing each representative's own chord. Synthetic noises on
different original slabs are independent. Noise in an added outer
strip is shared across the two witnesses. Homogeneous strip noise
may be continued beyond its clock CDF range for this comparison.

At each true witness gate its CDF displacement from its representative
is $O((Eh)^{-1})$. The exact homogeneous connector center has the
affine endpoint tangent plus a quadratic error of magnitude at most
$C\sqrt N/(E^2 h^2\eta)=C E/\sqrt h$. These tangents are the
opposites of the derivatives of the original rectangle's center;
its normalized endpoint Hessian is bounded. The change of the
\emph{total} original raw center within either box is $O(E/\sqrt h)$
by the gradient hypothesis. Each of the at most eight connectors
reaches its own square-root-area center minus $C E\eta^{1/3}=
C E/\sqrt h$ with conditional probability at least $1-1/16$ by
uniform homogeneous lower tightness. Their simultaneous success
therefore has conditional probability at least $1/2$, even when two
connectors overlap in a shared added strip. This costs a fixed
multiplicative factor in probability. Each extended candidate must
now exceed its own fixed extended center by
$E[h+\Delta(t)]-O(E/\sqrt h)$, or the corresponding expression
at $t'$. The extra durations raise the cubic reward by
$O(\eta h^{3/2})=O(1)$, and the shift in the linear term also costs
only $O(1)$. The preceding conditional-middle argument applies
unchanged to these enlarged passages. For one box use the same
continuations for one witness and apply
Lemma~\ref{lem:step-pinned-prefactor} to its three fixed independent
extended rectangles, taking their exact total duration. Convexity of
the cubic rate gives the final upper bound. All uses of full-window
completion here are relative probability comparisons.
\end{proof}

For example, in a region with $\Delta=O(1/\sqrt h)$ the single-site
and joint prefactors in \eqref{eq:step-three-pin} and
\eqref{eq:step-true-pair} have the same power of $h$. For unit
boxes separated by at least $J$ microscopic mesh units, the
nearby-pair contribution per box, divided by
$h^{-3}e^{-\kappa h^{3/2}}$, is at most
$C\sum_{j\ge J-O(1)}(j+1)e^{-cj}$. The farther pairs, where the
exponent gain saturates, contribute at most
$h^{O(1)}e^{-c h^{3/2}}$ if each search block contains polynomially
many unit boxes. This holds both in a compact free thermal window
and within each single retained early block at the quartic pair.

\paragraph{Comparison of a two-gate cell with a homogeneous square.}
Use the three slabs, the clock CDFs $F_i$, the durations $d_i(t)$,
and the edge units $N,E,h$ of Section~\ref{sec:step-pair-proof}.
Write $2d=J_*$, so $N=nd^2$. Let $t^*$ be the maximizing pair,
$a_i=d_i(t^*)$, and $r\ge4$ the even contact order after optimizing
the second gate. The transverse second derivative is strictly negative.
For $D_i=F_i(t_i)-F_i(t_{i-1})$, put $\ell_i=d_i(t)$.
The order-preserving chart on the $i$th label slab is
\[
 (x,s)\longmapsto
 \left(\frac{\ell_i(x-x_{i-1})}{w_i},
       \frac{\ell_i[F_i(s)-F_i(t_{i-1})]}{D_i}\right).
\]
It gives intensity $N$ and a center square of side $\ell_i$.
The gate derivative on the $i$th side of an interior seam $j$ is
$\lambda_{ij}=\ell_iF_i'(t_j)/D_i$. For
$S(t)=2\sum_i\sqrt{w_iD_i}$,
\[
 \partial_{t_j}S=d(\lambda_{j,j}-\lambda_{j+1,j}).
\]
Their common value at $t^*$ is denoted by $\lambda_j^*>0$.
Index the cell at raw center $t$ by replacing each $t_j$ by
$t_j-2z_j/(E\lambda_j^*)$, for $z=(z_1,z_2)$ in a fixed box
$K\subset[-M/h,M/h]^2$. Finite unions of boxes or finite grids
are allowed. In each center chart let $a_i(z),b_i(z)$ denote the
vertical changes at its start and end, so $a_1=b_3=0$.

In each of two calibration experiments take one homogeneous square of
intensity $N$ split at fixed labels into three slabs of widths
$a_i-e$ or $a_i+e$, respectively, where $e=E^{-\xi}$ and
$0<\xi<2/r$. Its side is the sum of its three widths.
At a calibration center, fit separate square charts by the same
formula using the identity vertical coordinate, and use the frozen
seam derivatives $\lambda_j^*=1$ to index the same set $K$.
For any experiment $D$ let $p_D(K,g)$ denote the chance that the best
three-slab score with gate index in $K$ is greater than
$2\sqrt N\sum_i\ell_i^D+Eg$. The local centers are those of the
individual experiments.

\begin{lemma}\label{lem:step-cell-comparison}
Fix $M$ and $C$. Work within the thermal region in which the soft raw
gate is within $E^{-2/r}h^C$ of its optimum and the other raw gate
is within $R/E$ of its fitted optimum, where
$R=h^{-1/4}(\log h)^C$. In each homogeneous calibration experiment
take both center gates within $R/E$ of their straight-line positions.
Uniformly over these centers, for some deterministic $\epsilon_N\to0$,
\begin{align*}
 p_-(K,g+\epsilon_N/\sqrt h)
       &\le (1+o(1))p_{\rm target}(K,g),\\
 p_{\rm target}(K,g)
       &\le (1+o(1))p_+(K,g-\epsilon_N/\sqrt h).
\end{align*}
The comparison uses the same deterministic set of index pairs and also
holds for $M$ bounded by any fixed power of $\log h$.
\end{lemma}

\begin{proof}
Compare a shorter chart family $S$ to a longer one $L$, first minus
to target, and separately target to plus. Each side-length difference
is comparable to $e$, since the movement of fitted lengths is
$O(E^{-2/r}h^C+R/E)=o(e)$. The individual seam derivatives divided
by their frozen values equal $1+O(E^{-2/r}h^C+R/E)$.
The \emph{difference across} a target seam is
$O(R/E+E^{-2+2/r}h^{C'})$ for a fixed $C'$. Indeed on the fitted
ridge the normal derivative of $S$ is zero and its remaining
derivative is $O(|t_1-t_1^*|^{r-1})$ by its smooth contact
expansion. The bounded Hessian charges at most $O(R/E)$ away from
the ridge. Both differences in the free experiment are $O(R/E)$.
At the finite gates the second derivatives of all vertical charts
are bounded. Taylor expansion therefore gives, uniformly on $K$,
\[
 \Delta:=\max_i\{|a_i^L-a_i^S|,|b_i^L-b_i^S|\}
   =O(ME^{-1-2/r}h^{C'}+M^2E^{-2}h^{-2}).
\]
Summing the linearizations at the two sides of each seam in a
\emph{single} experiment gives the stronger estimate
\[
 \left|\sum_i(b_i-a_i)\right|
 \le C_1\,\frac{M}{Eh}
       (R/E+E^{-2+2/r}h^{C'})
       +C_1\,\frac{M^2}{E^2h^2}
 =o(E^{-2}h^{-1/2}).
\]

Set $v_i=(\ell_i^L-\ell_i^S)/2$. Translate the complete shorter
horizontal strip by $(v_i,v_i)$ into the longer one and add independent
Poisson noise in its two outside horizontal collars. One may first
extend the square-chart noise to all vertical heights: passage between
admissible endpoints only uses their vertical interval. Independent
slabs retain the required joint law. On success in $S$ select a
witnessing pair and chains using only $S$. Measurable selection for
boxes follows by splitting the raw gate intervals at the finitely
many observed heights, keeping interval interiors and their endpoints.
Conditional on that choice, the extra rectangles at either end have
dimensions
\[
 v_i\times(v_i+a_i^S-a_i^L),\qquad
 v_i\times(v_i+b_i^L-b_i^S).
\]
They have aspect ratios tending to one. Summing their exact square-root
shapes gives $2\sqrt N\sum_i(\ell_i^L-\ell_i^S)$, plus the difference
of the two summed linear terms multiplied by $\sqrt N$, and a remainder
$O(\sqrt N\Delta^2/e)$. Both errors are $o(E/\sqrt h)$:
for the second, use $E=\smash{N^{1/6}}$, $\xi<2/r$, and
$h\asymp(\log N)^{2/3}$.
The six actual collar passages each fall short of their shapes by
at most $O(Ee^{1/3}h)=o(E/\sqrt h)$ with conditional probability
$1-o(1)$, uniformly in the chosen gates. This follows from the
homogeneous one-point moment bound \cite{BDJ}, since their square-root
areas are comparable to $\sqrt N e\to\infty$.
Concatenating the successful chains proves
$p_S(K,g)\le(1+o(1))p_L(K,g-\epsilon_N/\sqrt h)$.
The bound on failure is conditional even when the shorter success
event is rare. The two specified choices of $S,L$ prove the lemma.
\end{proof}

\paragraph{Calibration by a homogeneous problem with two free cuts.}
Work about any given target pair of gates in a fixed multiple of
the two thermal ranges. Use the interface coordinates
$x_i=j_i E(t_i-t_i^{\rm ref})$ and a box $W$ of side $M/h$ in both
coordinates for fixed $M$. Write $Q_W(y)$ for its survival above its
representative center $\sqrt n J(t_1^{\rm ref},t_2^{\rm ref})$
plus $E[h+y/(2\sqrt h)]$. The center here is for the constrained
passage at the representative. The arguments below are uniform over
deterministic sequences of such representatives.

For each full box $W$ containing its representative, $Q_W(y)/Q_W(0)\to e^{-y}$ on bounded $y$-intervals.
We give the details since the box probability itself will be
identified from a free experiment. The first slab gives a homogeneous
first Plancherel row on the first coordinate of the box,
independent of the process obtained by optimizing over its second
coordinate in the other two slabs. By the fixed-pair lower bound and
the unit-box upper bound, uniformly for $h'/h$ close to one,
\[
 \log Q_W\big(2\sqrt h(h'-h)\big)
    =-\frac{4(h')^{3/2}}{3\sqrt{D}}+O_M(\log h),
\]
where $D$ is the sum of the three square sides at the representative,
$D=1+o(h^{-3/2})$. To apply the two-sided hook comparison of
Section~\ref{sec:flat-prefix-gumbel}, first exclude high events whose
first-slab excess is outside a fixed small fractional neighborhood of
its minimizing share. Each of the three slabs is independent as a
process of the two gates. Binning their excesses, the one-slab upper
at each positive fractional level follows by the independent small
extensions used for the unit-box bound (also for the two moving ends
of the middle slab). The unique allocation minimizer and the lower
bound give exponentially small relative error. The first-slab
endpoints then have the all-gate top-row separation and Bessel-count
bounds of Section~\ref{sec:flat-prefix-gumbel}. For the second-row
exception, Greene's identity squares the upper bound on the first-slab
window by disjoint occurrence; multiply by the independent
requirement on the other two slabs. Its exponent strictly exceeds the
one-site exponent. The physical negative log probability thus obeys
the midpoint upper bound (F2) in the equivalent negative-log form,
with curvature $O(1/(E^2\sqrt h))$ and defect $o(1)$. The downstream
barrier is the supremum over the second cut at each first cut, so the
two lifts shift the whole event by the same integer. Apply the dyadic
chord argument from Theorem~\ref{thm:general-hook-gumbel}, starting
with $|y|E/(2\sqrt h)$ and ending at a chord comparable to
$Eh^{-1/4}$. The curvature cost and the divided $O_M(\log h)$ error
both tend to zero. The leading slope is $2\sqrt h/E$ up to relative
$o(1)$. Integer rounding and bounded varying $y$ follow by monotonicity.
This proof fixes the reference charts and box sizes across tested heights.

For each $W$ use a smaller and a larger free homogeneous experiment
as in Lemma~\ref{lem:step-cell-comparison}. Set the three widths to the
limiting $a_i-e$ or $a_i+e$, with $e$ as in that lemma.
Their total duration differs from one by $o(h^{-3/2})$. Without any cut
constraints their concatenation is a single homogeneous square.
At excess $Eh$ above its own center its survival is
\[
 p_f\sim(16\pi h^{3/2})^{-1}e^{-4h^{3/2}/3}.
\]
In the two free gate coordinates take $x_0=x_3=0$ and
$D_f(x)=\sum_i(x_i-x_{i-1})^2/a_i$.
On $|x|\le K h^{-1/4}$, for fixed $K$, Taylor expansion of the
three homogeneous shape functions gives a center deficit
$E[D_f(x)+o(h^{-1/2})]$. The error is uniform also for the varying
representative durations converging to the $a_i$. Its Gaussian volume is
\[
 I_f=\int_{\mathbb R^2}e^{-2\sqrt h D_f(x)}\,dx
      =\frac{\pi\sqrt{a_1a_2a_3}}{2\sqrt h}.
\]
Indeed the two-dimensional stiffness matrix has determinant
$1/(a_1a_2a_3)$. Tile with square boxes of side $M/h$ separated by
gaps $J_0/h$ in either coordinate. By the one-sided embeddings and
the height ratio just proved, the survival in each smaller-experiment
box is at most $(1+o(1))Q_W(0)e^{-2\sqrt h D_f(x)}$.
The survival in each larger-experiment box is at least
$(1-o(1))Q_W(0)e^{-2\sqrt h D_f(x)}$. All boxes used in the comparison
have the same side length in their respective interface units.

We detail the recovery of the free survival from these boxes.
Average their two grid translations uniformly over one period.
The chance of discarding either coordinate of any selected
successful pair is at most $2J_0/(M+J_0)$. Outside $|x|\le K h^{-1/4}$
the sum of unit-box bounds is $o_K(1)p_f$. In fact for edge deficits
up to $C h$ the single-unit upper is at most
$C' h^{-3}e^{-4h^{3/2}/3}e^{-c'\sqrt h D_f(x)}$, by convexity of
the scalar exponent, uniformly for every fixed cutoff $C$.
The quadratic lower bound for the exact deficit is uniform near the
optimum. Beyond this range the simultaneous raw rectangle tail bound
excludes high paths at any prescribed polynomial confidence if $C$
is chosen sufficiently large. A polynomial bound on the number of
unit boxes permits summation if required.
For distinct kept boxes inside the compact thermal range, subdivide
each into microscopic unit boxes. The pair bound above, summed
over both indices, is at most
\[
 C_K h^2 I_f q_0(h)
   \sum_{m\ge J_0-2}(m+1)e^{-c'm}+o(p_f),\qquad
 q_0(h)=\frac{h^{-3}e^{-4h^{3/2}/3}}{512\pi^2\sqrt{a_1a_2a_3}}.
\]
The part past the range of the linear separation exponent is
exponentially small times a polynomial in $h$ since this free
thermal window contains polynomially many boxes. Subdivision into
unit boxes can here use integer $J_0,M$ and a common grid.
Consequently the averaged winning-pin lower bound in the smaller
experiment and the second Bonferroni inequality in the larger one
squeeze $Q_W(0)$. The sum of the Gaussian weights over the compact is
its Riemann integral times $h^2/(M+J_0)^2$, uniformly in phase.
The ratio $p_f/(h^2I_fq_0)$ is asymptotic to $64$.
More precisely, with $M=J_0^2$,
\[
 \lim_{J_0\to\infty}\limsup_{n\to\infty}
 \left|\frac{Q_W(0)}{(M+J_0)^2q_0(h)}-64\right|=0 .
\]
To obtain this statement exhaust the free thermal range by taking
$K\to\infty$ after the large-$J_0$ limit. Both comparisons use
finite fixed $M$ when $n\to\infty$. This normalization requires
only the exact free-square tail and the pair bound. It avoids an
independence assumption on the two ends of the middle slab.

\paragraph{Integration along the quartic maximum.}
For $s=v(t)$ the local maximizing second height, uniformly in a
shrinking neighborhood of the critical pair,
\[
 J_*-J(t,s)=c(t-t_*)^4[1+O(|t-t_*|)]
             +[a/2+o(1)](s-v(t))^2.
\]
Writing $x$ for the physical transverse coordinates with area
Jacobian $E^2j_1j_2$, the weight is
$\exp[-2\sqrt h(E^2/d)(J_*-J)]$. Its integral is
\[
 I_Q\sim N^{1/12}h^{-3/8} j_1j_2
    \;2\Gamma(5/4)\left(\frac d{2c}\right)^{1/4}
                         \sqrt{\frac{\pi d}{a}}.
\]
The change of variables $(t,s)\mapsto(t,s-v(t))$ has Jacobian one.
Quartic and quadratic lower bounds in a fixed neighborhood give
integrable domination after the two thermal rescalings.

In each periodic outer interval in the first gate used below,
average the microbox phase on the two coordinates. Restrict first to
a fixed multiple of the thermal ranges. The height ratio transfers the
calibrated constant to the actual threshold using its representative
action deficit. The Riemann sums of the weights yield $64 h^2I_Qq_0$.
The outer gaps occupy a vanishing volume fraction: both their period
and any boundary truncation are negligible compared to the first
thermal width. A choice of outer phase may be made separately for
the scalar winning probability. End microboxes clipped by an outer
boundary can equivalently be omitted in the sums; the unit-box upper
shows their total contribution is a vanishing fraction since each
outer interval contains a diverging number of microboxes. The averaged
loss in each outer interval is at most $2J_0/(M+J_0)$ of its winning
probability. Summing distinct-microbox pairs only within that
outer interval gives the same $C_K\sum_{m\ge J_0-2}(m+1)e^{-c'm}$
relative error as above. Each such interval contains polynomially
many microscopic sites in the first coordinate and in the second
coordinate near the ridge because $v'$ is bounded.
The saturated part of the pair exponent therefore vanishes after
summing within blocks, even though the total number of blocks grows
as a power of $n$. The complement of the compact thermal range costs
$o_K(1)$ relatively by the same tilted unit-box upper, with the local
quartic and quadratic deficits. The large-deficit region is excluded
at arbitrary polynomial confidence as below. Taking the same iterated
limits yields the expected number of true block exceedances:
\[
 64 h^2 I_Qq_0(h)\sim
   \mathcal A N^{1/12}h^{-11/8}e^{-4h^{3/2}/3}.
\]

\paragraph{From true-block means to the native maximum.}
We justify this last passage separately for the discontinuous
three-plateau profile. Write $H$ for the solution of
\[
 \mathcal A N^{1/12}H^{-11/8}e^{-(4/3)H^{3/2}}=1.
\]
For the positive solution tending to infinity,
$H\asymp(\log n)^{2/3}$. At the integer threshold
$k(y)=\lfloor 2\sqrt N+E[H+y/(2\sqrt H)]\rfloor$ the calibrated
sum of the true single-block exceedance probabilities tends to
$e^{-y}$, also with any additional displacement $o(E/\sqrt H)$.
This follows by expanding the logarithm of the displayed expression;
in particular $(4/3)(3/2)\sqrt H[y/(2\sqrt H)]=y$.

Here are details of the core comparison at any bounded range of $y$.
In plateau $i$ use the raw coordinates of horizontal label and
vertical clock CDF $F_i$. Every fixed rectangle then has ordinary
homogeneous Poisson last passage and shape equal to twice the
square root of its mean count. With probability $1-O_D(n^{-D})$
the error on every rectangle in every slab is
$O_D(E(\log n)^{2/3}+\log^2n)$. The homogeneous one-point upper
and lower estimates give this on a polynomial grid, enlarging
their constants for the desired $D$; inward and outward rounding
changes the shape by $O(\sqrt n\sqrt{m})$ at mesh $m=n^{-D'}$.
Alternatively apply the uniform homogeneous all-rectangle bound.
With $C_D$ fixed sufficiently large, any constrained chain exceeding
the threshold must therefore satisfy
\[
 J_*-J(t,s)\le C_D E H/\sqrt n .
\]
The strict macroscopic gap and the local quartic/quadratic lower
bound give $t$ in a shrinking neighborhood of $t_*$ and
$|s-v(t)|\le C_D\sqrt H/E$. Here $s=v(t)$ is the optimizing
second gate, with $v'(t)>0$ bounded away from zero in the retained neighborhood:
$v'=-J_{ts}/J_{ss}$ and $J_{ts}>0$ by differentiating the middle
square root. This
removal of the far region can have arbitrary polynomial confidence;
on the bounded and growing thermal regions the sharper unit-cell
upper and Laplace integral, as used in the calibration, remain
necessary to determine the prefactor.

Use an early-gate periodic partition into intervals of length
$E^{-1}(\log n)^Q$ and gaps of length $E^{-1}(\log n)^q$ with
$Q>q>K+1$ and $K>6$, clipped at fixed neighborhood boundaries.
A deterministic choice of translation loses a measurably selected
winning early pin with probability at most
$(\log n)^q/[(\log n)^Q+(\log n)^q]$, apart from the probability
of a winner outside the neighborhood when testing a high threshold.
Indeed average the translation over a full period on the entire real
line before clipping. One may fix a translation with this loss
for the selected pin irrespective of its score when it lies inside.
Such translated retained intervals occupy $1-o(1)$ of the Laplace
integral: on an increasing union of complete periods with vanishing
raw width relative to the soft thermal width, their gap fraction
tends to zero; outside bounded thermal widths first use integral
domination. This statement is uniform in the chosen translation.

Trim label intervals of relative width $e=(\log n)^{-K}$ from the
first and last plateaus at the common initial and terminal corners.
The sole random portions to be replaced are these two collars;
the two internal gate clocks are retained. Uniformly over their
inner CDF-gates each collar score differs from its homogeneous
rectangle shape by
\[
 r_n=O_D\big(Ee^{1/6}(\log n)^{2/3}+(\log n)^2\big)
      =o(E/\sqrt H)
\]
except with probability $O_D(n^{-D})$. For the upper estimate use
the homogeneous rectangle tail with maximal area $O(ne)$; for the
lower use its moderate lower tail when the square-root area exceeds
a large multiple of $\log n$ and nonnegativity below it. Round the
single variable CDF-gate inwards or outwards on the polynomial
mesh as above. The true and deterministic cap scores are therefore
comparable also at gates selected using the rest of the data.

For each retained early interval $I$, restrict the core to points
within $C_D\sqrt H/E$ in the respective slab CDFs of a chord
belonging to some $t\in I,\ |s-v(t)|\le C_D\sqrt H/E$. The
reference chords interpolate the CDFs of the actual split clocks
linearly in each label plateau, using zero and one in the two
outer corners. Require a common admissible gate pair for the
three pieces. One may instead use the chords for $s=v(t)$ and
increase the tube width by a fixed factor. In the middle plateau
both moving chord endpoints have derivative in $t$ bounded below
by a positive constant, since $v'(t)>c$ and the two clock CDF
derivatives are positive there. Their linear interpolation has
the same property. In the first and third plateaus this lower bound
is multiplied by the relative label distance to the appropriate
fixed outer corner. It is consequently at least $c'e$ throughout
the trimmed core. Thus two retained intervals use disjoint
deterministic spatial strips: their center separation in every slab
is at least $c'e E^{-1}(\log n)^q$, which dominates their widths.
There is no requirement that the two random gate choices inside
a given strip should be independent of its points.

For simultaneous confinement, grid both gate clocks at
$n^{-D'}$ with $D'>D+3$, adjoining the endpoints of all clipped
early intervals. Pairwise raw-clock spacings exceed $2n^{-D'}$
except with probability $O(n^{2-D'})$ by the bounded two-point
intensity. A chain permits each of its two cut clocks between the
last preceding and first following vertex clocks. If this admissible
interval is clipped, one of the adjoined endpoints suffices.
If the near-saddle second gate needs a mesh representative, allow
the preceding $s$-strip to expand by one mesh. In the relevant
region the two clocks remain a fixed distance apart. One may choose
the second gate from its full chain-admissible interval near the
old gate; this also works when one slab has no vertices. Degenerate
admissible intervals at deterministic cut clocks are null and one
can use either adjacent feasible side for a random endpoint.
At every eligible grid pair the three rectangles have square-root
areas comparable to $\sqrt n$. After a bounded area-preserving
stretch within the $F_i$ chart, the homogeneous transversal upper
tail with exponent three places a chosen extremal geodesic within
$C_D\sqrt H/E$ of its chord. Choose $C_D$ after the grid degree:
the probability after a union over both gates is $O(n^{-D})$.
Enlarging the width by a constant implements the preceding strip
condition. A high full chain can be replaced by these fixed-gate
optimal pieces, since all three fit the same two cut clocks and
their concatenation is feasible.

Define $Z_I$ as the maximal core score in those deterministic
strips through an eligible pair with $t\in I$, plus the two
deterministic collar shapes at its free cap gates. The $Z_I$
are independent under the Poisson law. If a full passage with
cut in $I$ exceeds $k(y)$, the previous construction gives
$Z_I>k(y)-2r_n$ except with arbitrarily small polynomial
probability. Conversely every qualifying core candidate can be
completed using the two actual caps, giving a true passage in
the same interval of length at least $Z_I-2r_n$ on their simultaneous
good event. This reverse bound does not rely on any independence
between chosen cap gates and the original full cloud.
After summing over all intervals the core mean exceedance count
is squeezed between the true sums at shifts $\pm2r_n$ with $o(1)$
error. The largest individual core probability tends to zero:
each early interval covers at most polynomially many in $H$ clustered
unit boxes after restricting $s$ to the $C_D\sqrt H/E$ band.
Their single-box bound is $CH^{-3}e^{-(4/3)H^{3/2}}$ at these levels.
Consequently the product of the independent avoidance probabilities
tends to $\exp(-e^{-y})$. The phase loss tends to zero, so the same
limit holds for the unrestricted Poisson maximum.

Finally, in each plateau couple its independent Poisson count $P_i$
of mean $nw_i$ to its deterministic number of rows
$m_i=nw_i+O(1)$ by uniform subsampling of the larger iid cloud.
Compare both models to their componentwise larger cloud. Given the
counts, the expected number of vertices of a chosen longest chain
in plateau $i$ is at most $C\sqrt{\max(P_i,m_i)}$ by the one-block
bound. Uniform independent deletion of the prescribed fraction
from that block therefore has expected cost at most
$C|P_i-m_i|/\sqrt{\max(P_i,m_i)}=O(1)$ after averaging; sum over
the three plateaus. Conditional on each fixed block count the ranks
of its independent exponential clocks in label order have the same
law for random or deterministic horizontal coordinates within that
constant-rate block. Thus the scalar discrepancy is $O_{\mathbb P}(1)$,
which is $o_{\mathbb P}(E/\sqrt H)$, for either endpoint rounding
of the two interfaces. The same uniform-subsampling argument
applies to the fixed-size iid sample by conditioning on its multinomial
block counts, whose marginal deviations have order $\sqrt n$.

Finally, $4B^{3/2}/3=(\log N)/12$. Taking logarithms in the
defining equation for $H$ and expanding about $B$ gives
\[
 2\sqrt B(H-B)=\log\mathcal A-\tfrac{11}{8}\log B+o(1).
\]
The quadratic Taylor remainder is $O((\log B)^2/B^{3/2})=o(1)$.
This proves Theorem~\ref{thm:step-explicit}, including its median
statement by continuity and strict increase of the Gumbel distribution.

\paragraph{Other even contact orders for three homogeneous slabs.}
Suppose that the three positive widths and rates are fixed, the
global maximizing gate pair is unique and interior, $a=-J_{ss}>0$
there, and the optimized deficit has first nonzero term
$c(t-t_*)^r$ of finite even order $r\ge4$ with $c>0$.
Then the same argument gives
\[
 \begin{split}
 \mathcal A_r&=\frac{j_1j_2\,\Gamma(1+1/r)}
                  {4\pi^2\sqrt{a_1a_2a_3}}
         \left(\frac{d}{2c}\right)^{1/r}\sqrt{\frac{\pi d}{a}},\\
 \gamma_r&=(1-2/r)/6,\qquad \alpha_r=5/4+1/(2r),\qquad
 B_r=(3\gamma_r\log N/4)^{2/3}.
 \end{split}
\]
Specifically, center by $2\sqrt N+EB_r+
[E/(2\sqrt{B_r})](\log\mathcal A_r-\alpha_r\log B_r)$ and
scale by $E/(2\sqrt{B_r})$ for the standard Gumbel limit.
The optimized ridge is analytic by the interior implicit function theorem
and satisfies $v'>0$ by the mixed derivative above. The soft thermal
width is now $E^{-2/r}h^{-1/(2r)}$. It contains a diverging number of
outer periods since $r>2$. The stable width and the free two-cut
calibration are unchanged. The raw integral in the soft direction
contributes $2\Gamma(1+1/r)(d/(2c))^{1/r}$ times its thermal width.
The unit-box gradient bound holds on the active band: there
$|t-t_*|=O((h/E^2)^{1/r})$ and $|s-v(t)|=O(\sqrt h/E)$.
Thus all collar and pair estimates used above apply, giving total
intensity $\mathcal A_r N^{\gamma_r}h^{-\alpha_r}e^{-4h^{3/2}/3}$.
This criterion assumes the indicated contact. The example constructed
in Section~\ref{sec:quartic-example} has $r=4$.

\subsection{The smooth-profile centering predicted by the local crossing rate}
Keep a fixed positive $C^1$ profile. Write $2d$ for its maximal action,
$N=nd^2$ and $E=N^{1/6}$. At an interior label $x$ a degenerate
maximizing curve $T_i$ has raw clock $t_i=T_i(x)$ and action time
$a_i=U_i(x)$. Denote its constrained action by
\[
 S_x(t_i+q)=2d-c_i |q|^{r_i}+o(|q|^{r_i}),\qquad r_i=2p_i\ge4 .
\]
Let $\phi_i$ be a positive Dirichlet null solution of its Jacobi
equation, and $g_i=\phi_i/\phi_i(a_i)$. With $B_i$ the calibrated
clock density factor along the shot, put
\[
 C_i(a_i)=\frac{\sqrt{2\pi}}{128\pi^2}
                 \sqrt{-g_i'(0)g_i'(1)},\qquad
 j_i=\frac{V_i'(t_i)}2=\frac{B_i(t_i)}{2d}.
\]
The derivatives of $g_i$ are in unit action time.
In particular the raw terminal clock singularity is compatible with
a finite nonzero $g_i'(1)$. Indeed $|k_i(s)|\le C/(1-s)$ and
$\phi_i\in H^1_0$ imply $k_i\phi_i\in L^1$, hence a finite derivative.
If $\phi_i'(1)=0$, the terminal zero-data integral equation gives
$\sup_{[1-\delta,1)}|\phi_i(s)|/(1-s)$ bounded by itself times
$C\delta$. This forces local and then global vanishing. Positivity
fixes the derivative's sign. The regular initial endpoint is immediate.

Equation~\eqref{eq:pin-correct-prefactor} gives the continuum
single-pin survivor $C_i(a_i)h^{-9/4}e^{-4h^{3/2}/3}(1+o(1))$.
The microscopic crossing process of Section~\ref{sec:smooth-microscopic}
has increments $2B(v)-4|v|$ on the $1/h$ pin scale and overshoot
rate two. Its one-sided Brownian cluster coefficient is eight:
for $Y(v)=4B(v)-8v$, exponential change of measure at the first
hitting time of each positive height gives
\[
\mathbb E e^{\sup_{0\le v\le M}Y(v)}
 =1+\mathbb E\sup_{0\le v\le M}(4B(v)+8v)=8M+O(1+\sqrt M).
\]

Here is a sufficient finite-model hypothesis for an explicit center.
On the true blocks of Section~\ref{sec:cut-blocks}, assume that the
sum of exceedance probabilities is, to relative error $o(1)$, the
integral of the local rate
$8C_i(a_i)h^{-5/4}e^{-4h^{3/2}/3}$ per unit transverse length,
with $h$ replaced by $h+E^2(2d-S_x(t))/d$ at each gate.
Require it for $h=b+O((\log b)/\sqrt b)$ with $b$ as below,
uniformly on bounded multiples of the thermal width,
with an integrable relative majorant for the outside blocks,
and with the same independent-core comparison as at the implicit
quantile. It must apply along the actual vertical cut, on which symmetric
action time also changes with the gate. The microscopic continuum
process alone does not establish this finite-model hypothesis.

The transverse coordinate on that cut is $z=E(U_i(x)-V_i(t))/2$,
so the raw-clock Jacobian is $Ej_i(1+o(1))$ locally. The additional
exponential cost on the thermal scale is
$2\sqrt h\,E^2c_i|q|^{r_i}/d$. Integrating on both sides of the
interior gate gives the following contribution to the exceedance sum:
\begin{align*}
 &A_i N^{(1-2/r_i)/6}h^{-5/4-1/(2r_i)}e^{-4h^{3/2}/3}(1+o(1)),\\
 &A_i=16 C_i(a_i)j_i\,\Gamma(1+1/r_i)
                       \left(\frac{d}{2c_i}\right)^{1/r_i}.
\end{align*}
In fact $q$ has order $E^{-2/r_i}h^{-1/(2r_i)}$ and
$\int_{\mathbb R}e^{-|v|^{r_i}}dv=2\Gamma(1+1/r_i)$.

Each $A_i$ is cut-independent. For a second interior label $x'$ of
action time $a'$, the constrained optimum at $x$ with perturbation
$q$ crosses $x'$ at raw perturbation $Mq+o(q)$, with
\[
 M=\frac{j_i(x)}{j_i(x')}
                \frac{\phi_i(a')}{\phi_i(a_i)}>0.
\]
Indeed the linearized pinned half-optimizers solve the Jacobi equation
with prescribed transverse pin value and zero outer boundary data.
Pinned coercivity makes their solution unique, identifying it with
the normalized null field. Returning from transverse to clock
coordinates gives the displayed derivative. At the reversed cut
the derivative is $M^{-1}$. Testing each cut-constrained optimizer
at the crossing it induces at the other cut orders the two action
deficits in both directions to leading order. Their orders agree
and $c_i(x')=c_i(x)/M^{r_i}$. Also
$C_i(a')/C_i(a_i)=\phi_i(a_i)/\phi_i(a')$. This proves the invariance.

Set $r=\max_i r_i$, $\gamma=(1-2/r)/6$, $\alpha=5/4+1/(2r)$,
$A=\sum_{i:r_i=r} A_i$ and $b=(3\gamma\log N/4)^{2/3}$.
Smaller orders lose a power of $N$; stable branches are tight at the
shape center. Under the stated rate hypothesis the standard-Gumbel
center, in length units, is
\[
 2\sqrt N+E\left[b+\frac{\log A-\alpha\log b}{2\sqrt b}
                      +o(b^{-1/2})\right].
\]
Indeed the total top-order intensity is asymptotic to
$A N^\gamma h^{-\alpha}\exp[-4h^{3/2}/3]$, and its unit level
has the displayed expansion. For the actual median one adds
$-\log(\log2)E/(2\sqrt b)$ to this center to the same accuracy.

\paragraph{Quartic check.}
For the discontinuous $1,3,1$ example of Section~\ref{sec:quartic-example},
the three square charts and their finite two-gate calibration give
the jump-model coefficient directly. Equation~\eqref{eq:step-amplitude} gives
$\mathcal A\simeq0.0205844461$ with $j_1=1/6$ and $c\simeq0.00945468$.
For comparison, take the smooth cusp family from the same section,
with unscaled ramp width $0.002$ before rescaling the whole label
interval to length one. Numerical shooting gives $d\simeq0.88556774$,
$c_1\simeq0.00946295$, $j_1\simeq0.16668939$, and the smooth candidate
$A\simeq0.0205842684$; computing at the second gate gives the same
value to the displayed precision. These are numerical evaluations
without certified error bounds. At positive fixed ramp width the
homogeneous strip charts no longer cover the ramps. Theorem~\ref{thm:general-hook-gumbel}
still gives the smooth Gumbel law and its implicit center, while the
additional relative-intensity hypothesis is needed for this explicit
smooth constant.

\paragraph{Related laws and the remaining centering question.}
Borga, F\'eray and Winkler~\cite[Section~6.1]{BFW} survey the
first-order Luce LIS results of Borga and Dubach~\cite{BD}.
The stable limit uses a signed potential in a planar Poisson model.
Quadratic spatial potentials also occur in time-inhomogeneous
finite-temperature KPZ models~\cite{BLR}. Byun, Jung and Simm study
edge limits in a geometric model~\cite{BJS}. Basu and Bhattacharjee
obtain leading growth rates for the extrema of stationary Airy
processes~\cite{BB}. Chen and Pu prove a Gumbel law for the maximum of
the Airy$_1$ process~\cite{ChenPu}. Here both the finite crossing
process and its constrained action depend on the Luce profile. The
center in Theorem~\ref{thm:general-hook-gumbel} is determined by
finite exceedance probabilities. For a fixed smooth degenerate profile the relative crossing estimate needed
to evaluate that center through $o(E/\sqrt b)$ remains open. Convergence of the fine-scale
moments would also require control of tails beyond fixed levels.

\paragraph{Provenance.} OpenAI Codex generated the proof and text and
assisted with independent proof checks. A complete human proof review
has not been recorded.

\end{document}